\pdfoutput=1
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,longtable}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={A Selmer proof of modularity and the second Hasse-Witt invariant of a rank-two attractor threefold},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{mcy}{"58}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\GS}{G_\Sigma}
\newcommand{\eps}{\varepsilon}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\Iw}{I_5^{\mathrm w}}
\newcommand{\TFL}{\mathrm T_{\mathrm{FL}}}
\newcommand{\dd}{\mathrm d}

\begin{document}

\title[Modularity and the second Hasse--Witt invariant]{A Selmer proof of modularity and the second Hasse--Witt invariant of a rank-two attractor threefold}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 11, 2026}


\begin{abstract}
Let $X$ be the smooth order-ten quotient of the Hulek--Verrill resolution at parameter $-1/7$. Write $f_4$ and $f_2$ for the normalized newforms of level $14$ with labels \texttt{14.4.a.a} and \texttt{14.2.a.a}, and $a_p(f)$ for the $p$th Fourier coefficient of $f$. Yan Xiao and Zongai Wu proved the modular splitting predicted by Neil Dummigan for every prime $\ell$. We give a Selmer proof. At $\ell=5$ a marked prime ideal in a field of degree $25$ raises the rank of a matrix over $\F_5$ from $23$ to $24$. Its nonzero class obstructs a Galois extension forced by irreducibility. We also prove Yu Fu's Conjecture~10.3 for every prime $p>5$, $p\ne7$. A finite calculation in the level-two Hasse--Witt matrix gives $h_p^{(2)}=h_p a_p(f_2)$, where $h_p$ is the first Hasse--Witt scalar. The modular splitting identifies $h_p$ with $a_p(f_4)$ modulo $p$. Both identities include the primes where $h_p$ vanishes.
\end{abstract}

\maketitle
\enlargethispage{2pt}

\section{Introduction}\label{sec:intro}

At the parameter $-1/7$ of the symmetric Hulek--Verrill family, the middle cohomology of a smooth quotient has two modular constituents. Two questions lead to different calculations. Can a Selmer group at the auxiliary prime five detect the splitting? What does the splitting imply for the second Hasse--Witt invariant at a variable prime, including a prime where the first invariant vanishes?

\subsection{The threefold and the two conjectures}\label{subsec:context}
Hulek and Verrill \cite{HV} attached to the root lattice $A_4$ a five-parameter family of Calabi--Yau threefolds. Its symmetric members are compactifications of the hypersurfaces $(\sum_{i=1}^5x_i)(\sum_{i=1}^5x_i^{-1})=c$ in a four-dimensional torus, where $c$ is a parameter and simultaneous scaling of the five nonzero coordinates is understood. A five-cycle and inversion generate a group of order ten on the resolved symmetric fibre. The corresponding one-parameter variation, with $h^{1,2}=1$, is the setting of the computations of Candelas, de la Ossa, Elmi and van Straten \cite{CdlOEvS}. Their period and Euler-factor calculations led to the rank-two attractor prediction at $c=-7$. For the smooth quotient used below, the predicted Hodge structure is the direct sum of two rational Hodge planes.

Let $X$ be the Hulek--Verrill resolution at $c=-7$ modulo the five-cycle and inversion; it is a Calabi--Yau threefold defined over $\Q$, whose construction is specified in Section~\ref{subsec:threefold}. For a prime $\ell$ let $V_\ell=H^3_{\mathrm{\acute et}}(X_{\overline{\Q}},\Q_\ell)$, a four-dimensional representation of $G_{\Q}=\operatorname{Gal}(\overline{\Q}/\Q)$. Let $f_4$ and $f_2$ be the newforms of level $14$, trivial character and weights $4$ and $2$ with respective LMFDB labels \texttt{14.4.a.a} and \texttt{14.2.a.a} \cite{LMFDB}, and let $q=e^{2\pi i\tau}$ for $\operatorname{Im}\tau>0$. Write
\[
 f_4=\sum_{n\ge1}A_nq^n,\qquad f_2=\sum_{n\ge1}B_nq^n,\qquad A_n,B_n\in\Z .
\]
For $f(q)=\sum_{n\ge1}a_n(f)q^n$, $a_n(f)$ denotes its $n$th Fourier coefficient. For a newform $f$ with rational coefficients, $\rho_{f,\ell}$ denotes the associated $\ell$-adic representation, normalized so that the geometric Frobenius at a prime $p$ not dividing $\ell$ times the level has trace $a_p(f)$; $(-1)$ denotes the Tate twist which multiplies the eigenvalues of geometric Frobenius by $p$. Dummigan conjectured \cite[Conjecture~1.1]{Dummigan} that for every prime $\ell$ the semisimplification $V_\ell^{\rm ss}$, the direct sum of the simple factors of a Jordan--H\"older series, is $\rho_{f_4,\ell}\oplus\rho_{f_2,\ell}(-1)$; for the cohomology of the Hulek--Verrill threefold itself, a statement of this kind goes back to Meyer and Verrill \cite{Meyer}. Dummigan proved that his conjecture follows from reducibility of $V_5$ and identified a gap in the proposed proof of that reducibility \cite[Theorem~8.1 and Section~7]{Dummigan}.

Xiao and Wu proved the conjecture for this quotient in their preprint of December~3, 2026 \cite[Theorem~2.1.1, (2.1), and Appendix~D]{XiaoWu}. They construct a rational Hodge splitting, transport it to the $\ell$-adic representations and identify the two modular constituents. Their result gives a direct sum over $\Q_\ell$ for every $\ell$. Below, the nonsplit residual extensions at $5$ and a marked ideal above $7$ give a different proof of Dummigan's semisimplified statement.

Yu Fu \cite{Fu} studied the same fibre $p$-adically, through the Dwork crystals of Beukers and Vlasenko \cite{BV3} attached to the Laurent polynomial
\[
 \Phi=\Bigl(\sum_{i=1}^5x_i\Bigr)\Bigl(\sum_{i=1}^5x_i^{-1}\Bigr)
\]
and the parameter $t_*=-1/7$. For a prime $p>5$, $p\ne7$, let $h_p\in\F_p$ be the constant term of $(1-t_*\Phi)^{p-1}$ modulo $p$, the \emph{first Hasse--Witt scalar}, and let $h_p^{(2)}\in\F_p$ be the \emph{second Hasse--Witt invariant}, the normalized determinant of the level-two Hasse--Witt matrix; both are defined in Section~\ref{subsec:fuinvariants}. Conjecture~10.3 of that work \cite{Fu} asserts that $h_p^{(2)}=A_pB_p$ in $\F_p$ for all such $p$.

\subsection{Main results}\label{subsec:results}
Theorems~\ref{thm:A} and~\ref{thm:B} give the two conjectured identities. Theorem~\ref{thm:C} is the arithmetic statement on which Theorem~\ref{thm:A} rests, and Theorem~\ref{thm:D} is the part of Theorem~\ref{thm:B} that does not depend on Theorem~\ref{thm:A}.

\begin{introtheorem}\label{thm:A}
The representation $V_5$ of $G_{\Q}$ is reducible. Consequently, for every prime $\ell$,
\[
 V_\ell^{\mathrm{ss}}\simeq\rho_{f_4,\ell}\oplus\rho_{f_2,\ell}(-1),
\]
that is, Conjecture~\textup{1.1} of \cite{Dummigan} holds.
\end{introtheorem}

Dummigan's Theorem~8.1 \cite{Dummigan} reduces his conjecture to the reducibility of $V_5$.
The rational splitting of Xiao and Wu already implies this reducibility~\cite[Theorem~2.1.1]{XiaoWu}.
Here the obstruction to irreducibility is the nonzero marked ray class of Theorem~\ref{thm:C}.
The choice of lattice matters here. The argument proposed in \cite[Proposition~7.1]{Dummigan}
chose a lattice whose reduction contains a nonsplit extension of the trivial character
by another constituent. It excluded the case in which that constituent is
$\eps^{-3}$, with $\eps$ the mod-$5$ cyclotomic character. Dummigan observed
in \cite[Section~7]{Dummigan} that an extension of $\mathbf 1$ by
$\eps^{-3}$ can in fact be ramified at $7$. We keep the two characters together in a two-dimensional block.
Theorem~\ref{thm:C} shows that the Selmer group of extensions of the two-dimensional
constituent by this block vanishes. At the level of Euler factors, Dummigan had established
the factorization for $p=3,11,13,17,19,29,31,113$ \cite[Proposition~4.6]{Dummigan}.
Candelas, de la Ossa, Elmi and van Straten computed Euler factors at further primes~\cite{CdlOEvS}.

The polarization upgrades the semisimplified identity to a rational direct sum,
by the argument of Yu Fu \cite[Proposition~6.3]{Fu} applied to $X$.
Both constituents are absolutely irreducible with determinant $\Q_\ell(-3)$.
Their Hodge--Tate weights, $\{0,3\}$ and $\{1,2\}$, distinguish them.
Let $S\subset V_\ell$ be a simple subrepresentation. If the perfect Poincar\'e
pairing with values in $\Q_\ell(-3)$ vanished on $S\times S$, then
$\dim S=2$ would force $S=S^\perp$ and $V_\ell/S\simeq S^\vee(-3)\simeq S$.
This contradicts multiplicity one. The pairing restricts nondegenerately to $S$,
so $V_\ell=S\oplus S^\perp$.

\begin{introtheorem}\label{thm:B}
Let $p>5$, $p\ne7$ be a prime, let $\ell\ne p$, and let $\Fr_p$ be a geometric Frobenius at $p$.
\begin{enumerate}
\item[(i)] $\det\bigl(1-T\,\Fr_p\mid V_\ell\bigr)=\bigl(1-A_pT+p^3T^2\bigr)\bigl(1-pB_pT+p^3T^2\bigr)$. In particular the trace of $\Fr_p$ on $V_\ell$ is $A_p+pB_p$, and the coefficient of $T^2$ is $2p^3+pA_pB_p$.
\item[(ii)] $h_p\equiv A_p\pmod p$.
\item[(iii)] $h_p^{(2)}=A_pB_p$ in $\F_p$, as asserted in Yu Fu's Conjecture~\textup{10.3} \cite{Fu}.
\end{enumerate}
\end{introtheorem}

Yu Fu deduced the Euler factor in part~(i) and the first-scalar congruence
in part~(ii) from Dummigan's conjecture \cite[equation~(41) and Proposition~10.2]{Fu}.
Theorem~2.1.1 of Xiao and Wu \cite{XiaoWu} supplies the required decomposition,
as does Theorem~\ref{thm:A}. For part~(iii), Yu Fu verified the congruence at
$p=11,13,17,19,29,31,113$ and explained how the splitting gives it whenever
both $h_p$ and $h_p^{(2)}$ are nonzero \cite[Section~10.5]{Fu}.
These are the \emph{two-Dwork-ordinary} primes. Theorem~\ref{thm:B}(iii)
also applies when either modular coefficient vanishes modulo $p$.
At $p=53$ the first scalar is zero and $B_{53}=6$.
At $p=11$ and $p=23$ the coefficient $B_p$ itself vanishes.

A newform is ordinary at $p$ if its $p$th Fourier coefficient is a $p$-adic unit.
Parts~(ii) and~(iii) therefore characterize two-Dwork-ordinarity by the single
condition $A_pB_p\not\equiv0\pmod p$, equivalently by the ordinarity of both
newforms at $p$. Xiao and Wu applied their splitting to Theorem~1.2 of Yu Fu
\cite[Section~15]{XiaoWu}. The same splitting supplies the modularity hypothesis
in Theorems~1.2, 1.3 and~1.4 of \cite{Fu}, with the respective first or second
Dwork ordinarity assumptions of those theorems.

To state the third result we fix some notation; the details are in Sections~\ref{sec:setting}--\ref{sec:torsor}. Let $E$ be the elliptic curve $y^2+xy+y=x^3-2731x-55146$ of conductor $14$, let $\F=\mathbb F_5$ be the field of five elements, and write $E[5]=\{P\in E(\overline{\Q}):5P=0\}$. Put $R=E[5]\otimes\eps^2$ and $Q=\operatorname{Hom}_{\F}(R,\F)$. By \cite{Dummigan}, the reduction modulo $5$ of a stable lattice in $V_5$ has the constituents $\mathbf 1$, $\eps$ and $R$. Let $\GS$ be the Galois group of the maximal extension of $\Q$ unramified outside $\Sigma=\{2,5,7,\infty\}$. Define $\operatorname{Sel}_Q$ by the unramified condition at $2$, the full local space at $5$, and the zero condition at $7$, inside $H^1(\GS,Q)$. The first condition is automatic here by Proposition~\ref{prop:local27}. This Selmer group and $H^1(\GS,R)$ are both one-dimensional (Theorem~\ref{thm:SelQ} and Proposition~\ref{prop:globalR}); let $a$ and $r$ be cocycles representing generators, normalized to vanish on a decomposition group at $7$. There is a cochain $u\colon\GS\to\F$ whose coboundary is the cup product of $a$ and $r$, and its value $u(\Frob_7)$ at a Frobenius element is well defined (Section~\ref{subsec:recformula}). Here and below $\Frob_7$ in this calculation means arithmetic Frobenius. The cocycle $a$ defines an action of $\GS$ on the plane $\F^2$ by affine transformations; let $K$ be the fixed field of the stabilizer of the origin, a field of degree $25$, and let $\mathfrak p_0$ be its unique prime above $7$ with ramification index and residue degree one. Write $\operatorname{Aff}$ for the three-dimensional space of affine functions on this plane, with the induced action by precomposition with the inverse transformation. Put $\mathsf B_{[7]}$ for the extension of the trivial character by $\eps$ corresponding to the Kummer class of $7$, and $\mathsf U=\operatorname{Hom}(R,\mathsf B_{[7]})$. Finally let $\mathcal T$ be the \emph{incidence quotient} of the ray class group of $K$ of modulus $25\mathcal O_K$ modulo fifth powers, defined in Section~\ref{subsec:incidence} by means of the midpoint map of the affine plane.

\begin{introtheorem}\label{thm:C}
With the notation above:
\begin{enumerate}
\item[(i)] The $\F$-vector space $\mathcal T$ has dimension two, and its dual is the group $H^1(\GS,\operatorname{Aff})$ of the module of affine functions on the plane. The value $u(\Frob_7)$ is nonzero if and only if the class of $\mathfrak p_0$ in $\mathcal T$ is nonzero.
\item[(ii)] The restriction map from the dual of $\mathcal T$ to the dual of the group of local units of $K$ at the primes above $5$, modulo fifth powers, is injective.
\item[(iii)] The class of $\mathfrak p_0$ in $\mathcal T$ is nonzero. Hence $u(\Frob_7)\ne0$, and the Selmer group $\operatorname{Sel}_{\mathsf U}$ of Definition~\textup{\ref{def:SelU}}, which imposes the local extension conditions on $H^1(\GS,\mathsf U)$, is zero.
\end{enumerate}
\end{introtheorem}

The Kummer description of $H^1(\GS,Q)$ in a field of degree $24$ and the
degree-$25$ field of its torsor follow the explicit descent of Schaefer and Stoll
\cite{SchaeferStoll} and of Cremona, Fisher, O'Neil, Simon and Stoll \cite{CFOSS}.
Creutz's work on second descents~\cite{Creutz} motivates the second layer on the torsor.
Here these constructions detect a single marked class. The scalar $u(\Frob_7)$ depends on the pair of classes of $a$ and $r$.
The characteristic polynomials of the upper triangular auxiliary representation
are insensitive to its central coordinate (Remark~\ref{rem:auxiliary}).
Parts~(i) and~(ii) identify its nonvanishing with that of a single prime ideal
class and detect the latter on local units at $5$.

The injection in part~(ii) makes $14$ units and $16$ generators of prime ideals
sufficient for the exact calculation in Section~\ref{sec:marked}. It dispenses
with computing the full class and unit groups of $K$ and with any appeal to
the generalized Riemann hypothesis. In \cite[Section~7]{Dummigan} the last
vanishing obtained was that of the $5$-Selmer group of the quadratic twist of
$E$ by $5$. Here that vanishing enters as Theorem~\ref{thm:SV}. Part~(iii)
supplies the further vanishing needed for reducibility.

\begin{introtheorem}\label{thm:D}
Let $p>5$, $p\ne7$ be a prime. The following hold independently of Theorems~\textup{\ref{thm:A}} and~\textup{\ref{thm:C}}.
\begin{enumerate}
\item[(i)] The trace of a geometric Frobenius at $p$ on $V_\ell$, $\ell\ne p$, is congruent to $h_p$ modulo $p$.
\item[(ii)] $h_p^{(2)}=h_p\,B_p$ in $\F_p$.
\end{enumerate}
\end{introtheorem}

The character sum on the torus in part~(i) gives the first-scalar trace
congruence independently of modularity. Combining it with Theorem~\ref{thm:A}
recovers the result that Yu Fu obtained by crystalline comparison
\cite[Proposition~10.2]{Fu}. Part~(ii) factors the left-hand side of
Yu Fu's Conjecture~10.3~\cite{Fu}. At primes where $B_p\not\equiv0\pmod p$, the
conjecture is equivalent to $h_p\equiv A_p\pmod p$. At primes where
$B_p\equiv0\pmod p$, both sides of the conjectured identity vanish.

Section~\ref{subsec:wronskian} derives the two rows of the finite level-two
Hasse--Witt formula of Yu Fu \cite[Proposition~B.1]{Fu} on every good residue
disk under consideration. The reduction of $B_p$ modulo $p$ is the Hasse invariant of the elliptic curve
$(x+y+z)(x^{-1}+y^{-1}+z^{-1})=-7$, the three-variable analogue of the
threefold (Proposition~\ref{prop:elliptic}).

\subsection{Method of proof}\label{subsec:method}
Write $G_v$ and $I_v$ for a decomposition group and its inertia subgroup at the prime $v$. The map $\delta_{[7]}$, defined in Section~\ref{sec:grouped}, measures the local lifting obstruction for the block $\mathsf B_{[7]}$. Figure~\ref{fig:dependencies} displays the two deductions. Its geometric input comes from \cite{HV}, its signed Selmer input from \cite{KobayashiPre,KO}, and its finite Hasse--Witt formula from \cite{Fu}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.append style={execute at begin node={\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}},
  res/.style={draw,rounded corners=2pt,align=center,font=\scriptsize,inner sep=3pt,text width=3.25cm,minimum height=1.05cm},
  ext/.style={res,dashed},
  main/.style={res,very thick},
  comp/.style={res,fill=black!8},
  dep/.style={-{Stealth[length=1.6mm]},semithick}]
\node[ext]  (dum)  at (0,0)      {\cite{Dummigan}: Theorem~\ref{thm:Dummigan}\\ (taken as input)};
\node[res]  (ss)   at (3.8,0)    {Theorem~\ref{thm:semistable}, Corollary~\ref{cor:squarezero}:\\ two components at $7$,\\ $(g-1)^2=0$ on $I_7$};
\node[comp] (sel)  at (7.6,0)    {Proposition~\ref{prop:Lvalues}, Theorem~\ref{thm:SV}:\\ $\operatorname{Sel}_5(E^{(5)}/\Q)=0$};
\node[res]  (loc)  at (3.8,-2.0){Propositions~\ref{prop:local27}, \ref{prop:sqz},\\ Lemma~\ref{lem:FLext}:\\ local structure at $2$, $7$, $5$};
\node[res]  (selq) at (7.6,-2.0){Proposition~\ref{prop:globalR}, Theorem~\ref{thm:SelQ}:\\ $H^1(\GS,R)$ and $\operatorname{Sel}_Q$\\ are lines};
\node[res]  (app)  at (11.4,-2.0){Theorem~\ref{thm:wronskian},\\ Propositions~\ref{prop:fixedpoint}, \ref{prop:elliptic},\\ Lemma~\ref{lem:anomaly}};
\node[res]  (ext)  at (0,-4.0)   {Theorem~\ref{thm:extraction}:\\ $V_5$ irreducible\\ implies $\operatorname{Sel}_{\mathsf U}\ne0$};
\node[res]  (grp)  at (3.8,-4.0) {Proposition~\ref{prop:grouped}:\\ $\operatorname{Sel}_{\mathsf U}\simeq\ker\delta_{[7]}$};
\node[comp] (expl) at (7.6,-4.0) {Theorem~\ref{thm:class},\\ Propositions~\ref{prop:f25}, \ref{prop:OK}, \ref{prop:unitbasis}:\\ explicit $K$, $\mathcal O_K$, units at $5$};
\node[main] (D)    at (11.4,-4.0){Theorem~\ref{thm:D}\\ (Proposition~\ref{prop:firstscalar},\\ Section~\ref{subsec:proofD})};
\node[res]  (rec)  at (3.8,-5.95){Theorem~\ref{thm:reciprocity}: $\delta_{[7]}\ne0$\\ if and only if $u(\Frob_7)\ne0$};
\node[main] (A)    at (0,-7.9)   {Theorem~\ref{thm:A}\\ (Corollary~\ref{cor:reduction})};
\node[res]  (inc)  at (3.8,-7.9) {Theorem~\ref{thm:incidence},\\ Proposition~\ref{prop:detection}:\\ incidence, detection};
\node[comp] (mark) at (7.6,-7.9) {Theorem~\ref{thm:marked}:\\ $[\mathfrak p_0]\ne0$ in $\mathcal T$};
\node[main] (C)    at (5.7,-9.6){Theorem~\ref{thm:C}};
\node[main] (B)    at (11.4,-9.6){Theorem~\ref{thm:B}\\ (Section~\ref{subsec:proofB})};
\draw[dep] (dum) -- (ext);
\draw[dep] (ss.south west) -- ([xshift=6mm]ext.north);
\draw[dep] (loc.west) -- (ext.north east);
\draw[dep] (loc) -- (grp);
\draw[dep] (loc) -- (selq);
\draw[dep] (sel) -- (selq);
\draw[dep] (selq.south west) -- (grp.north east);
\draw[dep] (selq) -- (expl);
\draw[dep] (app) -- (D);
\draw[dep] (grp) -- (rec);
\draw[dep] (rec) -- (inc);
\draw[dep] (inc) -- (mark);
\draw[dep] (expl) -- (mark);
\draw[dep] (inc.south) -- (C.north west);
\draw[dep] (mark.south) -- (C.north east);
\draw[dep] (ext) -- (A);
\draw[dep] (grp.south west) -- (A.north east);
\draw[dep] (C.west) -| ([xshift=6mm]A.south);
\draw[dep] (D) -- (B);
\draw[dep] ([xshift=-6mm]A.south) |- (5.7,-10.7) -| (B.south);
\end{tikzpicture}
\caption{Dependencies in the Selmer proof and the finite Hasse--Witt calculation. The dashed box is a result of another author; shaded boxes contain a certified computation (Section~\ref{sec:certificates}); thick boxes are the main theorems. An arrow means that the result at its head uses the result at its tail. Two dependencies are not drawn: Theorem~\ref{thm:extraction} also uses Proposition~\ref{prop:globalR}, and Proposition~\ref{prop:trace}, on which Theorem~\ref{thm:B} and Theorem~\ref{thm:D}(i) rest, uses the point counts of \cite[Section~4]{Dummigan}. The separate deduction of Theorem~\ref{thm:B}(iii) from the results of Xiao and Wu, Yu Fu's Proposition~10.2 and Theorem~\ref{thm:D}(ii) is given in Section~\ref{subsec:proofB}.}\label{fig:dependencies}
\end{figure}

\subsection{Inputs and notation}\label{subsec:organization}
The source theorem needed for the residual representation and the identification
of the two modular factors is stated in Theorem~\ref{thm:Dummigan}.
The signed Selmer theorem is applied with its character, period and sign in
Section~\ref{subsec:SV}. The finite algebraic data for the marked class are
given in Appendix~\ref{app:printed}. For the second Hasse--Witt determinant,
Appendix~\ref{app:native} starts with coefficient extraction in the Laurent
polynomial ring. Table~\ref{tab:notation} fixes the main conventions.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.55\textwidth}p{0.12\textwidth}@{}}
\toprule
Symbol&Meaning&Defined in\\\midrule
$X$, $Y$, $V_\ell$, $V=V_5$&the proper quotient, its cover, and the cohomology of the quotient&\S\ref{subsec:threefold}\\
$f_4,f_2$; $A_p,B_p$&newforms of level $14$ and their coefficients&\S\ref{subsec:context}\\
$E$, $E_0$, $E'$, $E^{(5)}$&curves of conductor $14$; twist of $E$ by $5$&\S\ref{subsec:modules}, \S\ref{subsec:manin}, \S\ref{subsec:elliptictarget}\\
$\F$, $\eps$, $\Sigma$, $\GS$, $G_v$, $I_v$, $\Iw$&$\F_5$, cyclotomic character, Galois and inertia groups&\S\ref{subsec:galois}, \S\ref{subsec:five}\\
$\Frob_v$, $\Fr_p$, $\mathsf f_v$&arithmetic and geometric Frobenius; a lift of $\Frob_v$&\S\ref{subsec:galois}, \S\ref{subsec:tate}\\
$R$, $Q$, $\rho$, $\langle\ ,\ \rangle$&$E[5]\otimes\eps^2$, its dual, the matrix representation&\S\ref{subsec:modules}\\
$\TFL$, $M_R$, $\F\langle j\rangle$&Fontaine--Laffaille functor and modules&\S\ref{subsec:FL}\\
$\psi_{25}$, $[n]$, $\mathsf k$&character of conductor $25$; Kummer classes; cocycle of $[7]$&\S\ref{subsec:scalar}, \S\ref{subsec:cochain}\\
$\mathsf L_5$, $\mathsf C$, $\operatorname{Sel}_Q$&image of $H^1(\GS,R)$ at $5$, its cokernel; Selmer group of $Q$&\S\ref{subsec:globalR}, \S\ref{subsec:SelQ}\\
$\mathsf B$, $\mathsf B_{[7]}$, $\mathsf U$, $\operatorname{Sel}_{\mathsf U}$, $\delta_{[7]}$&blocks, grouped module, Selmer group and obstruction&\S\ref{subsec:blocks}\\
$a$, $r$, $u$, $\lambda_r$, $\varkappa_7$&normalized cocycles, scalar cochain, dual functional&\S\ref{sec:reciprocity}\\
$\mathcal A$, $x\diamond y$, $J$, $K$, $L$, $\mathfrak p_0$&affine torsor, midpoint, affine group, fields, marked prime&\S\ref{subsec:torsorfields}\\
$\mathsf M$, $\operatorname{Aff}$, $\operatorname{Jen}$, $\psi_\beta$&functions on $\mathcal A$, affine functions, Jensen operator&\S\ref{subsec:jensen}, \S\ref{subsec:incidence}\\
$\mathcal C\!\ell$, $\operatorname{Nm}_j$, $\mathcal T$, $\mathcal U_5$, $\lambda_\psi$, $\mathsf{Rel}$&ray classes, norms, incidence quotient, local units&\S\ref{subsec:incidence}, \S\ref{subsec:detection}\\
$\Xi$, $\mathsf N$, $\nabla$, $K_{24}$, $\sigma_c$, $\eta_\xi$&dual module, Kummer descent, field of degree $24$&\S\ref{subsec:descent}, \S\ref{subsec:K24}\\
$\alpha$, $\tilde\alpha$, $b$, $\varrho$, $s_x$, $\mathsf m_K$, $D$&unit, radicals, generator of $K$, midpoint polynomial&\S\ref{subsec:unit}--\S\ref{subsec:f25}\\
$\mathcal G$, $\mathcal O_j$, $\mathfrak p_5$, $\pi$, $\upsilon_i$, $\mathsf c$&Fourier map, orders, prime above $5$, unit coordinates&\S\ref{sec:order}\\
$\operatorname{Mid}$, $\mathfrak q_{p,\bar s}$, $\vartheta_i$, $\gamma_{p,\bar s}$, $\gamma_0$, $\mathsf W_0$&midpoint map, split primes, units and generators&\S\ref{sec:marked}\\
$\Phi$, $\Phi_{[n]}$, $t_*$, $h_p$, $h_p^{(2)}$, $a_p(V)$, $e_p(V)$&Laurent polynomials, Hasse--Witt invariants, coefficients of the characteristic polynomial&\S\ref{sec:traces}\\
$c^{[n]}_k$, $F^{[n]}_p$, $\dot c_j$, $\dot F_p$, $\mathcal F_p$, $\mathcal L_p$&multinomial sums, truncated periods and companions&App.~\ref{app:native}\\
$\varsigma$, $\varsigma_i$&auxiliary scalars, local to each proof&\\\bottomrule
\end{tabular}
\caption{Notation used across sections.}\label{tab:notation}
\end{table}

\section{Setting, conventions and inputs from the literature}\label{sec:setting}

The objects fixed here are used in every later section: the Galois groups and cohomological conventions, the elliptic curve and its two twisted five-torsion modules, the threefold, and the results of Dummigan that enter the proofs. The conventions on Frobenius elements and on duals are stated explicitly because the arguments of Sections~\ref{sec:local}--\ref{sec:torsor} depend on them.

\subsection{Galois groups and cohomology}\label{subsec:galois}
For a field $\mathcal K$ write $G_{\mathcal K}=\operatorname{Gal}(\overline{\mathcal K}/\mathcal K)$. Put $\Sigma=\{2,5,7,\infty\}$, let $\Q_\Sigma\subset\overline{\Q}$ be the maximal extension of $\Q$ unramified outside $\Sigma$, and put $\GS=\operatorname{Gal}(\Q_\Sigma/\Q)$. For a finite extension $M$ contained in $\Q_\Sigma$, put $G_{M,\Sigma}=\operatorname{Gal}(\Q_\Sigma/M)$. For $v\in\{2,5,7\}$ fix an embedding $\overline{\Q}\hookrightarrow\overline{\Q}_v$; it gives a homomorphism $G_v:=G_{\Q_v}\to\GS$. Let $I_v\subset G_v$ be the inertia group and $\Frob_v\in G_v/I_v$ the \emph{arithmetic} Frobenius, which acts on the residue field by $x\mapsto x^v$. For a prime $p$ the \emph{geometric} Frobenius is $\Fr_p=\Frob_p^{-1}$.

Throughout, $\F=\F_5$ and $\eps\colon G_{\Q}\to\F^\times$ is the mod-$5$ cyclotomic character, so that $g\zeta=\zeta^{\eps(g)}$ for $\zeta\in\mu_5$ and $\eps(\Frob_v)=v\bmod 5$ for $v\ne5$. The character $\eps$ has order four. For an $\F[G]$-module $W$ and an integer $n$ put $W(n)=W\otimes\eps^n$, write $W^\vee=\operatorname{Hom}_{\F}(W,\F)$ for the linear dual and $W^\vee(1)$ for the Tate dual; $\mathbf 1$ denotes the trivial module $\F$, so that $\F(n)=\mathbf 1(n)$. For finite $\F[G]$-modules we use continuous group cohomology with inhomogeneous cochains. Write $C^i$ for the group of continuous $i$-cochains, $Z^i$ for its cocycles, and $\dd$ for the coboundary. For a cochain $c\in C^1(G,W)$ and an element $m\in W$,
\[
 (\dd c)(g,h)=g\,c(h)-c(gh)+c(g),\qquad (\dd m)(g)=gm-m .
\]
We write $H^i(\Q_v,W)=H^i(G_v,W)$ and $H^1_{\mathrm{ur}}(\Q_v,W)=\ker\bigl(H^1(G_v,W)\to H^1(I_v,W)\bigr)$. For a bilinear pairing $\langle\ ,\ \rangle\colon W_1\times W_2\to W_3$ of $G$-modules and $c_i\in C^1(G,W_i)$, the cup product is $\langle c_1\smile c_2\rangle(g,h)=\langle c_1(g),g\,c_2(h)\rangle$.

Four standard duality statements are used; here $W$ is a finite $\F[\GS]$-module and all dimensions are over $\F$.
\begin{itemize}
\item[(LD)] \emph{Local duality} \cite[I, Corollary~2.3]{MilneADT}: for a prime $v$, cup product and the invariant map give a perfect pairing $H^i(\Q_v,W)\times H^{2-i}(\Q_v,W^\vee(1))\to\F$.
\item[(LE)] \emph{Local Euler characteristic} \cite[I, Theorem~2.8]{MilneADT}: $\dim H^0(\Q_v,W)-\dim H^1(\Q_v,W)+\dim H^2(\Q_v,W)$ equals $0$ for $v\ne5$ and $-\dim W$ for $v=5$. Moreover $\dim H^1_{\mathrm{ur}}(\Q_v,W)=\dim H^0(\Q_v,W)$, because $H^1_{\mathrm{ur}}(\Q_v,W)=H^1(G_v/I_v,W^{I_v})$ is the cokernel of $\Frob_v-1$ on $W^{I_v}$.
\item[(PT)] \emph{Poitou--Tate duality} \cite[I, Theorem~4.10]{MilneADT}: with $\Sha^i_\Sigma(W)=\ker\bigl(H^i(\GS,W)\to\bigoplus_{v\in\Sigma}H^i(\Q_v,W)\bigr)$, the groups $\Sha^2_\Sigma(W)$ and $\Sha^1_\Sigma(W^\vee(1))$ are dual, and the sequence $H^2(\GS,W)\to\bigoplus_{v\in\Sigma}H^2(\Q_v,W)\to H^0(\GS,W^\vee(1))^\vee\to0$ is exact.
\item[(GE)] \emph{Global Euler characteristic} \cite[I, Theorem~5.1]{MilneADT}: $\dim H^0(\GS,W)-\dim H^1(\GS,W)+\dim H^2(\GS,W)=\dim W^{+}-\dim W$, where $W^{+}\subseteq W$ is the subspace fixed by a complex conjugation.
\end{itemize}
Since $5$ is odd, $H^i(\R,W)=0$ for $i\ge1$; the real place therefore contributes nothing to any local condition below.

\subsection{The elliptic curve and the modules \texorpdfstring{$R$}{R} and \texorpdfstring{$Q$}{Q}}\label{subsec:modules}
Let
\[
 E\colon\ y^2+xy+y=x^3-2731x-55146 .
\]
Its invariants are $c_4=131065$ and $\Delta=25088=2^9\cdot7^2$, so the equation is minimal, $E$ has conductor $14$, good reduction outside $\{2,7\}$ and multiplicative reduction at $2$ and $7$; the reduction is nonsplit at $2$ and split at $7$ \cite[Section~7]{Dummigan}. Counting points gives $\#E(\F_3)=6$ and $\#E(\F_5)=6$, hence $a_3(E)=-2$ and $a_5(E)=0$: the reduction at $5$ is supersingular. By modularity for semistable elliptic curves \cite[Theorem~0.4]{Wiles} and the equality $\dim S_2(\Gamma_0(14))=1$, the $L$-function of $E$ is that of the newform $f_2$ with LMFDB label \texttt{14.2.a.a} \cite{LMFDB}; we write $B_p=a_p(f_2)=a_p(E)$. The form $f_4$ fixed in Section~\ref{subsec:context} is distinguished at level $14$ and weight four by $A_2=-2$ and $A_3=8$. Both forms have rational integer coefficients and trivial character.

\begin{lemma}\label{lem:image}
The image of $G_{\Q}$ in $\operatorname{Aut}(E[5])$ is $\operatorname{GL}_2(\F)$.
\end{lemma}
\begin{proof}
Over $\Q_7$ the curve is a Tate curve with parameter $q_7$, $v_7(q_7)=v_7(\Delta)=2$. Hence $E[5]\supset\mu_5$ with quotient $\Z/5$, and since $5\nmid v_7(q_7)$ the inertia group $I_7$ acts through a group of order five generated by a transvection. The characteristic polynomial of $\Frob_3$ on $E[5]$ is $T^2+2T+3$, whose discriminant $-8\equiv2$ is not a square in $\F$; thus $\Frob_3$ preserves no line, and a conjugate of the transvection group fixes a different line. Two transvection groups of order five with different fixed lines generate $\operatorname{SL}_2(\F)$: in a basis adapted to the two lines they are the upper and lower unipotent subgroups. The determinant is $\eps$, which is surjective.
\end{proof}

Define the two $\F[\GS]$-modules
\[
 R=E[5](-2)=E[5]\otimes\eps^{2},\qquad Q=R^\vee .
\]
Since $\det E[5]=\eps$ and $\eps^4=1$, one has $\det R=\eps$, $Q\simeq R(-1)\simeq E[5](1)$ and $R^\vee(1)\simeq R$; the Tate dual of $R$ is $R$ itself, while $Q$ is its \emph{linear} dual. The quadratic character of $\Q(\sqrt5)$ is $\eps^2$, so $R\simeq E^{(5)}[5]$, where $E^{(5)}$ is the quadratic twist of $E$ by $5$. Fix a basis of $R$ and let $\rho\colon\GS\to\operatorname{GL}_2(\F)$ be the resulting matrix representation on column vectors. We realize $Q$ as the space $\F^2$ of row vectors with
\[
 g\cdot x=x\,\rho(g)^{-1}\qquad(x\in Q,\ g\in\GS),
\]
and write $\langle x,r\rangle=xr\in\F$ for the tautological $\GS$-invariant pairing $Q\times R\to\F$. Fix also a perfect alternating $\GS$-equivariant pairing $[\ ,\ ]_R\colon R\times R\to\F(1)$ induced by the Weil pairing.

\begin{lemma}\label{lem:rho}
\begin{enumerate}
\item[(i)] $\rho(\GS)=\operatorname{GL}_2(\F)$; the modules $R$ and $Q$ are absolutely irreducible and not isomorphic.
\item[(ii)] For $W\in\{R,Q\}$ and every $i\ge0$, $H^i(\rho(\GS),W)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The homomorphism $g\mapsto\det(g)^2g$ of $\operatorname{GL}_2(\F)$ is injective, because a scalar $c$ in its kernel satisfies $c^5=1$; by Lemma~\ref{lem:image} its image, which is $\rho(\GS)$, is all of $\operatorname{GL}_2(\F)$. Absolute irreducibility follows, and $R\not\simeq Q$ because $\det R=\eps\ne\eps^{-1}=\det Q$.
(ii) The central element $-1\in\operatorname{GL}_2(\F)$ acts on $W$ by $-1$. A central element acts trivially on $H^i(\rho(\GS),W)$, so this group is killed by $2$, which is invertible in $\F$.
\end{proof}

\subsection{The threefold and the Galois representations}\label{subsec:threefold}
Let $\mathbb T\simeq\mathbb G_m^4$ be the torus of points $(x_1:\dots:x_5)$ with all $x_i\ne0$. Following Hulek and Verrill \cite{HV}, consider the hypersurface
\begin{equation}\label{eq:HV}
 \Bigl(\sum_{i=1}^5x_i\Bigr)\Bigl(\sum_{i=1}^5x_i^{-1}\Bigr)=-7
\end{equation}
in $\mathbb T$, let $Y^{\circ}$ be its closure in the toric variety of the $A_4$ Weyl fan, and let $Y\to Y^\circ$ be the projective small resolution of its thirty nodes defined in \cite[Definition~3.18]{HV}. By \cite[Lemma~3.7]{HV} the hypersurface \eqref{eq:HV} is smooth, because $-7\notin\{1,9,25\}$, and $Y$ is a smooth projective Calabi--Yau threefold over $\Q$ with $h^{1,2}=5$, so that $H^3_{\mathrm{\acute et}}(Y_{\overline{\Q}},\Q_\ell)$ has dimension $12$ \cite[Proposition~4.8]{HV}, \cite[proof of Proposition~4.6]{Dummigan}. The group $G_{10}$ of order ten generated by the cyclic permutation of the coordinates and the inversion $x_i\mapsto x_i^{-1}$ acts on $Y$; the quotient $X=Y/G_{10}$ is smooth and has $h^{1,2}=1$. This is Dummigan's $X_{-1/7}$ and Xiao and Wu's $Y_{-1/7}$. Their $X_{-1/7}$ is our covering variety $Y$. Appendix~D of \cite{XiaoWu} identifies the quotient using the same small resolution and the same two automorphisms. Yu Fu uses this quotient as the smooth model. For the other smooth Calabi--Yau model obtained from the toric construction, \cite[Proposition~6.2]{Fu} identifies the semisimplified middle representations. These two comparisons specify the model used in each application below. The identification of the separate period-computation model in \cite{CdlOEvS} is left open in \cite[Appendix~D]{XiaoWu}. For every prime $\ell$ put
\[
 V_\ell=H^3_{\mathrm{\acute et}}(X_{\overline{\Q}},\Q_\ell)=H^3_{\mathrm{\acute et}}(Y_{\overline{\Q}},\Q_\ell)^{G_{10}},\qquad \dim V_\ell=4,
\]
and $V=V_5$. For a newform $f$ with rational coefficients, $\rho_{f,\ell}$ denotes the two-dimensional $\ell$-adic representation normalized cohomologically: for a prime $p$ not dividing $\ell$ times the level of $f$, the geometric Frobenius $\Fr_p$ has trace $a_p(f)$. Thus $\rho_{f_2,\ell}=H^1_{\mathrm{\acute et}}(E_{\overline{\Q}},\Q_\ell)$, and the reduction modulo $5$ of $\rho_{f_2,5}(-1)$ is $E[5]^\vee(-1)\simeq E[5](-2)=R$.

\begin{conjecture}[Dummigan {\cite[Conjecture~1.1]{Dummigan}}]\label{conj:Dummigan}
For every prime $\ell$, the semisimplification of $V_\ell$ is isomorphic to $\rho_{f_4,\ell}\oplus\rho_{f_2,\ell}(-1)$.
\end{conjecture}

For this $X$, \cite[Theorem~2.1.1]{XiaoWu} proves the conjecture. The following statement collects what is taken from \cite{Dummigan}. Part~(iii) is the implication proved in his Section~8; its hypothesis is the assertion of his Proposition~7.1, whose proof is declared incorrect in \cite[Section~7]{Dummigan}.

\begin{theorem}[Dummigan]\label{thm:Dummigan}
\begin{enumerate}
\item[(i)] \cite[Lemma~5.1 and the discussion following it]{Dummigan} The representation $V$ is unramified outside $\{2,5,7\}$ and crystalline at $5$, with Hodge--Tate weights $0,1,2,3$.
\item[(ii)] \cite[Propositions~5.2 and~5.3]{Dummigan} For every $G_{\Q}$-stable $\Z_5$-lattice $\Lambda_V\subset V$, the semisimplification of $\Lambda_V/5\Lambda_V$ is $\mathbf 1\oplus\eps^{-3}\oplus R=\mathbf 1\oplus\eps\oplus R$.
\item[(iii)] \cite[Theorem~8.1]{Dummigan} If $V$ is reducible as a representation of $G_{\Q}$ over $\Q_5$, then Conjecture~\textup{\ref{conj:Dummigan}} holds for every prime $\ell$.
\end{enumerate}
\end{theorem}

In (ii), Dummigan states the result for the lattice coming from integral cohomology; the semisimplification of the reduction does not depend on the lattice by the Brauer--Nesbitt theorem. The three constituents are pairwise nonisomorphic, and $R$ is absolutely irreducible by Lemma~\ref{lem:rho}. The proofs of (i)--(iii) in \cite{Dummigan} use point counts on $Y$, a determination of the monodromy representation modulo $5$ which involves a numerical analytic continuation \cite[Sections~2 and~3]{Dummigan}, Serre's modularity conjecture (the theorem of Khare--Wintenberger and Kisin), a computation with modular symbols modulo $5$, and, for (iii), the modularity theorem of Pan \cite{Pan}; they are used here exactly as stated in \cite{Dummigan}. The remaining input from \cite{Dummigan}, the decomposition of the cohomology of $Y$ used for point counts, is recalled in Proposition~\ref{prop:trace}.

\paragraph{The residual Hecke computation.}
In part~(ii) the ambient cuspidal modular-symbol space in
\cite[Proposition~5.3]{Dummigan} has weight two, level
$M=2^8 7^2$ and coefficients in $\F_5$. On that space the joint
kernel
\[
 \ker T_{11}\cap\ker(T_{13}-1)\cap\ker(T_{17}-1)
                      \cap\ker(T_{19}-2)
\]
has dimension $32$ by the calculation in the cited proposition.
The four eigenvalues agree with $B_p\bmod5$ for these primes by
\cite[Proposition~4.6]{Dummigan}. The old symbols of $f_2$ have
dimension $2(8-1+1)(2-1+1)=32$ and are contained in this kernel.
Equality identifies the residual Hecke system used in (ii).
The dimension of this level-$M$ kernel is a cited input. The
following characteristic-zero computation at level $14$ can be
performed directly.

\begin{lemma}\label{lem:weight-four-selection}
In $S_4(\Gamma_0(14))$ the $8$-eigenspace of $T_3$ has dimension
one. Its normalized generator starts $q-2q^2+8q^3+4q^4$.
\end{lemma}
\begin{proof}
The index of $\Gamma_0(14)$ is $14(1+1/2)(1+1/7)=24$;
its four cusps correspond to the divisors of $14$. There are no
elliptic points of order two or three: $x^2+1$ has no root
modulo $7$, and $x^2+x+1$ has no root modulo $2$.
The genus formula gives $1+24/12-4/2=1$.
A weight-four cusp form is a quadratic differential with at most a
simple pole at each cusp, since $\dd q/q$ has a simple pole there.
Riemann--Roch on this genus-one curve gives dimension four.

Put $G=f_2$ and, for $d=2,7,14$, put
$L_d=E_2(\tau)-dE_2(d\tau)$, where
$E_2=1-24\sum_{m\ge1}(\sum_{a\mid m}a)q^m$.
Indeed $L_d$ is the logarithmic $q$-derivative of
$\Delta_{\rm mod}(\tau)/\Delta_{\rm mod}(d\tau)$, where
$\Delta_{\rm mod}=q\prod_{n\ge1}(1-q^n)^{24}$ is the modular
discriminant. This quotient is a modular function for
$\Gamma_0(d)$ with zeros and poles only at cusps; its logarithmic
differential has at most simple poles there. Thus $G^2,G L_2,G L_7,G L_{14}$
are weight-four cusp forms at level $14$. The first twelve coefficients
of $G$ in increasing positive degree are
\[
 1,-1,-2,1,0,2,1,-1,1,0,0,-2 .
\]
They follow from the split and nonsplit multiplicative traces
$B_7=1$, $B_2=-1$, the good traces $B_3=-2$, $B_5=B_{11}=0$
(count on $E$), and Hecke multiplicativity. For the four
forms in the indicated order let $C$ contain their coefficients
in degrees $1,2,3,4$ as columns, and let $D_3$ be the analogous
matrix after $T_3$. The weight-four formula
$[q^m]T_3 h=[q^{3m}]h+27[q^{m/3}]h$ uses zero for a nonintegral
index. Convolution gives
\[
 C=\begin{pmatrix}0&-1&-6&-13\\1&-23&-18&-11\\-2&2&-36&-22\\-3&-25&18&11\end{pmatrix},
 \qquad
 D_3=\begin{pmatrix}-2&2&-36&-22\\2&46&132&118\\-12&-4&-312&-340\\-2&50&-228&-214\end{pmatrix}.
\]
Now $\det C=-48384$, so the forms constitute a basis.
Taking $\det(ZC-D_3)/\det C$ gives $(Z-8)(Z+2)^3$. Finally
$(D_3-8C)(-42,1,-1,-1)^{\mathsf t}=0$ and multiplication of
that vector by $C/18$ gives $(1,-2,8,4)^{\mathsf t}$. This
selects $f_4$ with the stated normalization. Because the eigenvalue
$8$ has multiplicity one, this identification also holds if the
constituent was initially defined over a finite extension of
$\Q_5$.
\end{proof}

\paragraph{How reducibility identifies the two factors.}
Here are the applications of (iii), with the Frobenius convention of
Section~\ref{subsec:threefold}. Write $\chi_5^{\mathrm{ad}}$ for the
$5$-adic cyclotomic character in this paragraph. A one-dimensional
crystalline constituent of Hodge--Tate weight $j$ in $[0,3]$ has
character $(\chi_5^{\mathrm{ad}})^{-j}$ times a finite character
unramified at $5$. Indeed its restriction to inertia at $5$ is
$(\chi_5^{\mathrm{ad}})^{-j}$ by the classification of rank-one
crystalline characters; the quotient factors through the abelian
extension of $\Q$ unramified outside $2,7$ and infinity, and its
image is finite. To see finiteness, local reciprocity at $2$ and $7$
maps the pro-$2$ and pro-$7$ unit groups to finite subgroups of a
$5$-adic coefficient field, and the remaining residue unit groups
are finite. Global reciprocity then leaves only an everywhere
unramified character of $\Q$, necessarily trivial.
The geometric Frobenius eigenvalue of a line would thus have
absolute value $p^j$ under a complex embedding. Purity of the
cohomology of the smooth proper threefold requires $p^{3/2}$.
This excludes a line even after a finite extension of the coefficient
field. Reducibility in dimension four consequently gives two
absolutely irreducible factors of dimension two.

Call the factor with irreducible reduction $S_2$ and the other
$S_4$. By (ii), their residual constituents are respectively $R$
and $\mathbf1,\eps^{-3}$. The Fontaine--Laffaille filtrations
described in Section~\ref{subsec:FL} assign them weights
$\{1,2\}$ and $\{0,3\}$: the integral lattices induced on a
subobject and its saturated quotient have exact strongly divisible
reductions, the two simple character objects have jumps $0,3$, and
the object for $R$ has jumps $1,2$. Equivalently this follows from
the weight calculation in the proof of \cite[Theorem~8.1]{Dummigan}.
Both two-dimensional representations $S_2(1)$ and $S_4$ are odd:
the determinant at complex conjugation reduces to $-1$, and an
involution in characteristic zero has determinant $1$ or $-1$.
They are irreducible, finitely ramified, crystalline with distinct
weights, and $5>3$. The modularity result used in
\cite[Theorem~8.1]{Dummigan} applies to both residual types
\cite[Theorem~1.0.4]{Pan}. The local conductor comparison in that
proof gives conductor $14$ for $S_2(1)$ and conductor dividing $14$
for $S_4$; its tame-prime check is $2,7\not\equiv-1\pmod5$.
The conductor assertions at this step are those established in the cited theorem.
To keep track of the character of the modular forms, choose a simple
submodule $S$ of $V_5$ and let $S'$ be the other composition factor.
In the residual semisimplification, duality followed by $(-3)$
fixes $R$ and interchanges $\mathbf1$ and $\eps$.
Thus the semisimplified reductions of $S'$ and $S^\vee(-3)$ have different composition
factors. If the alternating Poincar\'e pairing vanished on $S$,
then $S=S^\perp$ by dimension, giving
$S'\simeq V_5/S\simeq S^\vee(-3)$, a contradiction.
It therefore induces perfect alternating pairings on $S$ and its
orthogonal complement. Taking their top exterior powers gives
$\det S_4=\Q_5(-3)$ and $\det S_2(1)=\Q_5(-1)$.
The finite nebentypus in each modular determinant is consequently trivial. The weight-two newspace of
level $14$ is one-dimensional. Subtracting its twisted trace $pB_p$
from the trace of $V_5$ then gives the eigenvalues selecting
$f_4$ in weight four. At $p=3$ the trace of the weight-four factor is
$8$ by the Euler factor in \cite[Proposition~4.6]{Dummigan}.
Lemma~\ref{lem:weight-four-selection} shows that this single trace
selects the normalized form after the conductor bound is known. Thus the result at $\ell=5$
identifies both factors. For any other $\ell$, good geometric
Frobenius polynomials of $V_\ell$ have the same rational
coefficients as for $V_5$, and the modular systems have the same
compatibility. Equality of traces on good Frobenius conjugacy
classes extends by density and continuity. Brauer--Nesbitt then
identifies the semisimplifications over $\Q_\ell$. This use of
(iii) requires characteristic-zero reducibility; its proof is
supplied in Section~\ref{sec:marked}.

\subsection{Fontaine--Laffaille modules}\label{subsec:FL}
Local conditions at $5$ are expressed through Fontaine--Laffaille theory \cite{FL}. A \emph{Fontaine--Laffaille module} killed by $5$, with filtration degrees in $[0,3]$, is a finite-dimensional $\F$-vector space $M$ with a decreasing filtration $M=\operatorname{Fil}^0M\supseteq\dots\supseteq\operatorname{Fil}^4M=0$ and $\F$-linear maps $\varphi_i\colon\operatorname{Fil}^iM\to M$ such that $\varphi_i|_{\operatorname{Fil}^{i+1}M}=5\varphi_{i+1}=0$ and $\sum_i\varphi_i(\operatorname{Fil}^iM)=M$. Morphisms are linear maps compatible with the filtrations and the $\varphi_i$; a sequence is exact if it is exact on every $\operatorname{Fil}^i$. Since $3=5-2$, the theory of \cite{FL} provides an exact, fully faithful functor $\TFL$ from this category to $\F[G_5]$-modules whose essential image is closed under subobjects, quotients and finite direct sums. We normalize $\TFL$ covariantly and cohomologically (it is the contravariant functor of \cite{FL} followed by the linear dual): the object $\F\langle j\rangle$ of dimension one with $\operatorname{Fil}^j=\F$, $\operatorname{Fil}^{j+1}=0$ and $\varphi_j=1$ is sent to $\F(-j)$. If $\Lambda_V$ is a $G_5$-stable lattice in a crystalline representation with Hodge--Tate weights in $[0,3]$, then $\Lambda_V/5\Lambda_V$, and therefore each of its subquotients, lies in the essential image of $\TFL$ \cite{FL}, \cite[Theorem~2.8(1)]{Gao}.

A $G_5$-module in the essential image determines its Fontaine--Laffaille module up to isomorphism; a specified isomorphism between two realizations lifts uniquely by full faithfulness. In particular $\mathbf 1=\TFL(\F\langle0\rangle)$, and $\eps|_{G_5}=\F(-3)|_{G_5}=\TFL(\F\langle3\rangle)$, because $\F(-j)\simeq\F(1)$ forces $j\equiv3\pmod4$. The module $R|_{G_5}$ is the reduction of a lattice in $H^1_{\mathrm{\acute et}}(E_{\overline{\Q}},\Q_5)(-1)$, which is crystalline with Hodge--Tate weights $1,2$; we write $R|_{G_5}=\TFL(M_R)$, where $M_R$ has dimension two, $\operatorname{Fil}^1M_R=M_R$, $\dim\operatorname{Fil}^2M_R=1$ and $\operatorname{Fil}^3M_R=0$. For two modules $\TFL(M'),\TFL(M'')$, full faithfulness and exactness give an injection
\[
 \operatorname{Ext}^1_{\mathrm{FL}}(M',M'')\hookrightarrow\operatorname{Ext}^1_{G_5}(\TFL(M'),\TFL(M''))=H^1\bigl(\Q_5,\operatorname{Hom}(\TFL(M'),\TFL(M''))\bigr),
\]
whose image is denoted $H^1_{\mathrm{FL}}$; it consists of the classes of those extensions which lie in the essential image of $\TFL$.

\section{Local structure at the primes \texorpdfstring{$2$}{2}, \texorpdfstring{$7$}{7} and \texorpdfstring{$5$}{5}}\label{sec:local}

Three kinds of local information are needed: the cohomology of $R$ and $Q$ at the bad primes $2$ and $7$, a bound on the inertia action at $7$ on the threefold, and the shape of the Fontaine--Laffaille extension groups at $5$. They are established in this order. The bound at $7$ comes from an explicit semistable model and is the only place where the geometry of the Hulek--Verrill family is used directly.

\subsection{The modules at \texorpdfstring{$2$}{2} and \texorpdfstring{$7$}{7}}\label{subsec:tate}
For $v\in\{2,7\}$ the curve $E$ has multiplicative reduction, and the structure of $E[5]$ is given by Tate's uniformization \cite[Chapter~V, Theorems~3.1 and~5.3]{SilvermanAdv}. The following normal form records it for the twisted modules.

\begin{lemma}\label{lem:tate}
Let $v\in\{2,7\}$. The wild inertia group at $v$ acts trivially on $R$, and the image of $I_v$ in $\operatorname{Aut}(R)$ has order five. There are a topological generator $\tau_v$ of the tame inertia group, a lift $\mathsf f_v\in G_v$ of $\Frob_v$ (with $\tau_v$ and $\mathsf f_v$ considered in the quotient by wild inertia for the tame relation) and a basis $(\mathbf e_1,\mathbf e_2)$ of $R$ such that $\mathsf f_v\tau_v\mathsf f_v^{-1}=\tau_v^{\,v}$ and
\[
 \rho(\tau_v)=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \rho(\mathsf f_2)=\begin{pmatrix}2&0\\0&1\end{pmatrix},\qquad
 \rho(\mathsf f_7)=\begin{pmatrix}3&0\\0&4\end{pmatrix}.
\]
On $Q$ the eigenvalues of $\mathsf f_2$ are $1,3$ and those of $\mathsf f_7$ are $4,2$; in both cases the first eigenvalue is the one on the line $Q^{I_v}$. Every continuous homomorphism $G_v\to\F$ is unramified.
\end{lemma}
\begin{proof}
Let $\chi^{\circ}_v$ be the unramified quadratic character of $G_v$ if $v=2$ and the trivial character if $v=7$. By Tate's theorem, $E[5]|_{G_v}\simeq\chi^{\circ}_v\otimes E_{q_v}[5]$, where $E_{q_v}[5]$ is an extension of $\Z/5$ by $\mu_5$ generated by $\mu_5$ and a fifth root of the Tate parameter $q_v$. Here $v(q_v)=v(\Delta)$ equals $9$ for $v=2$ and $2$ for $v=7$; as $5\nmid v(q_v)$, the extension $\Q_v(\mu_5,q_v^{1/5})/\Q_v(\mu_5)$ is tamely and totally ramified of degree five. This gives a basis $(\mathbf e_1,\mathbf e_2)$ of $E[5]$, with $\mathbf e_1$ in the unramified quadratic twist of the cyclotomic line, in which inertia acts through $\langle\tau_v\rangle$ by the displayed unipotent matrix, wild inertia acts trivially, and a lift of Frobenius acts by an upper triangular matrix with diagonal $\chi^{\circ}_v(\Frob_v)\,(v,1)$. Twisting by $\eps^2$ multiplies the diagonal by $v^2$: it becomes $(-1)\cdot4\cdot(2,1)=(2,1)$ for $v=2$ and $4\cdot(2,1)=(3,4)$ for $v=7$. The two diagonal entries are distinct, so after replacing $\mathbf e_2$ by $\mathbf e_2+c\,\mathbf e_1$ the matrix of $\mathsf f_v$ is diagonal; this does not change the matrix of $\tau_v$. The tame relation holds for a suitable choice of the generator. The eigenvalues on $Q=R^\vee$ are the inverses, and $Q^{I_v}$ is the annihilator of $(\tau_v-1)R=\F \mathbf e_1$, on which $\mathsf f_v$ acts by the inverse of its eigenvalue on $\mathbf e_2$. Finally, a homomorphism $G_v\to\F$ factors through $\Q_v^\times\otimes\F$ by local class field theory, and $\Z_v^\times\otimes\F=0$ because $\Z_2^\times$ is a pro-$2$ group and $\Z_7^\times\simeq\mu_6\times(1+7\Z_7)$.
\end{proof}

\begin{proposition}\label{prop:local27}
For $v\in\{2,7\}$ and $i\in\{0,1,2\}$, $H^i(\Q_v,R)=0$. For $Q$,
\[
\begin{array}{c|cccc}
 v&\dim H^0(\Q_v,Q)&\dim H^1(\Q_v,Q)&\dim H^2(\Q_v,Q)&\dim H^1_{\mathrm{ur}}(\Q_v,Q)\\\hline
 2&1&1&0&1\\
 7&0&1&1&0
\end{array}
\]
Thus every class of $H^1(\Q_2,Q)$ is unramified, and $H^1(\Q_7,Q)$ contains no nonzero unramified class.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:tate}, $R^{I_v}=\F \mathbf e_1$ and $\mathsf f_v$ acts on it by $2$ or $3$, so $H^0(\Q_v,R)=0$. Since $R^\vee(1)\simeq R$, (LD) gives $H^2(\Q_v,R)=0$ and (LE) gives $H^1(\Q_v,R)=0$. On the line $Q^{I_v}$ the eigenvalue of $\mathsf f_v$ is $1$ for $v=2$ and $4$ for $v=7$, which gives $\dim H^0(\Q_v,Q)$. The Tate dual of $Q$ is $R(1)$; on $R(1)^{I_v}=\F \mathbf e_1$ the eigenvalue is $2\cdot2=4$ for $v=2$ and $3\cdot7=1$ for $v=7$, so $\dim H^2(\Q_v,Q)$ is $0$ and $1$ respectively by (LD). The remaining entries follow from (LE).
\end{proof}

\subsection{A strictly semistable model at \texorpdfstring{$7$}{7}}\label{subsec:semistable}
The parameter $-7$ in \eqref{eq:HV} reduces to $0$ modulo $7$, where the hypersurface degenerates into two components. We show that the Hulek--Verrill resolution $Y$ has a strictly semistable model over $\Z_7$ with exactly two components, and deduce that $(g-1)^2$ acts by zero on its middle cohomology for every $g\in I_7$. The resolved fibre and its toric description are those of \cite[Sections~2.2 and~3]{HV}.

Let $\mathcal P/\Z_7$ be the smooth projective split toric fourfold of the $A_4$ Weyl fan; its orbits are indexed by the ordered partitions of $\{1,\dots,5\}$ into nonempty blocks, an orbit of codimension $c$ corresponding to $c+1$ blocks. On the dense torus put $\Phi_+=\sum_ix_i$ and $\Phi_-=\sum_ix_i^{-1}$. These extend to sections of two line bundles on $\mathcal P$; their product and the section $\mathfrak m$ cutting out the reduced toric boundary are sections of the same line bundle. In each of the $120$ affine charts of \cite[Section~2.2, equation~(11)]{HV}, with coordinates $(x,y,z,w)$, the three sections are
\begin{equation}\label{eq:charts}
 \Phi_-=1+x+xy+xyz+xyzw,\qquad \Phi_+=1+w+wz+wzy+wzyx,\qquad \mathfrak m=xyzw,
\end{equation}
and the charts are permuted by the symmetric group $\mathfrak S_5$. Define
\[
 \mathcal X\colon\quad \Phi_+\Phi_-+7\,\mathfrak m=0\quad\text{in }\mathcal P .
\]
Its generic fibre is the closure $Y^\circ$ of \eqref{eq:HV}, and its special fibre is the union of $\mathcal D_-=(\Phi_-=0)$ and $\mathcal D_+=(\Phi_+=0)$ in $\mathcal P_{\F_7}$.

\begin{lemma}\label{lem:transverse}
The divisors $\mathcal D_-$ and $\mathcal D_+$ of $\mathcal P_{\F_7}$ are smooth and geometrically irreducible, and they meet transversely. On a toric orbit of codimension $c$ their intersection is transverse to the orbit; it is empty if $c\ge3$, and for $c=2$ it consists of $30$ points in total, all rational over $\F_7$.
\end{lemma}
\begin{proof}
On the orbit of an ordered partition with blocks $\Pi_0,\dots,\Pi_c$, the section $\Phi_-$ restricts, up to a unit, to the sum of the coordinates of one extreme block and $\Phi_+$ to the sum over the other extreme block; this is read off from \eqref{eq:charts} by setting the appropriate coordinates to zero. After one coordinate of a block is scaled to $1$, such a restriction is $1+u_1+\dots+u_s$ with the $u_i$ invertible orbit coordinates, so each nonempty zero locus is smooth on the orbit. For $c\ge1$ the two extreme blocks are distinct, the two restrictions involve disjoint sets of orbit coordinates, and their differentials are independent wherever both vanish. Both vanish somewhere only if both extreme blocks have at least two elements, so $5\ge2+2+(c-1)$ and $c\le2$. For $c=2$ the block sizes are $(2,1,2)$, there are $\binom52\cdot3=30$ such ordered partitions, and on each orbit the common zero is the single point where both coordinate ratios equal $-1$.

On the dense torus, both differentials vanish on the Euler vector field along $\Phi_+=\Phi_-=0$, so their dependence can be tested on the affine cone, where it gives $x_i^{2}=x_j^{2}$ for all $i,j$. Then $x_i=\pm x_1$, and $\Phi_+=0$ would make a sum of five signs vanish in $\F_7$; such a sum is one of $\pm1,\pm3,\pm5$, which are nonzero modulo $7$. Hence $\mathcal D_\pm$ are smooth and meet transversely everywhere, and transversely to every orbit. Each is the closure of an irreducible hyperplane section of the torus, or of its image under inversion, and the restrictions above show that no boundary divisor is a component; so both are geometrically irreducible.
\end{proof}

\begin{theorem}\label{thm:semistable}
There is a regular, projective, flat scheme $\mathcal Y$ over $\Z_7$ with generic fibre $Y_{\Q_7}$ whose special fibre is a reduced divisor with simple normal crossings having exactly two irreducible components, both smooth.
\end{theorem}
\begin{proof}
Call a toric divisor of $\mathcal P$ \emph{selected} if the restriction of $\Phi_-$ to it has exactly two terms; in the chart \eqref{eq:charts} the divisor $y=0$ is selected, with $\Phi_-|_{y=0}=1+x$. There are ten selected divisors, no two of them meet (their rays are indexed by subsets of the same cardinality, while the rays of a cone of the Weyl fan form a chain), and the ten subschemes
\[
 \mathcal S_j=(\text{selected divisor})\cap(\Phi_-=0)\subset\mathcal X,\qquad\text{locally } (y,\,1+x)=(y,\,\Phi_-),
\]
are therefore disjoint. On the generic fibre they are the ten surfaces of \cite[Definition~3.15, equation~(19) and Lemma~3.16]{HV}, whose blow-up is $Y$ \cite[Definition~3.18]{HV}. Put $\mathcal X'=\operatorname{Bl}_{\coprod_j\mathcal S_j}\mathcal X$, let $\mathcal D_-'\subset\mathcal X'$ be the strict transform of $\mathcal D_-$ with its reduced structure, and put $\mathcal Y=\operatorname{Bl}_{\mathcal D_-'}\mathcal X'$. Both blow-ups are projective and are defined by global ideals; the second centre lies in the special fibre, so the generic fibre of $\mathcal Y$ is $Y_{\Q_7}$, which is smooth because $-7\notin\{1,9,25\}$ \cite[Lemma~3.7]{HV}.

It remains to describe $\mathcal Y$ near its special fibre. Let $\mathbf x$ be a point of $\mathcal X_{\F_7}$. If only one of $\Phi_\pm$ vanishes at $\mathbf x$, the other is a unit, $\mathcal X$ is smooth over $\Z_7$ at $\mathbf x$, each centre is either empty or a Cartier divisor near $\mathbf x$, and neither blow-up changes a neighbourhood of $\mathbf x$. Otherwise $\mathbf x\in\mathcal D_-\cap\mathcal D_+$ lies on $c\in\{0,1,2\}$ boundary divisors, and by Lemma~\ref{lem:transverse} there are \'etale local coordinates on $\mathcal P$ over $\Z_7$ consisting of $\Phi_-$, $\Phi_+$, boundary coordinates $z_1,\dots,z_c$ and $2-c$ further coordinates, which play no role and are suppressed. In these coordinates $\mathfrak m$ is the product of $z_1\cdots z_c$ and a unit. For $c\ge1$ we multiply $z_1$ by this unit, so that $\mathcal X$ is given by
\[
 \Phi_-\Phi_++7\,z_1\cdots z_c=0;
\]
for $c=0$ the equation is $\Phi_-\Phi_+=7\cdot(\text{unit})$. In the charts below, $\kappa$, $\kappa'$, $\kappa_1$ and $\kappa_1'$ denote the new coordinates of a blow-up.

\emph{Case $c=0$.} The equation $\Phi_-\Phi_+=7\cdot(\text{unit})$ is regular with special fibre $\Phi_-\Phi_+=0$. No centre $\mathcal S_j$ passes through $\mathbf x$, and the ideal $(7,\Phi_-)=(\Phi_-)$ is principal, so nothing changes.

\emph{Case $c=1$, $\mathbf x\in\mathcal S_j$.} Write $z=z_1$; the equation is $\Phi_-\Phi_++7z=0$ and the first centre is $(\Phi_-,z)$. The blow-up has the chart $\Phi_-=z\kappa$, with equation $\kappa\Phi_++7=0$, and the chart $z=\Phi_-\kappa'$, with equation $\Phi_++7\kappa'=0$. The second chart is smooth over $\Z_7$ and does not meet $\mathcal D_-'$. In the first chart $7=-\kappa\Phi_+$, the special fibre is $\kappa\Phi_+=0$, and $\mathcal D_-'=(\kappa)$ is a Cartier divisor, so the second blow-up is an isomorphism.

\emph{Case $c=1$, $\mathbf x\notin\bigcup_j\mathcal S_j$.} Write $z=z_1$. The first blow-up does nothing, and the second is the blow-up of $(7,\Phi_-)$ in $\Phi_-\Phi_++7z=0$. Its charts are $\Phi_-=7\kappa$, with equation $\kappa\Phi_++z=0$, smooth over $\Z_7$, and $7=\Phi_-\kappa'$, with equation $\Phi_++\kappa'z=0$; eliminating $\Phi_+$ leaves free coordinates $\Phi_-,\kappa',z$ subject to $7=\Phi_-\kappa'$.

\emph{Case $c=2$.} Exactly one of the two boundary divisors through $\mathbf x$ is selected; let $y$ be its coordinate and $z$ the other, so that the equation is $\Phi_-\Phi_++7yz=0$ and the first centre is $(\Phi_-,y)$. The blow-up has the chart $\Phi_-=y\kappa$, with equation $\kappa\Phi_++7z=0$, and the chart $y=\Phi_-\kappa'$, with equation $\Phi_++7\kappa'z=0$. The second chart is smooth over $\Z_7$ and does not meet $\mathcal D_-'$: the dense open subset $y\ne0$ of $\mathcal D_-$ lies in the first chart, where its closure is $(7,\kappa)$. In the first chart, the blow-up of $(7,\kappa)$ has the chart $\kappa=7\kappa_1$, with equation $\kappa_1\Phi_++z=0$, smooth over $\Z_7$, and the chart $7=\kappa\kappa_1'$, with equation $\Phi_++\kappa_1'z=0$; eliminating $\Phi_+$ leaves free coordinates $\kappa,\kappa_1',z,y$ subject to $7=\kappa\kappa_1'$.

In every chart the displayed equation is that of the blow-up and not merely of a transform: the chart ring is the subring of the localization generated by the ratios of the generators of the centre, the displayed hypersurface is integral, and the factor removed is a nonzerodivisor. Hence $\mathcal Y$ is regular and flat over $\Z_7$, and every point of its special fibre has a neighbourhood which is smooth over $\Z_7$ or in which $7$ is, up to a unit, the product of two members of a regular system of parameters (namely $\Phi_-\Phi_+$, $\kappa\Phi_+$, $\Phi_-\kappa'$ or $\kappa\kappa_1'$). We also have to exclude an exceptional component lying entirely over the boundary. Over the double locus in the torus both modifications are isomorphisms. On an orbit of codimension one the double locus has dimension $4-1-2=1$, by transversality. In each of the two cases $c=1$ just one blow-up can have positive-dimensional fibre; its ideal has two generators, so each fibre embeds in $\mathbb P^1$. The inverse image of this stratum therefore has dimension at most two. For $c=2$ the base consists of finitely many points. Each of the two blow-ups has fibres of dimension at most one, so the composite again has fibres of dimension at most two. As every component of the special fibre of the regular flat fourfold has dimension three, none can lie over these strata. Thus the only components are the two strict transforms of $\mathcal D_\pm$. They are irreducible by Lemma~\ref{lem:transverse}, and the charts give smoothness and multiplicity one for each.
\end{proof}

\begin{corollary}\label{cor:squarezero}
For every prime $\ell\ne7$, every $n$ and every $g\in I_7$, the action of $g$ on $H^n_{\mathrm{\acute et}}(Y_{\overline{\Q}_7},\Q_\ell)$ satisfies $(g-1)^2=0$. The same identity holds on $V_\ell$, on every $G_7$-stable $\Z_\ell$-lattice in $V_\ell$, and on every subquotient of the reduction of such a lattice modulo $\ell$.
\end{corollary}
\begin{proof}
For the strictly semistable model $\mathcal Y$, the inertia group acts on $H^n$ unipotently through its tame $\ell$-adic quotient, $g=\exp(\mathsf t_\ell(g)N)$, where $N$ is the monodromy operator and $\mathsf t_\ell\colon I_7\to\Z_\ell(1)$ is the tame character, and the weight spectral sequence of Rapoport and Zink \cite[Section~2]{RZ} has $E_1^{-r,n+r}$ built from the cohomology of the intersections of $r+2k+1$ components of the special fibre, $k\ge\max(0,-r)$. As there are two components, $E_1^{-r,\ast}=0$ unless $r\in\{-1,0,1\}$. The operator $N$ is induced by a morphism of spectral sequences which maps the column $-r$ to the column $-r+2$. Hence the abutment filtration $H^n=\mathcal H^{-1}\supseteq\mathcal H^{0}\supseteq\mathcal H^{1}\supseteq\mathcal H^{2}=0$ satisfies $N(\mathcal H^{i})\subseteq\mathcal H^{i+2}$, so $N^2=0$ and $(g-1)^2=(\mathsf t_\ell(g)N)^2=0$. A polynomial identity in $g$ passes to the $G_{10}$-invariants $V_\ell$, to stable lattices, to their reductions and to subquotients.
\end{proof}

\subsection{Splitting at \texorpdfstring{$7$}{7} under square-zero inertia}\label{subsec:sqz}
The next statement converts Corollary~\ref{cor:squarezero} into a local splitting. It is the local condition at $7$ in the Selmer groups of Section~\ref{sec:grouped}.

\begin{proposition}\label{prop:sqz}
Let $Z$ be an $\F[G_7]$-module of dimension four whose composition factors are $\mathbf 1$, $\eps$ and the two factors of $R|_{G_7}$, and which has $R|_{G_7}$ as a subquotient. Assume $(g-1)^2=0$ on $Z$ for every $g\in I_7$. Then $Z=Z_{12}\oplus Z_{34}$ as $G_7$-modules, where $Z_{12}$ and $Z_{34}$ are the sums of the eigenspaces of $\mathsf f_7$ with eigenvalues $\{1,2\}$ and $\{3,4\}$ respectively, and $Z_{34}\simeq R|_{G_7}$. In particular, every exact sequence $0\to\mathsf B\to Z\to R\to0$ of $\F[G_7]$-modules, with $\mathsf B$ an extension of $\mathbf 1$ by $\eps$, splits.
\end{proposition}
\begin{proof}
All composition factors of $Z|_{I_7}$ are trivial, so $I_7$ acts through a unipotent $5$-group; the pro-$7$ wild inertia acts trivially and $I_7$ acts through the image of $\tau_7$. Put $N=\tau_7-1$. Since $N^2=0$, $\tau_7^{\,7}=1+7N=1+2N$, and the tame relation gives $\mathsf f_7N\mathsf f_7^{-1}=2N$. By Lemma~\ref{lem:tate} and $\eps(\mathsf f_7)=2$, the characteristic polynomial of $\mathsf f_7$ on $Z$ is $(T-1)(T-2)(T-3)(T-4)$; for $i\in\F^\times$ let $Z_i$ be the eigenline for the eigenvalue $i$. Then $N(Z_i)\subseteq Z_{2i}$, so $N$ consists of four maps
\[
 Z_1\xrightarrow{\ N_1\ }Z_2\xrightarrow{\ N_2\ }Z_4\xrightarrow{\ N_4\ }Z_3\xrightarrow{\ N_3\ }Z_1 .
\]
In the subquotient $R$ the operator $\tau_7-1$ maps the eigenline for $4$ onto the eigenline for $3$ (Lemma~\ref{lem:tate}); these eigenlines are the images of $Z_4$ and $Z_3$, so $N_4\ne0$. From $N^2=0$ we get $N_4N_2=0$ and $N_3N_4=0$, hence $N_2=N_3=0$ because $N_4$ is an isomorphism of lines. Thus $\mathsf f_7$ and $\tau_7$ preserve $Z_{12}=Z_1\oplus Z_2$ and $Z_{34}=Z_3\oplus Z_4$, and $Z_{34}$, with eigenvalues $3,4$ and $N_4\ne0$, is isomorphic to $R|_{G_7}$. In an extension of $R$ by $\mathsf B$ the submodule $\mathsf B$ has eigenvalues $1,2$, so $\mathsf B=Z_{12}$ and $Z_{34}$ is a complement.
\end{proof}

\subsection{The modules at \texorpdfstring{$5$}{5}}\label{subsec:five}
At $5$ the curve $E$ has good supersingular reduction, and Serre's description of the inertia action applies. Let $\Iw\subset I_5$ be the wild inertia group and $\eps_2\colon I_5\to\F_{25}^\times$ a fundamental character of level two; it has order $24$, and $\eps|_{I_5}=\eps_2^{6}$.

\begin{lemma}\label{lem:inertia5}
The group $\Iw$ acts trivially on $E[5]$, and $E[5]\otimes\F_{25}\simeq\eps_2\oplus\eps_2^{5}$ as a representation of $I_5$. Consequently
\[
 Q\otimes\F_{25}\simeq\eps_2^{7}\oplus\eps_2^{11},\qquad
 R\otimes\F_{25}\simeq\eps_2^{13}\oplus\eps_2^{17},\qquad
 R(1)\otimes\F_{25}\simeq\eps_2^{19}\oplus\eps_2^{23}
\]
on $I_5$. The $\F[I_5]$-modules $\mathbf 1$, $Q$ and $R$ are simple and pairwise nonisomorphic, and
\[
 H^0(\Q_5,W)=H^2(\Q_5,W)=0,\qquad \dim H^1(\Q_5,W)=2\qquad(W\in\{R,Q\}).
\]
Restriction $H^1(\Q_5,R)\to H^1(\Iw,R)$ is injective.
\end{lemma}
\begin{proof}
The first sentence is \cite[Proposition~12]{Serre72}, which applies because $\Q_5$ is absolutely unramified and the reduction is supersingular. The exponents follow from $Q=E[5]\otimes\eps$, $R=E[5]\otimes\eps^2$ and $\eps=\eps_2^6$ on $I_5$. None of the exponents is divisible by $24$, and no character $\eps_2^{j}$ occurring takes values in $\F^\times$; so the three modules are simple over $\F$, pairwise nonisomorphic, and $W^{I_5}=0$ for $W\in\{R,Q,R(1)\}$. This gives $H^0(\Q_5,W)=0$ for these $W$, then $H^2(\Q_5,R)=H^2(\Q_5,Q)=0$ by (LD), and $\dim H^1(\Q_5,W)=2$ by (LE). For the last assertion, the kernel of restriction to $\Iw$ is $H^1(G_5/\Iw,R)$; it vanishes because $H^1(G_5/I_5,R^{I_5})=0$ and $H^1(I_5/\Iw,R)=0$, the group $I_5/\Iw$ having pro-order prime to $5$.
\end{proof}

\begin{lemma}\label{lem:FLext}
With the notation of Section~\textup{\ref{subsec:FL}}:
\begin{enumerate}
\item[(i)] $\operatorname{Ext}^1_{\mathrm{FL}}(\F\langle0\rangle,M_+)=0$ whenever $\operatorname{Fil}^1M_+=M_+$; in particular for $M_+=\F\langle3\rangle$ and $M_+=M_R$.
\item[(ii)] $\operatorname{Ext}^1_{\mathrm{FL}}(M_R,\F\langle3\rangle)=0$.
\item[(iii)] $\operatorname{Ext}^1_{\mathrm{FL}}(M_R,\F\langle0\rangle)$ has dimension two, so $H^1_{\mathrm{FL}}(\Q_5,\operatorname{Hom}(R,\mathbf 1))=H^1(\Q_5,Q)$.
\end{enumerate}
In terms of Galois modules: a Fontaine--Laffaille extension of $\mathbf 1$ by $\eps$ or by $R$ splits over $\Q_5$, a Fontaine--Laffaille extension of $R$ by $\eps$ splits over $\Q_5$, and every extension of $R$ by $\mathbf 1$ over $\Q_5$ is Fontaine--Laffaille.
\end{lemma}
\begin{proof}
(i) Let $0\to M_+\to M\to\F\langle0\rangle\to0$ be exact. Since $\operatorname{Fil}^1M_+=M_+$, $\varphi_0$ vanishes on $M_+$. Let $m\in M$ lift the generator; then $\varphi_0(m)=m+m_+$ with $m_+\in M_+$, and $m'=m+m_+$ satisfies $\varphi_0(m')=m'$. By exactness $\operatorname{Fil}^iM=\operatorname{Fil}^iM_+$ for $i\ge1$, so $\F m'$ is a subobject isomorphic to $\F\langle0\rangle$ and the sequence splits.

(ii) Let $0\to\F\langle3\rangle\to M\to M_R\to0$ be exact and let $m_0$ generate $\F\langle3\rangle$, so $\varphi_3(m_0)=m_0$ and $\varphi_i(m_0)=0$ for $i<3$. Choose a basis $(m_1,m_2)$ of $M_R$ with $m_2\in\operatorname{Fil}^2M_R$ and lifts $\tilde m_1\in\operatorname{Fil}^1M=M$, $\tilde m_2\in\operatorname{Fil}^2M$. The vectors $\varphi_1(m_1),\varphi_2(m_2)$ form a basis of $M_R$, because $\varphi_1(m_2)=5\varphi_2(m_2)=0$ and the images of the $\varphi_i$ span; let $(\varsigma_{ij})$ be the invertible matrix expressing them in the basis $(m_1,m_2)$. Then $\varphi_1(\tilde m_1)=\varsigma_{11}\tilde m_1+\varsigma_{21}\tilde m_2+\varsigma_1m_0$ and $\varphi_2(\tilde m_2)=\varsigma_{12}\tilde m_1+\varsigma_{22}\tilde m_2+\varsigma_2m_0$ for some $\varsigma_1,\varsigma_2\in\F$. For $\varsigma_1',\varsigma_2'\in\F$ the span $M'$ of $\tilde m_1+\varsigma_1'm_0$ and $\tilde m_2+\varsigma_2'm_0$ is stable under the $\varphi_i$ exactly when $\varsigma_{11}\varsigma_1'+\varsigma_{21}\varsigma_2'=\varsigma_1$ and $\varsigma_{12}\varsigma_1'+\varsigma_{22}\varsigma_2'=\varsigma_2$, since $\varphi_1(m_0)=\varphi_2(m_0)=0$. This system has a solution, and then $M'$, with the induced filtration, is a subobject mapping isomorphically onto $M_R$.

(iii) Let $0\to\F\langle0\rangle\to M\to M_R\to0$ be exact, with $m_0$ a generator of the subobject. Since $\operatorname{Fil}^1\F\langle0\rangle=0$, the map $\operatorname{Fil}^1M\to M_R$ is an isomorphism; let $m\mapsto\tilde m$ denote its inverse and let $(m_1,m_2)$ be a basis of $M_R$ as in (ii). The structure of $M$ is determined by the pair $(\varsigma_1,\varsigma_2)\in\F^2$ defined by $\varphi_1(\tilde m_1)=\widetilde{\varphi_1(m_1)}+\varsigma_1m_0$ and $\varphi_2(\tilde m_2)=\widetilde{\varphi_2(m_2)}+\varsigma_2m_0$, together with $\varphi_0(m_0)=m_0$, $\varphi_0|_{\operatorname{Fil}^1M}=0$ and $\varphi_1(\tilde m_2)=0$; every pair defines an object, an isomorphism of extensions preserves the lifts and hence the pair, and Baer sum adds the pairs. So the extension group is $\F^2$. It injects into $H^1(\Q_5,\operatorname{Hom}(R,\mathbf 1))=H^1(\Q_5,Q)$, which has dimension two by Lemma~\ref{lem:inertia5}.
\end{proof}

\section{Global cohomology and two Selmer groups}\label{sec:selmer}

The reducibility argument needs three global facts: the cohomology of $\GS$ with scalar coefficients, the vanishing of the $5$-Selmer group of the twist $E^{(5)}$, and the dimension of a Selmer group of $Q$. The first is elementary; the other two rest on exact modular symbols and on the signed Iwasawa theory of Kobayashi at the supersingular prime $5$.

\subsection{Scalar coefficients}\label{subsec:scalar}
Let $\epsilon_{25}:G_{\Q}\to(\Z/25\Z)^\times$ be the character giving the action on the $25$th roots of unity. Fix the additive character
\[
 \psi_{25}(g)=\frac{b^4-1}{5}\bmod5,\qquad b\equiv\epsilon_{25}(g)\pmod{25}.
\]
Fermat's theorem gives $5\mid b^4-1$, and changing the integer representative $b$ changes $b^4$ by a multiple of $25$. Multiplying representatives adds these quotients modulo $5$, since both fourth powers are $1$ modulo $5$. The value at the residue $6$ is $4$, so this fixes a generator.
For $n\in\Q^\times$, write $v(n)$ for the valuation with $v(v)=1$ at the rational prime $v$. If $5\mid v(n)$ at every finite prime $v\notin\Sigma$, choose $b_n\in\overline{\Q}$ with $b_n^5=n$. The Kummer class $[n]\in H^1(\GS,\F(1))$ is represented by $g\mapsto g(b_n)/b_n$ in $\mu_5$. Changing $b_n$ by a fifth root of unity adds a coboundary in additive notation. Fix a primitive fifth root $\zeta$ to write elements of $\mu_5$ in the coordinate $i\mapsto\zeta^i$ of $\F(1)$.

\begin{lemma}\label{lem:scalar}
\begin{enumerate}
\item[(i)] $H^1(\GS,\F)$ is one-dimensional, generated by the character $\psi_{25}$ which cuts out the subfield of degree five of $\Q(\mu_{25})$. This character is unramified at $2$ and $7$, satisfies $\psi_{25}(\Frob_7)=0$, and is nonzero on the wild inertia group $\Iw$.
\item[(ii)] $H^1(\GS,\F(1))=\F[2]\oplus\F[5]\oplus\F[7]$. The kernel of restriction to $G_5$ is $\F[7]$; the class $[7]$ restricts to zero at $2$ and to a generator of $H^1(\Q_7,\F(1))$.
\item[(iii)] $H^2(\GS,\F)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By the Kronecker--Weber theorem a homomorphism $\GS\to\F$ factors through $(\Z/2^n)^\times\times(\Z/5^n)^\times\times(\Z/7^n)^\times$ for some $n$. Only the middle factor has a quotient of order five, and that quotient factors through $(\Z/25)^\times$. The kernel of $(\Z/25)^\times\to\Z/5$ is the subgroup of order four, which contains $7$ because $7^4=2401\equiv1\pmod{25}$. The extension of $\Q_5$ cut out by $\psi_{25}$ is totally and wildly ramified.

(ii) Since $\Z$ is a principal ideal domain, Kummer theory identifies $H^1(\GS,\mu_5)$ with the classes in $\Q^\times/\Q^{\times5}$ of the numbers $\pm2^i5^j7^k$, and $-1$ is a fifth power. The number $2^i5^j7^k$ is a fifth power in $\Q_5$ exactly when $5\mid j$ and $(2^i7^k)^4\in1+25\Z_5$; as $7^4\equiv1$ and $2^4=16$ has order five modulo $25$, this means $5\mid i$ and $5\mid j$. Every element of $\Z_2^\times$ is a fifth power, and $v_7(7)=1$.

(iii) For $v\in\{2,5,7\}$ the field $\Q_v$ contains no primitive fifth root of unity, so $H^2(\Q_v,\F)=0$ by (LD). By (PT), $\Sha^2_\Sigma(\F)$ is dual to $\Sha^1_\Sigma(\F(1))$. A class $\pm2^i5^j7^k$ which is locally a fifth power at $2$, $5$ and $7$ has $i\equiv j\equiv k\equiv0\pmod5$ by (ii), so $\Sha^1_\Sigma(\F(1))=0$ and $H^2(\GS,\F)=\Sha^2_\Sigma(\F)=0$.
\end{proof}

\subsection{Exact twisted modular symbols}\label{subsec:manin}
Let $K_{\mu}=\Q(\mu_5)$. The nontrivial characters of $\operatorname{Gal}(K_{\mu}/\Q)\simeq(\Z/5)^\times$ are the quadratic character $\chi_5$ and two characters $\chi_4,\bar\chi_4$ of order four; they take values in $\Q(i)$, and we fix an embedding $\Q(i)\hookrightarrow\Q_5$, through which they are also regarded as characters with values in $\Z_5^\times$. For a character $\psi$ of $\operatorname{Gal}(K_{\mu}/\Q)$ write $\mathfrak g(\psi)=\sum_{j=1}^4\psi(j)\exp(2\pi i j/5)$ for its Gauss sum, and $\Omega_E^{\pm}$ for the real and imaginary N\'eron periods of $E$. Let $E_0\colon y^2+xy+y=x^3+4x-6$, the model of $X_0(14)$ with origin the cusp $\infty$ (Cremona label $14\mathrm a1$, LMFDB label \texttt{14.a6}, \cite{LMFDB}). Choose the character ordering $\chi_4(2)=i$ and $\bar\chi_4(2)=-i$. The quotient of $E_0$ by the subgroup generated by the point $(2,2)$ of order three is the curve $y^2+xy+y=x^3-171x-874$, and the quotient of the latter by the point $(15,-8)$ of order two is $E$, by V\'elu's formulas \cite{Velu}; this gives an isogeny $E_0\to E$ of degree six.

\begin{proposition}\label{prop:Lvalues}
For each nontrivial character $\psi$ of $\operatorname{Gal}(K_{\mu}/\Q)$, the number
\[
 L^{\mathrm{alg}}(E,\psi)=\frac{5}{\mathfrak g(\psi)}\cdot\frac{L(E,\psi,1)}{\Omega_E^{\psi(-1)}}\in\Q(i)
\]
is a unit at every prime of $\Q(i)$ above $5$.
\end{proposition}
\begin{proof}
Let $f_2(z)=\sum_nB_nq^n$ and $\omega_{f_2}=2\pi i f_2(z)\,\dd z$ on $X_0(14)$. For a character $\psi$ put $C_\psi=\sum_{j=1}^4\psi(j)\{j/5,\infty\}$ in the homology of $X_0(14)$ relative to the cusps, with coefficients in $\Z[i]$; the standard computation with Gauss sums (Birch's formula, see \cite[Chapter~I, \S8]{MTT}) gives $\int_{C_\psi}\omega_{f_2}=-\mathfrak g(\psi)L(f_2,\bar\psi,1)$. We compute $C_\psi$ exactly with Manin symbols \cite{Manin72}, \cite[Chapter~3]{SteinMF}. The symbols $[c:d]$, $(c:d)\in\mathbb P^1(\Z/14)$, are $24$ in number and satisfy $[c:d]+[d:-c]=0$ and $[c:d]+[d:-c-d]+[-c-d:c]=0$; because $\Gamma_0(14)$ has no elliptic elements, these relations present the relative homology over $\Z$. The relation matrix has rank $19$ with all elementary divisors equal to $1$, so the quotient is free of rank $5$. For reproducibility, use the lexicographically least representative $(c,d)$, with $0\le c,d<14$, in each orbit of multiplication by $(\Z/14)^\times$. Sort these pairs lexicographically and index them starting at zero. The free columns of the row-reduced relation matrix are $1,20,21,22,23$. Write coordinates in this ordered basis as row vectors and order the four cusps by the gcd of their denominators with $14$, in the order $1,2,7,14$. The boundary and complex conjugation then act, respectively, by right multiplication by
\[
\begin{pmatrix}
 1&0&0&-1\\-1&1&0&0\\-1&1&0&0\\-1&0&1&0\\0&-1&1&0
\end{pmatrix},
\qquad
\begin{pmatrix}
1&0&0&0&0\\0&-1&1&1&-1\\0&0&1&0&0\\0&0&0&1&0\\0&0&0&0&1
\end{pmatrix}.
\]
Indeed $[c:d]=\{g0,g\infty\}$ for a determinant-one matrix $g$ with bottom row $(c,d)$. Its boundary is the cusp of denominator $c$ minus the cusp of denominator $d$, and conjugation replaces $[c:d]$ by $[-c:d]$. Taking the two integral eigenspaces in the boundary kernel yields
\begin{align*}
 H_1(X_0(14),\Z)^{+}&=\Z\,\mathsf g_+,&\mathsf g_+&=(0,0,1,-1,1),\\
 H_1(X_0(14),\Z)^{-}&=\Z\,\mathsf g_-,&\mathsf g_-&=(0,2,-1,-1,1).
\end{align*}
For $j=1,2,3,4$, reverse the successive Farey paths
\[
(\infty,0,1/5),\quad(\infty,0,1/2,2/5),\quad
(\infty,1,1/2,3/5),\quad(\infty,1,4/5).
\]
For a step $a/b\longrightarrow c/d$, the forward edge contributes
$[d:(cb-ad)b]$, since the matrix with columns $(c,d)^t$ and
$(cb-ad)(a,b)^t$ has determinant one. Reducing the negatives of the four path sums in the preceding basis gives, in order,
\[
\begin{pmatrix}
-1&-1&1&0&0\\ -1&0&-1&1&-1\\
-1&0&-1&1&-1\\ -1&1&0&-1&1
\end{pmatrix}.
\]
Multiplying the rows by the character values and adding yields
\[
 C_{\chi_5}=(0,0,3,-3,3)=3\,\mathsf g_+,\qquad C_{\chi_4}=C_{\bar\chi_4}=(0,-2,1,1,-1)=-\mathsf g_- .
\]
Hence $\mathfrak g(\psi)L(f_2,\bar\psi,1)$ is $-3$ or $+1$ times the period of $\omega_{f_2}$ along a generator of $H_1(X_0(14),\Z)^{\psi(-1)}$.

It remains to compare this period with $\Omega_E^{\pm}$ up to units at $5$. The curve $X_0(14)$ has a smooth proper model over $\Z_5$, and by the $q$-expansion principle the differential $\omega_{f_2}$, whose expansion at $\infty$ is $\sum B_nq^{n}\,\dd q/q$ with $B_1=1$, generates the module of global differentials of this model; so $\omega_{f_2}$ is a N\'eron differential of $E_0$ up to a unit of $\Z_5$. The period of a N\'eron differential along a generator of $H_1(\ \cdot\ ,\Z)^{\pm}$ is $\Omega^{\pm}$ up to a factor $1$ or $2$. Finally the isogeny $E_0\to E$ has degree $6$, prime to $5$, and changes N\'eron differentials and period lattices by factors dividing $6$, while $L(E,\psi,s)=L(f_2,\psi,s)$. Since $\mathfrak g(\psi)\mathfrak g(\bar\psi)=\psi(-1)5$, the number $L^{\mathrm{alg}}(E,\bar\psi)$ is, up to units at $5$, equal to $3$ or $1$; and $\bar\psi$ runs through all nontrivial characters when $\psi$ does.
\end{proof}

\subsection{Selmer vanishing}\label{subsec:SV}
For a number field $\mathcal K$ let $\operatorname{Sel}_{5^\infty}(E/\mathcal K)$ and $\operatorname{Sel}_5(E/\mathcal K)$ be the usual Selmer groups, defined by the local Kummer images. The Iwasawa-theoretic input is the following; the numbering of \cite{KobayashiPre} is that of the preprint, whose conventions we follow. In the published version \cite{Kobayashi} the cyclotomic tower is indexed with a shift by one, which exchanges the roles of the plus and the minus Selmer groups. For even characters the statement below is \cite[Proposition~6.4]{Dummigan}, derived there from \cite[Theorems~2.2, 4.1 and~9.3]{Kobayashi} and \cite{KO}; the odd characters of order four are needed in Theorem~\ref{thm:SelQ}.

\begin{proposition}\label{prop:iwasawa}
For every nontrivial character $\psi$ of $\operatorname{Gal}(K_{\mu}/\Q)$, the $\psi$-eigenspace of $\operatorname{Sel}_{5^\infty}(E/K_{\mu})$ is zero.
\end{proposition}
\begin{proof}
Write $T_5E=\varprojlim_n E[5^n]$ and $T_5\mu=\varprojlim_n\mu_{5^n}$, with transition maps multiplication by five and fifth power, respectively. First, $G_{\Q}\to\operatorname{GL}(T_5E)$ is surjective. Indeed, in a basis of $T_5E$ whose first vector spans $T_5\mu$ at the place $7$, the inertia group $I_7$ acts through the full group of matrices $\bigl(\begin{smallmatrix}1&y\\0&1\end{smallmatrix}\bigr)$, $y\in\Z_5$, because the valuation $2$ of the Tate parameter is a unit of $\Z_5$. By Lemma~\ref{lem:image} some $g\in G_{\Q}$ moves the image of $T_5\mu/5T_5\mu$ in $E[5]$; in the basis formed by a generator of $T_5\mu$ and its image under $g$, the image of $G_{\Q}$ contains all upper and all lower unipotent matrices, hence $\operatorname{SL}_2(\Z_5)$; and the determinant is the surjective cyclotomic character.

Use $K_n^{\rm cyc}=\Q(\mu_{5^n})$ for $n\ge1$, with $K_1^{\rm cyc}=K_{\mu}$ and $K_\infty^{\rm cyc}=\bigcup_{n\ge1}K_n^{\rm cyc}$. Write $\Lambda=\Z_5[[T]]$, where $1+T$ represents a topological generator of $\operatorname{Gal}(K_\infty^{\rm cyc}/K_{\mu})$. For a nontrivial character $\eta$ of $\operatorname{Gal}(K_{\mu}/\Q)$ let
$X^-_\eta$ denote the $\eta$-component of the Pontryagin dual of the minus signed Selmer group, in the convention of \cite{KobayashiPre}. For a discrete $5$-primary group $D$ the dual here is $\operatorname{Hom}_{\mathrm{cont}}(D,\Q_5/\Z_5)$, with the contragredient action. The $\eta$-component is the image of the idempotent $\tfrac14\sum_{s\in\operatorname{Gal}(K_{\mu}/\Q)}\eta(s)^{-1}s$. Its denominator is a unit in $\Z_5$. By Theorem~5.2.6 there both signed duals are finitely generated torsion over $\Lambda$. For a finitely generated torsion $\Lambda$-module $M$, its characteristic ideal $\operatorname{char}_\Lambda(M)$ is the product of the height-one primes $\mathfrak p$ to the powers $\operatorname{length}_{\Lambda_{\mathfrak p}}(M_{\mathfrak p})$. Let $L_5^-(E,\eta,T)$ denote Kobayashi's signed $5$-adic $L$-function in this character component. By Theorem~5.3.2 and Theorem~5.2.2(v) there, surjectivity on $T_5E$ makes the exponent of $5$ in the divisibility zero, giving
\[
 \operatorname{char}_\Lambda(X^-_\eta)\supseteq
      (L^-_5(E,\eta,T)).
\]
In the Gauss-sum convention above, equation (3.1.4) of \cite{KobayashiPre} evaluates the constant term as
\[
 L^-_5(E,\eta,0)=
 -\frac{5}{\mathfrak g(\bar\eta)}
       \frac{L(E,\bar\eta,1)}{\Omega_E^{\eta(-1)}} .
\]
Here $\eta^{-1}=\bar\eta$. The parity in the period is unchanged by inversion. Proposition~\ref{prop:Lvalues} thus gives a unit for every nontrivial $\eta$, including both order-four characters. The power series is a unit of $\Lambda$, so $X^-_\eta$ has no support at a height-one prime. A finitely generated torsion module over the two-dimensional local ring $\Z_5[[T]]$ with that property has finite length, hence finite cardinality.

To exclude this finite submodule apply \cite[Main Theorem~1.3, Theorem~4.8]{KO} with the authors' base fields $F=F'=\Q$, so that $F_0=K_{\mu}$. Their supersingular set is $\{5\}$, since $E/\Q$ has good supersingular reduction at $5$. The base change $F/F'$ is trivial and its completion is $\Q_5$. We have $a_5(E)=0$. Their final hypothesis is $\Lambda$-torsion of both signed duals, given by Kobayashi's Theorem~5.2.6 for the full signed groups. For the sign, their $F_N$ equals $K_{N+1}^{\rm cyc}$. At level $n=N+1$ the minus trace condition in \cite[Definition~5.1.2]{KobayashiPre} requires $\operatorname{Tr}_{n/m}P\in E(K_{m-1,v}^{\rm cyc})$ for even $m$ with $2\le m\le n$, where $v$ denotes the place over $5$. Set $j=m-2$. This becomes $\operatorname{Tr}_{F_N/F_{j+1}}P\in E(F_{j,v})$ for even $0\le j\le N-1$, precisely the plus condition of \cite[Definition~2.1]{KO} at that place. Thus the cited absence of nonzero finite $\Lambda$-submodules applies to the dual used here and $X^-_\eta=0$.

At $n=1$ the minus trace condition is empty. To see the injection at this level directly, the kernel of restriction on global $H^1$ lies in $H^1(\operatorname{Gal}(K_\infty^{\rm cyc}/K_{\mu}),E[5^\infty](K_\infty^{\rm cyc}))$ by inflation--restriction. The latter coefficient module vanishes. Indeed, the image of $G_{K_\infty^{\rm cyc}}$ on $T_5E$ contains $\operatorname{SL}_2(\Z_5)$ by the full image and the determinant description of the cyclotomic extension. The upper unipotents fix the first coordinate line of $E[5]$ and the lower unipotents the second. Their intersection is $0$, and any nonzero rational point of $5$-power order would yield a point of order five by multiplication. At $5$ the points in the first layer satisfy the higher minus trace conditions: the field trace of a base point is a multiple of that point and belongs to every intermediate layer. Away from $5$ the local Kummer maps commute with restriction. The ordinary Selmer group at $K_{\mu}$ thus maps injectively to the signed group, in agreement with \cite[Proposition~5.4.1]{KobayashiPre}. Under Pontryagin duality the conventional contragredient action sends a character to its inverse. Since all three nontrivial components of the dual vanish, the corresponding three components of the usual Selmer group vanish as asserted.
\end{proof}

\begin{theorem}\label{thm:SV}
\begin{enumerate}
\item[(i)] $\operatorname{Sel}_5(E^{(5)}/\Q)=0$.
\item[(ii)] For every nontrivial character $\psi$ of $\operatorname{Gal}(K_{\mu}/\Q)$, the $\psi$-eigenspace of $\operatorname{Sel}_5(E/K_{\mu})$ is zero.
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:rho} no twist of $E[5]$ by a power of $\eps$ has nonzero invariants under $G_{\Q}$ or under $G_{K_{\mu}}$, so $\operatorname{Sel}_5\to\operatorname{Sel}_{5^\infty}$ is injective for $E$ over $K_{\mu}$ and for $E^{(5)}$ over $\Q$. Part~(ii) follows from Propositions~\ref{prop:Lvalues} and~\ref{prop:iwasawa}. For (i), restriction from $\Q$ to $K_{\mu}$ is injective on $5$-primary Selmer groups because the degree $4$ is prime to $5$, and the isomorphism $E^{(5)}\simeq E$ over $\Q(\sqrt5)\subset K_{\mu}$ carries the image into the $\chi_5$-eigenspace of $\operatorname{Sel}_{5^\infty}(E/K_{\mu})$, which is zero.
\end{proof}

\subsection{Consequences for \texorpdfstring{$R$}{R}}\label{subsec:globalR}
The vanishing of the Selmer group of $E^{(5)}$ determines the global cohomology of $R$.

\begin{proposition}\label{prop:globalR}
One has $H^0(\GS,R)=H^2(\GS,R)=0$ and $\dim H^1(\GS,R)=1$. The restriction map $H^1(\GS,R)\to H^1(\Q_5,R)$ is injective, its image $\mathsf L_5$ is a line in a plane, and
\[
 \mathsf C=H^1(\Q_5,R)/\mathsf L_5
\]
has dimension one. Every nonzero class of $H^1(\GS,R)$ is nonzero on the wild inertia group $\Iw$.
\end{proposition}
\begin{proof}
$H^0$ vanishes by irreducibility. A class in $\Sha^1_\Sigma(R)$ is trivial at $2,5,7$ and unramified elsewhere. Under $R\simeq E^{(5)}[5]$ it lies in $\operatorname{Sel}_5(E^{(5)}/\Q)$, because $E^{(5)}$ has good reduction outside $\{2,5,7\}$ and at a prime $v\nmid 5$ of good reduction the Kummer image is the unramified subgroup. So $\Sha^1_\Sigma(R)=0$ by Theorem~\ref{thm:SV}, and $\Sha^2_\Sigma(R)=0$ by (PT) and $R^\vee(1)\simeq R$. The local groups $H^2(\Q_v,R)$ vanish for $v=2,7$ by Proposition~\ref{prop:local27} and for $v=5$ by Lemma~\ref{lem:inertia5}; hence $H^2(\GS,R)=0$. Complex conjugation has eigenvalues $1,-1$ on $R$, so (GE) gives $\dim H^1(\GS,R)=1$. The kernel of restriction to $G_5$ is $\Sha^1_\Sigma(R)$, since $H^1(\Q_v,R)=0$ for $v=2,7$; so restriction is injective, and the last two assertions follow from Lemma~\ref{lem:inertia5}.
\end{proof}

\subsection{The Selmer group of \texorpdfstring{$Q$}{Q}}\label{subsec:SelQ}
Define
\[
 \operatorname{Sel}_Q=\ker\bigl(H^1(\GS,Q)\longrightarrow H^1(\Q_7,Q)\bigr).
\]
By Proposition~\ref{prop:local27} every class of $\operatorname{Sel}_Q$ is unramified at $2$, and by Lemma~\ref{lem:FLext}(iii) it satisfies the Fontaine--Laffaille condition at $5$ as the class of an extension of $R$ by $\mathbf 1$; no condition at $5$ needs to be imposed.

\begin{theorem}\label{thm:SelQ}
$\dim_{\F}\operatorname{Sel}_Q=1$.
\end{theorem}
\begin{proof}
\emph{Lower bound.} $H^0(\GS,Q)=0$ and $H^0(\GS,Q^\vee(1))=H^0(\GS,R(1))=0$ by irreducibility. By (PT) the map $H^2(\GS,Q)\to\bigoplus_vH^2(\Q_v,Q)$ is surjective, so $\dim H^2(\GS,Q)\ge\dim H^2(\Q_7,Q)=1$ by Proposition~\ref{prop:local27}. Complex conjugation has eigenvalues $1,-1$ on $Q$, so (GE) gives $\dim H^1(\GS,Q)=1+\dim H^2(\GS,Q)\ge2$. As $\dim H^1(\Q_7,Q)=1$, the kernel $\operatorname{Sel}_Q$ has dimension at least one.

\emph{Upper bound.} Since $Q|_{G_{K_{\mu}}}\simeq E[5]$ and $[K_{\mu}:\Q]=4$ is invertible in $\F$, restriction identifies $H^1(\GS,Q)$ with the subspace of $H^1(G_{K_{\mu},\Sigma},E[5])$ on which $\operatorname{Gal}(K_{\mu}/\Q)$ acts through $\eps^{-1}$; this is the eigenspace of one of the two characters of order four, which we denote by $\chi_4^{\ast}\in\{\chi_4,\bar\chi_4\}$. Let $[a]\in\operatorname{Sel}_Q$ and let $[a]_{K_{\mu}}$ be its restriction. At a place of $K_{\mu}$ not above $2,5,7$, the class $[a]_{K_{\mu}}$ is unramified and $E$ has good reduction, so $[a]_{K_{\mu}}$ lies in the local Kummer image. At the places above $7$, $[a]_{K_{\mu}}=0$. Let $w$ be a place of $K_{\mu}$ above $2$, with completion $K_{\mu,w}$. The class $[a]_{K_{\mu}}$ is unramified at $w$; the extension $K_{\mu,w}/\Q_2$ is unramified of degree four, $E$ is a Tate curve over $K_{\mu,w}$ whose parameter $q_2$ has valuation $9$, and $E(K_{\mu,w})/5E(K_{\mu,w})\simeq K_{\mu,w}^\times/(q_2^{\Z}K_{\mu,w}^{\times5})$, in which every class is represented by a unit because $5\nmid9$. Any unit has a fifth root over an unramified extension: first take a fifth root of its reduction in a finite residue-field extension, then lift it using Hensel's lemma at the prime $2$. Thus the Kummer image is contained in the unramified subgroup; both have dimension $\dim E(K_{\mu,w})[5]$, hence they coincide. Thus $[a]_{K_{\mu}}$ satisfies the Selmer condition at every place except possibly the unique place $w_5$ above $5$.

At $w_5$, the group $E(K_{\mu,w_5})$ has no $5$-torsion, because the inertia group of $K_{\mu,w_5}$ is the kernel of $\eps=\eps_2^{6}$ in $I_5$, on which the characters $\eps_2,\eps_2^{5}$ of $E[5]$ still have order six (Lemma~\ref{lem:inertia5}). Put $A=\varprojlim_n E(K_{\mu,w_5})/5^nE(K_{\mu,w_5})$. The formal logarithm identifies an open subgroup with a fractional ideal of $K_{\mu,w_5}$, equivariantly under $\operatorname{Gal}(K_{\mu}/\Q)$. Consequently $A$ is a finitely generated $\Z_5$-module of rank four. Its torsion is the $5$-primary torsion of $E(K_{\mu,w_5})$ and vanishes by the inertia calculation. Thus $A$ is a lattice in $A\otimes_{\Z_5}\Q_5\simeq K_{\mu,w_5}$, which is the regular representation by the normal basis theorem. As $4$ is invertible in $\Z_5$, each eigenspace of $E(K_{\mu,w_5})\otimes\F$ is one-dimensional. Under $H^1(\Q_5,Q)\simeq H^1(K_{\mu,w_5},E[5])^{(\chi_4^{\ast})}$, the Kummer image thus corresponds to a line $\mathsf{Kum}_5$ in the plane $H^1(\Q_5,Q)$. The kernel of $\operatorname{Sel}_Q\to H^1(\Q_5,Q)/\mathsf{Kum}_5$ consists of classes whose restriction to $K_{\mu}$ lies in the $\chi_4^{\ast}$-eigenspace of $\operatorname{Sel}_5(E/K_{\mu})$, which is zero by Theorem~\ref{thm:SV}(ii). Hence $\operatorname{Sel}_Q$ injects into a one-dimensional space.
\end{proof}

\section{The grouped obstruction and the extraction of a Selmer class}\label{sec:grouped}

Irreducibility of $V$ would produce a nonzero element of a specific Selmer group, and that Selmer group is the kernel of a map between two lines; both facts are established here. The Selmer group classifies extensions of $R$ by a two-dimensional block built from the characters $\mathbf 1$ and $\eps$; grouping the two characters is what makes the local condition at $7$ usable.

\subsection{Blocks and the grouped Selmer group}\label{subsec:blocks}
A \emph{block} is an $\F[\GS]$-module $\mathsf B$ with an exact sequence $0\to\eps\to\mathsf B\to\mathbf 1\to0$ which splits over $G_5$. The splitting over $G_5$ is unique, because $\operatorname{Hom}_{G_5}(\mathbf 1,\eps)=0$. The class of $\mathsf B$ lies in $H^1(\GS,\F(1))$ and vanishes at $5$, so it is a multiple of the Kummer class $[7]$ by Lemma~\ref{lem:scalar}(ii). Let $\mathsf B_{[7]}$ be the block with class $[7]$; a block with class $\varsigma[7]$, $\varsigma\in\F^\times$, is isomorphic to $\mathsf B_{[7]}$ as a module, by rescaling the submodule $\eps$.

For a block $\mathsf B$ put $\mathsf U=\operatorname{Hom}_{\F}(R,\mathsf B)$. The filtration of $\mathsf B$ gives an exact sequence
\begin{equation}\label{eq:U}
 0\longrightarrow R\longrightarrow\mathsf U\longrightarrow Q\longrightarrow0,
\end{equation}
in which $\operatorname{Hom}(R,\eps)=R^\vee(1)$ is identified with $R$ through $x\mapsto [x,-]_R$, and $\operatorname{Hom}(R,\mathbf 1)=Q$. Over $G_5$ the unique splitting of $\mathsf B$ gives a canonical decomposition $\mathsf U|_{G_5}=R\oplus Q$. The group $H^1(\GS,\mathsf U)=\operatorname{Ext}^1_{\GS}(R,\mathsf B)$ classifies extensions $0\to\mathsf B\to Z\to R\to0$.

\begin{definition}\label{def:SelU}
$\operatorname{Sel}_{\mathsf U}\subseteq H^1(\GS,\mathsf U)$ is the set of classes of extensions $0\to\mathsf B\to Z\to R\to0$ such that $Z|_{G_7}$ is a split extension and $Z|_{G_5}$ lies in the essential image of the Fontaine--Laffaille functor $\TFL$.
\end{definition}

\begin{proposition}\label{prop:grouped}
Let $\mathsf B$ be a block. There are a linear map $\delta_{\mathsf B}\colon\operatorname{Sel}_Q\to\mathsf C$ and an exact sequence
\[
 0\longrightarrow\operatorname{Sel}_{\mathsf U}\longrightarrow\operatorname{Sel}_Q\xrightarrow{\ \delta_{\mathsf B}\ }\mathsf C ,
\]
in which the first map is induced by $\mathsf U\to Q$. Explicitly, a class $[a]\in\operatorname{Sel}_Q$ has a lift $[\tilde a]\in H^1(\GS,\mathsf U)$, and $\delta_{\mathsf B}([a])$ is the class in $\mathsf C=H^1(\Q_5,R)/\mathsf L_5$ of the $R$-component of $\operatorname{res}_5[\tilde a]\in H^1(\Q_5,R)\oplus H^1(\Q_5,Q)$.
\end{proposition}
\begin{proof}
Since $H^0(\GS,Q)=0$ and $H^2(\GS,R)=0$ (Proposition~\ref{prop:globalR}), the sequence \eqref{eq:U} gives an exact sequence $0\to H^1(\GS,R)\to H^1(\GS,\mathsf U)\to H^1(\GS,Q)\to0$. Hence $[a]$ has a lift $[\tilde a]$, unique up to $H^1(\GS,R)$, and the $R$-component of $\operatorname{res}_5[\tilde a]$ is well defined modulo $\mathsf L_5=\operatorname{res}_5H^1(\GS,R)$. This defines $\delta_{\mathsf B}$, which is linear.

We make the two local conditions of Definition~\ref{def:SelU} explicit. At $7$, Proposition~\ref{prop:local27} gives $H^1(\Q_7,R)=H^2(\Q_7,R)=0$, so $H^1(\Q_7,\mathsf U)\to H^1(\Q_7,Q)$ is an isomorphism, and $Z|_{G_7}$ splits if and only if the image of its class in $H^1(\Q_7,Q)$ is zero. At $5$, an extension $Z$ of $R$ by $\mathsf B|_{G_5}=\eps\oplus\mathbf 1$ lies in the essential image of $\TFL$ if and only if its two pushouts $Z/\mathbf 1\in\operatorname{Ext}^1(R,\eps)$ and $Z/\eps\in\operatorname{Ext}^1(R,\mathbf 1)$ do: the essential image is closed under quotients, under direct sums and under subobjects, and $Z$ is a submodule of $Z/\mathbf 1\oplus Z/\eps$. By Lemma~\ref{lem:FLext}(ii),(iii) the first pushout must be split and the second is unrestricted. So the condition at $5$ on a class in $H^1(\Q_5,\mathsf U)=H^1(\Q_5,R)\oplus H^1(\Q_5,Q)$ is that its $R$-component vanishes.

The condition at $2$ is automatic, even for the lifted class. By Lemma~\ref{lem:scalar}(ii), every block restricts to $\eps\oplus\mathbf 1$ on $G_2$. Consequently $H^1(\Q_2,\mathsf U)$ is the direct sum of $H^1(\Q_2,R)=0$ and $H^1(\Q_2,Q)=H^1_{\mathrm{ur}}(\Q_2,Q)$ by Proposition~\ref{prop:local27}. Here unramified means that the extension class restricts to zero on inertia; its two end modules may themselves be ramified.

Let $[\tilde a]\in\operatorname{Sel}_{\mathsf U}$ with image $[a]\in H^1(\GS,Q)$. Then $[a]|_{G_7}=0$, so $[a]\in\operatorname{Sel}_Q$, and $\delta_{\mathsf B}([a])=0$. If moreover $[a]=0$, then $[\tilde a]$ comes from a class of $H^1(\GS,R)$ which vanishes at $5$, hence $[\tilde a]=0$ by Proposition~\ref{prop:globalR}. Conversely, if $[a]\in\operatorname{Sel}_Q$ and $\delta_{\mathsf B}([a])=0$, some lift $[\tilde a]$ of $[a]$ has zero $R$-component at $5$; it satisfies the condition at $7$ because $[a]|_{G_7}=0$, so $[\tilde a]\in\operatorname{Sel}_{\mathsf U}$.
\end{proof}

We write $\delta_{[7]}$ for $\delta_{\mathsf B_{[7]}}$. By Theorem~\ref{thm:SelQ} and Proposition~\ref{prop:globalR} it is a linear map between two one-dimensional spaces; the Selmer group $\operatorname{Sel}_{\mathsf U}$ of the block $\mathsf B_{[7]}$ vanishes if and only if $\delta_{[7]}\ne0$.

\subsection{A lattice with prescribed cosocle}\label{subsec:cosocle}
The cosocle of a module of finite length is its largest semisimple quotient. The following is a standard construction of stable lattices, in the spirit of Ribet's lemma; a dual statement, with prescribed socle, is \cite[Lemma~4.3]{OphirWeiss}. We include a proof because the lattice is used explicitly.

\begin{lemma}\label{lem:cosocle}
Let $\mathfrak o$ be a complete discrete valuation ring with uniformizer $\varpi$, fraction field $\mathcal K$ and residue field $\Bbbk$. Let $V_0$ be an irreducible finite-dimensional representation of a group $G$ over $\mathcal K$ with a $G$-stable lattice $\Lambda_0$, and suppose that the simple constituents $W_1,\dots,W_n$ of $\Lambda_0/\varpi\Lambda_0$ are absolutely irreducible and pairwise nonisomorphic. Then for each $i$ there is a $G$-stable lattice $\Lambda\subset V_0$ such that the cosocle of $\Lambda/\varpi\Lambda$ is $W_i$.
\end{lemma}
\begin{proof}
Let $\mathsf A\subseteq\operatorname{End}_{\mathfrak o}(\Lambda_0)$ be the $\mathfrak o$-span of the image of $G$. It is an $\mathfrak o$-algebra, finitely generated as a module, hence closed in $\operatorname{End}_{\mathfrak o}(\Lambda_0)$ and $\varpi$-adically complete. Put $\mathsf A_1=\mathsf A\cap\varpi\operatorname{End}_{\mathfrak o}(\Lambda_0)$, a two-sided ideal of $\mathsf A$, and let $\operatorname{rad}(\mathsf A)$ be the Jacobson radical. For $y_1\in\mathsf A_1$ and $y\in\mathsf A$ the series $\sum_{k\ge0}(yy_1)^k$ converges in $\mathsf A$ to an inverse of $1-yy_1$, so $\mathsf A_1\subseteq\operatorname{rad}(\mathsf A)$. Set $D=\mathsf A/\mathsf A_1$ for this proof. This finite-dimensional $\Bbbk$-algebra acts faithfully on $\Lambda_0/\varpi\Lambda_0$. Every simple $D$-module occurs in that reduction: choose a primitive idempotent in its Wedderburn block in $D/\operatorname{rad}(D)$ and lift it across the nilpotent radical to an idempotent of $D$. It has nonzero action on the faithful module; applying the idempotent to a composition series is exact on underlying vector spaces, so it acts nontrivially on a composition factor. The surviving simple is the one belonging to that block. Thus the simple modules are precisely the $W_i$; as they are absolutely irreducible and pairwise nonisomorphic, $\mathsf A/\operatorname{rad}(\mathsf A)\simeq\prod_i\operatorname{M}_{\dim W_i}(\Bbbk)$. Now $\varpi\mathsf A\subseteq\mathsf A_1\subseteq\operatorname{rad}(\mathsf A)$, so $\operatorname{rad}(\mathsf A)/\varpi\mathsf A$ is the radical of the finite-dimensional algebra $\mathsf A/\varpi\mathsf A$ and is nilpotent. Hence the $\operatorname{rad}(\mathsf A)$-adic and $\varpi$-adic topologies agree and idempotents lift from $\mathsf A/\operatorname{rad}(\mathsf A)$ to $\mathsf A$. Let $\mathsf e\in\mathsf A$ be an idempotent lifting a primitive idempotent of the $i$th matrix factor; then $\mathsf A\mathsf e/\operatorname{rad}(\mathsf A)\mathsf e\simeq W_i$.

Since $\mathsf e\ne0$, there is $x\in V_0$ with $\mathsf ex=x\ne0$. Put $\Lambda=\mathsf Ax$. It is a finitely generated torsion-free $\mathfrak o$-module whose $\mathcal K$-span is a nonzero $G$-stable subspace, hence equal to $V_0$; so $\Lambda$ is a $G$-stable lattice. The map $\mathsf A\mathsf e\to\Lambda$, $y\mathsf e\mapsto yx$, is surjective, so $\Lambda/\operatorname{rad}(\mathsf A)\Lambda$ is a quotient of $W_i$, and it is nonzero by Nakayama's lemma. As $\varpi\Lambda\subseteq\operatorname{rad}(\mathsf A)\Lambda$, the module $\Lambda/\operatorname{rad}(\mathsf A)\Lambda\simeq W_i$ is the cosocle of $\Lambda/\varpi\Lambda$.
\end{proof}

\begin{lemma}\label{lem:direction}
Let $Z$ be a module of finite length over a group, with composition factors $\mathbf 1$, $\eps$ and $R$, each with multiplicity one, where $\mathbf 1\not\simeq\eps$ and $R$ is simple of dimension two. Suppose that the cosocle of $Z$ is $R$ and that every subquotient of $Z$ which is an extension of $R$ by $\eps$ splits. Then the kernel $\mathsf B$ of $Z\to R$ is a nonsplit extension of $\mathbf 1$ by $\eps$, and the extension $0\to\mathsf B\to Z\to R\to0$ does not split.
\end{lemma}
\begin{proof}
The kernel $\mathsf B$ has composition factors $\mathbf 1$ and $\eps$. If $\mathsf B$ had a quotient isomorphic to $\eps$, with kernel $\mathsf B'$, then $Z/\mathsf B'$ would be an extension of $R$ by $\eps$, hence split, and $Z$ would have the quotient $\eps$, contradicting the hypothesis on the cosocle. So the cosocle of $\mathsf B$ is $\mathbf 1$, its socle is $\eps$, and $\mathsf B$ is a nonsplit extension of $\mathbf 1$ by $\eps$. If $Z\simeq\mathsf B\oplus R$, then $Z$ would have the quotient $\mathbf 1$.
\end{proof}

\subsection{Irreducibility forces a grouped Selmer class}\label{subsec:extraction}
The extensions of $R$ by $\eps$ which can occur inside a reduction of $V$ are controlled by the Selmer group of $E^{(5)}$.

\begin{lemma}\label{lem:forbidden}
Every extension $0\to\eps\to Z\to R\to0$ of $\F[\GS]$-modules whose restriction to $G_5$ lies in the essential image of $\TFL$ splits.
\end{lemma}
\begin{proof}
The class of $Z$ lies in $H^1(\GS,\operatorname{Hom}(R,\eps))=H^1(\GS,R)$. It vanishes at $5$ by Lemma~\ref{lem:FLext}(ii) and at $2$ and $7$ by Proposition~\ref{prop:local27}, so it lies in $\Sha^1_\Sigma(R)$, which is zero by Proposition~\ref{prop:globalR}.
\end{proof}

\begin{theorem}\label{thm:extraction}
If $V$ is irreducible as a representation of $G_{\Q}$ over $\Q_5$, then $\operatorname{Sel}_{\mathsf U}\ne0$ for the block $\mathsf B=\mathsf B_{[7]}$.
\end{theorem}
\begin{proof}
The action on $V$ factors through $\GS$ by Theorem~\ref{thm:Dummigan}(i). Assume that $V$ is irreducible. By Theorem~\ref{thm:Dummigan}(ii) and Lemma~\ref{lem:cosocle} there is a $\GS$-stable lattice $\Lambda_V\subset V$ such that $\overline\Lambda_V=\Lambda_V/5\Lambda_V$ has cosocle $R$; its composition factors are $\mathbf 1$, $\eps$ and $R$. As recalled in Section~\ref{subsec:FL}, $\overline\Lambda_V|_{G_5}$ and all its subquotients lie in the essential image of $\TFL$. By Lemma~\ref{lem:forbidden} every subquotient of $\overline\Lambda_V$ which is an extension of $R$ by $\eps$ splits, so Lemma~\ref{lem:direction} applies: the kernel $\mathsf B$ of $\overline\Lambda_V\to R$ is a nonsplit extension of $\mathbf 1$ by $\eps$, and $0\to\mathsf B\to\overline\Lambda_V\to R\to0$ does not split.

The module $\mathsf B|_{G_5}$ is a Fontaine--Laffaille extension of $\mathbf 1$ by $\eps$, so it splits by Lemma~\ref{lem:FLext}(i); thus $\mathsf B$ is a block, with class $\varsigma[7]$ for some $\varsigma\in\F^\times$, and after rescaling we may take $\mathsf B=\mathsf B_{[7]}$. The class of $\overline\Lambda_V$ in $H^1(\GS,\mathsf U)$ is nonzero. It satisfies the condition at $5$ of Definition~\ref{def:SelU} by construction. At $7$, Corollary~\ref{cor:squarezero} gives $(g-1)^2=0$ on $\overline\Lambda_V$ for all $g\in I_7$, and Proposition~\ref{prop:sqz} shows that $\overline\Lambda_V|_{G_7}$ is a split extension of $R$ by $\mathsf B$. Indeed, the endomorphism $(g-1)^2$ is zero over $\Q_5$ and hence on every stable lattice and on its reduction. This argument is independent of the rank of $g-1$ on the reduction of any previously chosen lattice. Hence the class of $\overline\Lambda_V$ is a nonzero element of $\operatorname{Sel}_{\mathsf U}$.
\end{proof}

\begin{corollary}\label{cor:reduction}
If $\delta_{[7]}\ne0$, then $V$ is reducible and Conjecture~\textup{\ref{conj:Dummigan}} holds.
\end{corollary}
\begin{proof}
If $\delta_{[7]}\ne0$ it is injective, because $\operatorname{Sel}_Q$ is a line; then $\operatorname{Sel}_{\mathsf U}=0$ by Proposition~\ref{prop:grouped}, and $V$ is reducible by Theorem~\ref{thm:extraction}. Theorem~\ref{thm:Dummigan}(iii) gives the conjecture.
\end{proof}

The argument of Theorem~\ref{thm:extraction} never asserts that a block occurs in the reduction of the lattice coming from integral cohomology; the block is extracted from a lattice chosen after assuming irreducibility. The remaining task is to prove $\delta_{[7]}\ne0$, which occupies Sections~\ref{sec:reciprocity}--\ref{sec:marked}.

\section{Reciprocity: the obstruction as a Frobenius coordinate at \texorpdfstring{$7$}{7}}\label{sec:reciprocity}

The map $\delta_{[7]}$ is defined by lifting a class to $\mathsf U$ and projecting at $5$. Global reciprocity for the Brauer group converts it into the value at $\Frob_7$ of a scalar cochain determined by a generator of $\operatorname{Sel}_Q$ and a generator of $H^1(\GS,R)$. This scalar is the quantity computed in Sections~\ref{sec:torsor}--\ref{sec:marked}.

\subsection{Cochain description of \texorpdfstring{$\delta_{[7]}$}{delta}}\label{subsec:cochain}
Choose an $\F$-linear section of the quotient $\mathsf B_{[7]}\to\mathbf1$ and write $\mathsf B_{[7]}=\F(1)\oplus\F$ as vector spaces. Its group action is
\[
   g(s,t)=(g s+\mathsf k(g)t,t),
   \qquad \mathsf k\in Z^1(\GS,\F(1)),\quad [\mathsf k]=[7].
\]
Under the induced vector-space decomposition $\mathsf U=Q(1)\oplus Q$, the pair $(y_1,y_0)$ denotes the map $v\mapsto(y_1(v),y_0(v))$. Conjugating this map by the actions on $\mathsf B_{[7]}$ and on $R$ gives
\[
   g(y_1,y_0)=(g y_1+\mathsf k(g)\,g y_0,\ g y_0).
\]
Thus a cochain $(a^{\sharp},a)\in C^1(\GS,Q(1))\oplus C^1(\GS,Q)$ is a cocycle in $\mathsf U$ precisely when
\begin{equation}\label{eq:blift}
  \dd a=0,\qquad \dd a^{\sharp}=-\mathsf k\smile a,
  \qquad (\mathsf k\smile a)(g,h)=\mathsf k(g)\,g a(h).
\end{equation}
At $5$ there is a unique $\mathsf h_5\in\F(1)$ with $\mathsf k(g)=g\mathsf h_5-\mathsf h_5$ on $G_5$, by Lemma~\ref{lem:scalar}(ii) and $\F(1)^{G_5}=0$. The invariant section sends $1$ to $(-\mathsf h_5,1)$, so the projection onto $\F(1)$ along the section is $(s,t)\mapsto s+\mathsf h_5t$. In these coordinates the first component of the lifted cocycle is $(a^{\sharp}+\mathsf h_5 a)|_{G_5}$, valued in $Q(1)$ and identified with $R$ using $x\mapsto[x,-]_R$. Consequently, for $[a]\in\operatorname{Sel}_Q$ and any $a^{\sharp}$ satisfying \eqref{eq:blift},
\begin{equation}\label{eq:deltacochain}
 \delta_{[7]}([a])=\bigl[(a^{\sharp}+\mathsf h_5a)|_{G_5}\bigr]\in\mathsf C .
\end{equation}
Changing the global section by $t_0\in\F(1)$ sends
$(\mathsf k,a^{\sharp},\mathsf h_5)$ to
$(\mathsf k+\dd t_0,a^{\sharp}-t_0a,\mathsf h_5+t_0)$. In particular the local expression in \eqref{eq:deltacochain} is unchanged.

\subsection{The dual functional}\label{subsec:functional}
Let $[r]\in H^1(\GS,R)$ be nonzero and $r_5$ its restriction to $G_5$. For a finite place $v$ identify $H^2(\Q_v,\F(1))$ with $\operatorname{Br}(\Q_v)[5]$ by Kummer theory and identify $(\tfrac15\Z)/\Z$ with $\F$ by $j/5\mapsto j\bmod 5$. Denote the resulting local invariant by $\operatorname{inv}_v$. Define
\[
 \lambda_r\colon\mathsf C\longrightarrow\F,\qquad \lambda_r([x])=\operatorname{inv}_5\langle x\smile r_5\rangle.
\]
The evaluation $Q(1)\times R\to\F(1)$ in this formula, applied after $x\mapsto[x,-]_R$, induces the pairing on cohomology.

\begin{lemma}\label{lem:functional}
The map $\lambda_r$ is well defined and is an isomorphism.
\end{lemma}
\begin{proof}
By (LD) and $R^\vee(1)\simeq R$, the pairing $(x,y)\mapsto\operatorname{inv}_5\langle x\smile y\rangle$ on the plane $H^1(\Q_5,R)$ is perfect. For two classes $y,y'\in H^1(\GS,R)$ the class $\langle y\smile y'\rangle\in H^2(\GS,\F(1))$ has local invariants summing to zero. Its invariants at $2$ and $7$ vanish because $H^1(\Q_v,R)=0$ there, and its invariant at the real place vanishes because $5$ is odd. So $\operatorname{inv}_5\langle y_5\smile y_5'\rangle=0$: the line $\mathsf L_5$ is isotropic, hence equal to its own orthogonal complement. As $r_5\ne0$ by Proposition~\ref{prop:globalR}, the kernel of $x\mapsto\operatorname{inv}_5\langle x\smile r_5\rangle$ is exactly $\mathsf L_5$.
\end{proof}

\subsection{The reciprocity formula}\label{subsec:recformula}
Let $[a]\in\operatorname{Sel}_Q$ and $[r]\in H^1(\GS,R)$. Both classes vanish on $G_7$. If $c$ is any representative with values in $W=Q$ or $R$, then $c|_{G_7}=\dd m$ for some $m\in W$. Subtract the global coboundary $\dd m$. The result is independent of the initial representative because $W^{G_7}=0$ by Proposition~\ref{prop:local27}. This constructs for each class its unique representing cocycle vanishing identically on the fixed $G_7$. We call these the \emph{normalized} cocycles and denote them again by $a$ and $r$. By Lemma~\ref{lem:scalar}(iii) there is a cochain $u\in C^1(\GS,\F)$ with
\begin{equation}\label{eq:ulift}
 \dd u=\langle a\smile r\rangle,\qquad\text{that is,}\qquad u(gh)=u(g)+u(h)-a(g)\rho(g)r(h).
\end{equation}
Since $a$ and $r$ vanish on $G_7$, the restriction $u|_{G_7}$ is a homomorphism, and it is unramified by Lemma~\ref{lem:tate}; thus $u(\Frob_7)\in\F$ is defined. Let $\psi_{\mathrm{ur}}\colon G_7\to\F$ be the unramified homomorphism with $\psi_{\mathrm{ur}}(\Frob_7)=1$ and put
\[
 \varkappa_7=\operatorname{inv}_7\bigl([7]\smile\psi_{\mathrm{ur}}\bigr)\in\F^\times .
\]
This constant is nonzero by (LD), because $[7]$ generates the line $H^1(\Q_7,\F(1))$ and $\psi_{\mathrm{ur}}$ generates the line $H^1(\Q_7,\F)$.

\begin{theorem}\label{thm:reciprocity}
With normalized cocycles $a$, $r$ and any $u$ satisfying \eqref{eq:ulift},
\[
 \lambda_r\bigl(\delta_{[7]}([a])\bigr)=\varkappa_7\,u(\Frob_7).
\]
The value $u(\Frob_7)$ does not depend on the choice of $u$. If $[a]$ and $[r]$ are nonzero, then $\delta_{[7]}\ne0$ if and only if $u(\Frob_7)\ne0$.
\end{theorem}
\begin{proof}
Choose $a^{\sharp}$ as in \eqref{eq:blift}; it exists because $H^2(\GS,Q(1))=H^2(\GS,R)=0$. Consider
\[
 \mathsf z=\langle a^{\sharp}\smile r\rangle-\mathsf k\smile u\in C^2(\GS,\F(1)).
\]
The Leibniz rule gives $\dd\langle a^{\sharp}\smile r\rangle=\langle\dd a^{\sharp}\smile r\rangle=-\mathsf k\smile\langle a\smile r\rangle$ and $\dd(\mathsf k\smile u)=-\mathsf k\smile\dd u=-\mathsf k\smile\langle a\smile r\rangle$, so $\mathsf z$ is a cocycle. Let $v$ be a place at which $\mathsf k=\dd \mathsf h_v$ for some $\mathsf h_v\in\F(1)$. Then $\dd(\mathsf h_v\smile u)=\mathsf k\smile u+\langle \mathsf h_va\smile r\rangle$ on $G_v$, hence
\begin{equation}\label{eq:zlocal}
 \mathsf z|_{G_v}=\bigl\langle(a^{\sharp}+\mathsf h_va)\smile r\bigr\rangle-\dd(\mathsf h_v\smile u).
\end{equation}
At $v=5$, \eqref{eq:zlocal} and \eqref{eq:deltacochain} give $\operatorname{inv}_5(\mathsf z)=\lambda_r(\delta_{[7]}([a]))$. At $v=2$, where $[7]$ is trivial by Lemma~\ref{lem:scalar}(ii), the cocycle $(a^{\sharp}+\mathsf h_2a)|_{G_2}$ has values in $R$ and is a coboundary because $H^1(\Q_2,R)=0$; so $\operatorname{inv}_2(\mathsf z)=0$. At $v=7$ the normalized cocycle $r$ vanishes, so $\mathsf z|_{G_7}=-\mathsf k\smile u|_{G_7}=-u(\Frob_7)\,\mathsf k\smile\psi_{\mathrm{ur}}$ and $\operatorname{inv}_7(\mathsf z)=-\varkappa_7u(\Frob_7)$. The invariant at the real place is zero. At a finite place $v\notin\Sigma$ the class is inflated from the procyclic unramified quotient, whose $5$-cohomological dimension is one, and has zero local invariant. The global Brauer reciprocity law (equivalently the last map of \textup{(PT)} for $W=\F(1)$) therefore gives
\[
 0=\sum_v\operatorname{inv}_v(\mathsf z)
   =\lambda_r(\delta_{[7]}([a]))-\varkappa_7 u(\Frob_7),
\]
as asserted.

Two solutions of \eqref{eq:ulift} differ by a homomorphism $\GS\to\F$, a multiple of $\psi_{25}$, which vanishes at $\Frob_7$ by Lemma~\ref{lem:scalar}(i). The last assertion follows from Lemma~\ref{lem:functional} and $\dim\operatorname{Sel}_Q=1$.
\end{proof}

\begin{remark}\label{rem:auxiliary}
Equation \eqref{eq:ulift} says exactly that
\[
 g\longmapsto\begin{pmatrix}1&a(g)\rho(g)&-u(g)\\0&\rho(g)&r(g)\\0&0&1\end{pmatrix}\in\operatorname{GL}_4(\F)
\]
is a homomorphism. For normalized cocycles its value at the chosen arithmetic Frobenius lift $\mathsf f_7$ is $D_7-u(\Frob_7)E_{14}$, where $D_7=\operatorname{diag}(1,\rho(\mathsf f_7),1)$ in blocks of sizes $1,2,1$ and $E_{14}$ has sole nonzero entry $1$ in position $(1,4)$. The eigenvalues $3,4$ of the middle block are distinct, giving $D_7^4=1$. Since $D_7E_{14}=E_{14}D_7=E_{14}$ and $E_{14}^2=0$, the fourth power is $1-4u(\Frob_7)E_{14}$. Hence this matrix has order $20$ if $u(\Frob_7)\ne0$ and order $4$ otherwise. The characteristic polynomial $(X-1)^2(X-3)(X-4)$ does not see the difference; no list of Euler factors determines $u(\Frob_7)$.
\end{remark}

\section{The affine torsor and the incidence theorem}\label{sec:torsor}

Theorem~\ref{thm:reciprocity} reduces the problem to the value $u(\Frob_7)$ of a scalar cochain in the auxiliary representation of Remark~\ref{rem:auxiliary}. To evaluate it in a field $K$ of degree $25$, we identify the cocycles with values in the affine functions on the torsor of $a$ with characters of a ray class group of $K$ which satisfy a linear condition coming from a field $L$ of degree $600$. From here on, $a$ denotes the normalized cocycle of a fixed generator of $\operatorname{Sel}_Q$ and $r$ the normalized cocycle of a fixed generator of $H^1(\GS,R)$ (Section~\ref{subsec:recformula}).

\subsection{The torsor and its fields}\label{subsec:torsorfields}
Let $\mathcal A$ be the set $Q=\F^2$ with the action of $\GS$ by affine transformations
\[
 g*x=a(g)+x\,\rho(g)^{-1}\qquad(g\in\GS,\ x\in\mathcal A).
\]
The cocycle identity for $a$ shows that this is an action. For $x,y\in\mathcal A$ write $x\diamond y=\tfrac12(x+y)$ for the midpoint; it satisfies $g*(x\diamond y)=(g*x)\diamond(g*y)$. Let $J$ be the image of $\GS$ in the group of affine transformations of $\mathcal A$. For $x\in\mathcal A$ let $\operatorname{Stab}(x)\subseteq\GS$ be the stabilizer of $x$; put $G_{K,\Sigma}=\operatorname{Stab}(0)$, and let $K\subset\Q_\Sigma$ be its fixed field.

\begin{lemma}\label{lem:torsor}
\begin{enumerate}
\item[(i)] $J$ is the full affine group of the plane $\mathcal A$; it has order $25\cdot480$, contains all translations, and acts transitively on ordered pairs of distinct points. The stabilizer $J_0$ of $0$ is isomorphic to $\operatorname{GL}_2(\F)$.
\item[(ii)] $[K:\Q]=25$, and $K$ is unramified outside $\{2,5,7\}$.
\item[(iii)] $G_7\subseteq G_{K,\Sigma}$. The resulting embedding $K\hookrightarrow\Q_7$ defines a prime $\mathfrak p_0$ of $K$ above $7$ with ramification index and residue degree $1$, and $\mathfrak p_0$ is the only prime of $K$ above $7$ with this property.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) On $\ker\rho$ the cocycle $a$ is a homomorphism to $Q$, and $a(ghg^{-1})=g\cdot a(h)$ for $g\in\GS$ and $h\in\ker\rho$, so its image is a submodule of $Q$. By inflation--restriction and Lemma~\ref{lem:rho}(ii), restriction to $\ker\rho$ is injective on $H^1(\GS,Q)$, so $a|_{\ker\rho}\ne0$ and the image is $Q$ by irreducibility. Hence $J$ contains all translations, and its image in $\operatorname{GL}(Q)$ is that of $\rho$, which is everything by Lemma~\ref{lem:rho}(i). The stabilizer of $0$ in the full affine group is the linear subgroup. Given two ordered pairs of distinct points, choose an invertible linear map sending the difference of the first pair to that of the second pair, then translate the image of the first point to the prescribed first point. This proves the double transitivity. (ii) follows from the orbit--stabilizer formula and $K\subseteq\Q_\Sigma$. (iii) The normalized cocycle vanishes on $G_7$, so $G_7$ fixes $0$. A point fixed by $G_7$ is fixed by $\mathsf f_7$, which acts on $\mathcal A$ linearly with eigenvalues $4,2$ (Lemma~\ref{lem:tate}); so $0$ is the only such point, and the orbits of the image of $G_7$ on the embeddings of $K$ correspond to primes of $K$ above $7$. The orbit attached to a prime $w$ has size $[K_w:\Q_7]=e_w f_w$. Hence the fixed points are exactly the primes with $e_w=f_w=1$.
\end{proof}

Fix two distinct points $x_1,x_2\in\mathcal A$, put $x_3=x_1\diamond x_2$, and let $L\subset\Q_\Sigma$ be the fixed field of $G_{L,\Sigma}=\operatorname{Stab}(x_1)\cap\operatorname{Stab}(x_2)$; by Lemma~\ref{lem:torsor}(i), $[L:\Q]=600$. For $j\in\{1,2,3\}$ choose $g_j\in\GS$ with $g_j*0=x_j$. Then $\iota_j=g_j|_K$ is an embedding $K\hookrightarrow L$, independent of the choice of $g_j$, whose image is the fixed field of $\operatorname{Stab}(x_j)$. Indeed an element fixing $x_1$ and $x_2$ fixes their midpoint, and changing $g_j$ on the right by an element of $\operatorname{Stab}(0)$ fixes its restriction to $K$.

\subsection{Affine functions and the Jensen operator}\label{subsec:jensen}
Let $\mathsf M=\operatorname{Map}(\mathcal A,\F)$ with $(g\phi)(x)=\phi(g^{-1}*x)$, and let $\operatorname{Aff}\subset\mathsf M$ be the three-dimensional submodule of affine functions $\phi_{c,m}(x)=c+xm$, $c\in\F$, $m\in R$. Since $g^{-1}*x=(x-a(g))\rho(g)$,
\begin{equation}\label{eq:affaction}
 g\,\phi_{c,m}=\phi_{c',m'},\qquad c'=c-a(g)\rho(g)m,\quad m'=\rho(g)m .
\end{equation}
Thus there is an exact sequence $0\to\F\to\operatorname{Aff}\to R\to0$, the constants being the submodule. Comparing \eqref{eq:affaction} with \eqref{eq:ulift} shows that a pair $(u',r')$ of cochains is a cocycle $g\mapsto\phi_{u'(g),r'(g)}$ with values in $\operatorname{Aff}$ if and only if $r'$ is a cocycle with values in $R$ and $\dd u'=\langle a\smile r'\rangle$. Let $\mathcal A^{(2)}$ be the set of ordered pairs of distinct points, $\mathsf M_2=\operatorname{Map}(\mathcal A^{(2)},\F)$, and define the \emph{Jensen operator}
\[
 \operatorname{Jen}\colon\mathsf M\to\mathsf M_2,\qquad(\operatorname{Jen}\phi)(x,y)=\phi(x)+\phi(y)-2\phi(x\diamond y).
\]
It is $\GS$-equivariant.

\begin{lemma}\label{lem:jensen}
$\ker\operatorname{Jen}=\operatorname{Aff}$.
\end{lemma}
\begin{proof}
Affine functions are in the kernel. Conversely let $\operatorname{Jen}\phi=0$; subtracting a constant we may assume $\phi(0)=0$. The midpoint identity also holds when $x=y$, since both sides are then identical. Taking $y=0$ gives $\phi(x/2)=\phi(x)/2$, hence $\phi(2z)=2\phi(z)$ for all $z$, and then $\phi(x+y)=\phi(2(x\diamond y))=2\phi(x\diamond y)=\phi(x)+\phi(y)$. An additive map $\F^2\to\F$ is linear.
\end{proof}

\begin{lemma}\label{lem:Jcoh}
$H^1(J,\operatorname{Aff})=H^2(J,\operatorname{Aff})=0$, $H^1(J,\mathsf M)=0$, $(\mathsf M/\operatorname{Aff})^{J}=0$ and $H^1(J,\mathsf M/\operatorname{Aff})=0$.
\end{lemma}
\begin{proof}
Write $J=Q\rtimes J_0$ with $Q$ the translations. We first show $H^n(J,W)=0$ for $n\in\{1,2\}$ and $W\in\{\F,R\}$, using the Hochschild--Serre spectral sequence $E_2^{i,j}=H^i(J_0,H^j(Q,W))\Rightarrow H^{i+j}(J,W)$; the translations act trivially on $\F$ and on $R$. Let $\mathsf s\in J_0$ be the homothety $x\mapsto2x$; it is central in $J_0$, acts on the translation group by $2$, on $R$, the space of linear parts, by $2^{-1}=3$, and hence on $H^1(Q,\F)=\operatorname{Hom}(Q,\F)$ by $3$. For the elementary abelian group $Q$, $H^2(Q,\F)$ is the direct sum of $\Lambda^2\operatorname{Hom}(Q,\F)$ and the image of the Bockstein of $H^1(Q,\F)$, on which $\mathsf s$ acts by $3^2=4$ and by $3$ respectively. Therefore $\mathsf s$ acts on $H^j(Q,\F)$, $j=1,2$, and on $H^j(Q,R)=H^j(Q,\F)\otimes R$, $j=0,1,2$, through scalars in $\{2,3,4\}$ on each summand, never by $1$. A central element of $J_0$ acts trivially on $H^i(J_0,-)$, so all these $E_2^{i,j}$ vanish. The remaining terms are $H^i(J_0,\F)$ for $i=1,2$. Restriction to a Sylow $5$-subgroup $\mathsf{Syl}$ of $J_0\simeq\operatorname{GL}_2(\F)$, cyclic of order five, is injective with image in the invariants of the normalizer. A diagonal element $\operatorname{diag}(2,1)$ of the normalizer acts on $\mathsf{Syl}$ by the square map, hence on $H^1(\mathsf{Syl},\F)$ and on $H^2(\mathsf{Syl},\F)$, the Bockstein image of $H^1$, by a nontrivial scalar. So $H^i(J_0,\F)=0$ for $i=1,2$, and $H^n(J,\F)=H^n(J,R)=0$ for $n=1,2$. The exact sequence $0\to\F\to\operatorname{Aff}\to R\to0$ gives the first assertion.

By Shapiro's lemma, $H^1(J,\mathsf M)=H^1(J_0,\F)=0$. The invariants of $\mathsf M$ are the constants, which lie in $\operatorname{Aff}$; the cohomology sequence of $0\to\operatorname{Aff}\to\mathsf M\to\mathsf M/\operatorname{Aff}\to0$ and $H^1(J,\operatorname{Aff})=0$ give $(\mathsf M/\operatorname{Aff})^J=0$, and $H^1(J,\mathsf M)=0=H^2(J,\operatorname{Aff})$ gives $H^1(J,\mathsf M/\operatorname{Aff})=0$.
\end{proof}

\begin{proposition}\label{prop:affcoh}
\begin{enumerate}
\item[(i)] The sequence $0\to H^1(\GS,\F)\to H^1(\GS,\operatorname{Aff})\to H^1(\GS,R)\to0$ is exact, and $\dim H^1(\GS,\operatorname{Aff})=2$. A basis consists of the class of the constant cocycle $\psi_{25}$ and the class of $\beta_0=(u,r)$, for any $u$ satisfying \eqref{eq:ulift}.
\item[(ii)] The map $H^1(\GS,\operatorname{Aff})\to H^1(\GS,\mathsf M)$ is injective, and its image is the kernel of $\operatorname{Jen}_*\colon H^1(\GS,\mathsf M)\to H^1(\GS,\mathsf M_2)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) follows from $H^0(\GS,R)=0$, $H^2(\GS,\F)=0$ (Lemma~\ref{lem:scalar}), Proposition~\ref{prop:globalR} and the description of cocycles given after \eqref{eq:affaction}.

(ii) All modules are inflated from $J$, so $(\mathsf M/\operatorname{Aff})^{\GS}=0$ by Lemma~\ref{lem:Jcoh}, which gives injectivity. Since $\operatorname{Jen}$ kills $\operatorname{Aff}$, the image is contained in $\ker\operatorname{Jen}_*$. Conversely let $\beta\in Z^1(\GS,\mathsf M)$ with $\operatorname{Jen}\beta=\dd\phi^{(2)}$ for some $\phi^{(2)}\in\mathsf M_2$. Let $\GS^{\circ}=\ker(\GS\to J)$; it acts trivially on $\mathsf M$ and $\mathsf M_2$, so $\beta|_{\GS^{\circ}}$ is a homomorphism and $\operatorname{Jen}(\beta(h))=h\phi^{(2)}-\phi^{(2)}=0$ for $h\in \GS^{\circ}$. By Lemma~\ref{lem:jensen}, $\beta(\GS^{\circ})\subseteq\operatorname{Aff}$. The image $\bar\beta$ of $\beta$ in $Z^1(\GS,\mathsf M/\operatorname{Aff})$ therefore vanishes on $\GS^{\circ}$, and from $\bar\beta(gh)=\bar\beta(g)$ and $\bar\beta(hg)=\bar\beta(g)$ for $h\in \GS^{\circ}$ it is inflated from a cocycle of $J$. By Lemma~\ref{lem:Jcoh} it is a coboundary, $\bar\beta=\dd\bar\phi$; subtracting from $\beta$ the coboundary of a lift of $\bar\phi$ gives a cocycle with values in $\operatorname{Aff}$.
\end{proof}

\subsection{Characters of \texorpdfstring{$K$}{K} and the incidence quotient}\label{subsec:incidence}
For $\beta\in Z^1(\GS,\mathsf M)$ define $\psi_\beta\colon G_{K,\Sigma}\to\F$ by $\psi_\beta(h)=\beta(h)(0)$. Because $h$ fixes $0$, this is a homomorphism depending only on the class of $\beta$, and Shapiro's lemma states that $[\beta]\mapsto\psi_\beta$ is an isomorphism $H^1(\GS,\mathsf M)\simeq\operatorname{Hom}(G_{K,\Sigma},\F)$. The cocycle identity gives, for every $g\in\GS$ with $g*0=x$ and every $h\in\operatorname{Stab}(x)$,
\begin{equation}\label{eq:shapiroconj}
 \psi_\beta(g^{-1}hg)=\beta(h)(x).
\end{equation}
In the same way $H^1(\GS,\mathsf M_2)\simeq\operatorname{Hom}(G_{L,\Sigma},\F)$ by evaluation at $(x_1,x_2)$.

For a number field $\mathcal K$ let $\mathcal C\!\ell(\mathcal K)=\operatorname{Cl}_{\mathcal K}(25\mathcal O_{\mathcal K})\otimes\F$ be the ray class group of modulus $25\mathcal O_{\mathcal K}$, without condition at the infinite places, modulo fifth powers. By class field theory its dual $\mathcal C\!\ell(\mathcal K)^\vee$ is the group of homomorphisms $\psi\colon G_{\mathcal K}\to\F$ which are unramified outside the primes above $5$ and whose conductor divides $25\mathcal O_{\mathcal K}$; we write $\psi([\mathfrak a])$ for the value of $\psi$ on the class of an ideal $\mathfrak a$ prime to $5$, so that $\psi([\mathfrak q])=\psi(\Frob_{\mathfrak q})$ for a prime $\mathfrak q\nmid5$. The condition on the conductor is automatic:

\begin{lemma}\label{lem:hensel25}
For every finite extension $\mathcal K'$ of $\Q_5$, $1+25\mathcal O_{\mathcal K'}\subseteq(\mathcal O_{\mathcal K'}^\times)^5$. Hence, for a number field $\mathcal K$, $\mathcal C\!\ell(\mathcal K)^\vee$ is the group of all continuous homomorphisms $G_{\mathcal K}\to\F$ unramified outside the primes above $5$.
\end{lemma}
\begin{proof}
For $y\in\mathcal O_{\mathcal K'}$ the polynomial $\bigl((1+5T)^5-1\bigr)/25-y=T+10T^2+50T^3+125T^4+125T^5-y$ at $T=y$ vanishes modulo the maximal ideal of $\mathcal O_{\mathcal K'}$, and its derivative is $1$ modulo that ideal. Hensel lifting gives $T_0\in\mathcal O_{\mathcal K'}$ with $(1+5T_0)^5=1+25y$. A character of exponent $5$ annihilates local fifth powers, so it kills the ray units at every place dividing $5$. Such characters also vanish on the real sign groups, which have exponent $2$. The second statement follows from local class field theory.
\end{proof}

For $j\in\{1,2,3\}$ let $\operatorname{Nm}_j\colon\mathcal C\!\ell(L)\to\mathcal C\!\ell(K)$ be the norm from $L$ to $\iota_j(K)$ followed by $\iota_j^{-1}$; it is well defined on ray classes because multiplication by an element congruent to $1$ at the places dividing $25$ acts as the identity modulo $25$ on the local integer lattices. Its norm, the determinant of this multiplication, is consequently congruent to $1$ there. Define the \emph{incidence quotient}
\[
 \mathcal T=\mathcal C\!\ell(K)\big/\operatorname{im}\bigl(\operatorname{Nm}_1+\operatorname{Nm}_2-2\operatorname{Nm}_3\bigr).
\]
Since $J$ is transitive on $\mathcal A^{(2)}$, the image does not depend on the choice of $(x_1,x_2)$.

\begin{theorem}[Incidence theorem]\label{thm:incidence}
\begin{enumerate}
\item[(i)] The map $[\beta]\mapsto\psi_\beta$ is an isomorphism $H^1(\GS,\operatorname{Aff})\simeq\mathcal T^\vee\subseteq\mathcal C\!\ell(K)^\vee$. In particular $\dim_{\F}\mathcal T=2$.
\item[(ii)] For $\beta_0=(u,r)$ as in Proposition~\textup{\ref{prop:affcoh}}, $\psi_{\beta_0}([\mathfrak p_0])=u(\Frob_7)$; for the constant cocycle $\psi_{25}$, the value at $[\mathfrak p_0]$ is $0$.
\item[(iii)] $\delta_{[7]}\ne0$ if and only if $[\mathfrak p_0]\ne0$ in $\mathcal T$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $\beta\in Z^1(\GS,\operatorname{Aff})$. We show that $\psi_\beta$ is unramified at every prime $w$ of $K$ above $v\in\{2,7\}$. Such a prime corresponds to a $G_v$-orbit on $\mathcal A$; if $x$ is a point of the orbit and $g*0=x$, the inertia group of $w$ in $G_{K,\Sigma}$ is $g^{-1}(I_v\cap\operatorname{Stab}(x))g$. By Proposition~\ref{prop:local27} the $R$-component of $\beta|_{G_v}$ is a coboundary $\dd m$, $m\in R$; subtracting $\dd\phi_{0,m}$ we get $\beta|_{G_v}=\psi_v+\dd\phi_{0,m}$ with $\psi_v\colon G_v\to\F$ a homomorphism, which is unramified by Lemma~\ref{lem:tate}. For $h\in I_v\cap\operatorname{Stab}(x)$, \eqref{eq:shapiroconj} gives $\psi_\beta(g^{-1}hg)=\psi_v(h)+\phi_{0,m}(h^{-1}*x)-\phi_{0,m}(x)=0$. Hence $\psi_\beta$ is unramified outside the primes above $5$, and $\psi_\beta\in\mathcal C\!\ell(K)^\vee$ by Lemma~\ref{lem:hensel25}.

Next, for $\psi=\psi_\beta\in\mathcal C\!\ell(K)^\vee$ and $h\in G_{L,\Sigma}$, evaluation of $\operatorname{Jen}\beta$ at $(x_1,x_2)$ and \eqref{eq:shapiroconj} give
\[
 (\operatorname{Jen}\beta)(h)(x_1,x_2)=\psi(g_1^{-1}hg_1)+\psi(g_2^{-1}hg_2)-2\psi(g_3^{-1}hg_3).
\]
The homomorphism $h\mapsto\psi(g_j^{-1}hg_j)$ of $G_{L,\Sigma}$ is the restriction to $L$ of the character of $\iota_j(K)$ obtained from $\psi$ by transport of structure. We use arithmetic Frobenius for the global Artin map on prime ideals. By its compatibility with norms (global reciprocity, \cite[Chap.~VI]{NeukirchANT}) it is the character $\psi\circ\operatorname{Nm}_j$ of $\mathcal C\!\ell(L)$. Therefore $\operatorname{Jen}_*[\beta]=0$ if and only if $\psi$ vanishes on $\operatorname{im}(\operatorname{Nm}_1+\operatorname{Nm}_2-2\operatorname{Nm}_3)$, that is, $\psi\in\mathcal T^\vee$. By Proposition~\ref{prop:affcoh}(ii), the classes of $H^1(\GS,\operatorname{Aff})$ map injectively into $\mathcal T^\vee$. Conversely every $\psi\in\mathcal T^\vee$ factors through $G_{K,\Sigma}$. Indeed the finite cyclic extension of $K$ that it cuts out is unramified outside $5$, and its normal closure over $\Q$ is unramified outside $\Sigma$: at a rational prime outside $\Sigma$, each conjugate local extension is unramified, as is their compositum. The resulting homomorphism of $G_{K,\Sigma}$ is therefore of the form $\psi_\beta$ with $\beta\in Z^1(\GS,\mathsf M)$, and $\operatorname{Jen}_*[\beta]=0$; so $[\beta]$ comes from $H^1(\GS,\operatorname{Aff})$. The dimension is given by Proposition~\ref{prop:affcoh}(i).

(ii) By Lemma~\ref{lem:torsor}(iii), $G_7\subseteq G_{K,\Sigma}$ is the decomposition group of $\mathfrak p_0$, and for $h\in G_7$ we have $\psi_{\beta_0}(h)=\beta_0(h)(0)=u(h)$. The second statement is Lemma~\ref{lem:scalar}(i).

(iii) $[\mathfrak p_0]\ne0$ in $\mathcal T$ if and only if some $\psi\in\mathcal T^\vee$ is nonzero on it; by (i), (ii) and Proposition~\ref{prop:affcoh}(i) this holds if and only if $u(\Frob_7)\ne0$, which is equivalent to $\delta_{[7]}\ne0$ by Theorem~\ref{thm:reciprocity}.
\end{proof}

The definition of $\mathcal T$ uses the images of all ideal classes of $L$. A finite set of such relations determines $\mathcal T$ only when it is known to generate; the next subsection provides a criterion that does not require this.

\subsection{Detection on local units at \texorpdfstring{$5$}{5}}\label{subsec:detection}
Let $\mathcal U_5=\prod_{\mathfrak p\mid5}\mathcal O_{K_{\mathfrak p}}^\times\otimes\F$, the product over the primes of $K$ above $5$. For $\psi\in\mathcal C\!\ell(K)^\vee$ let $\lambda_\psi\in\mathcal U_5^\vee$ be the restriction to the local units of the local components of $\psi$ at the primes above $5$, under the reciprocity maps. If $\gamma\in K^\times$ is a unit at all primes above $5$, the product formula for the id\`ele class character attached to $\psi$ gives
\begin{equation}\label{eq:principal}
 \psi\bigl([\gamma\mathcal O_K]\bigr)=-\lambda_\psi(\gamma),
\end{equation}
because $\psi$ is unramified at the finite places not above $5$ and trivial at the infinite places. (A different normalization of the reciprocity maps changes the sign in \eqref{eq:principal} for all $\psi$ and $\gamma$ simultaneously.)

\begin{proposition}\label{prop:detection}
The map $\mathcal T^\vee\to\mathcal U_5^\vee$, $\psi\mapsto\lambda_\psi$, is injective.
\end{proposition}
\begin{proof}
Let $\psi\in\mathcal T^\vee$ with $\lambda_\psi=0$; then $\psi$ is unramified at every prime of $K$ above $5$. By Theorem~\ref{thm:incidence}(i) and Proposition~\ref{prop:affcoh}(i), $\psi=\psi_\beta$ with $\beta=\varsigma_1\beta_0+\varsigma_2\psi_{25}+\dd\phi$ for some $\varsigma_1,\varsigma_2\in\F$ and $\phi\in\operatorname{Aff}$. By Lemma~\ref{lem:inertia5}, $\Iw$ acts trivially on $Q$ and $R$, so $a$, $r$ and $\psi_{25}$ restrict to homomorphisms on $\Iw$. Let $I_5^{\mathrm w,a}$ be the kernel of $a|_{\Iw}$. Every $h\in I_5^{\mathrm w,a}$ fixes every point of $\mathcal A$ and acts trivially on $\mathsf M$; in particular $(\dd\phi)(h)=0$. For $x\in\mathcal A$ and $g*0=x$, the element $g^{-1}hg$ lies in the inertia group of a prime of $K$ above $5$, so by \eqref{eq:shapiroconj}
\[
 0=\psi(g^{-1}hg)=\beta(h)(x)=\varsigma_1u(h)+\varsigma_2\psi_{25}(h)+\varsigma_1\,x\,r(h)\qquad(x\in\mathcal A,\ h\in I_5^{\mathrm w,a}).
\]
Hence $\varsigma_1r(h)=0$ and $\varsigma_1u(h)+\varsigma_2\psi_{25}(h)=0$ for all $h\in I_5^{\mathrm w,a}$.

We claim that $(r,\psi_{25})$ maps $I_5^{\mathrm w,a}$ onto $R\oplus\F$. For $g\in I_5$ and $h\in\Iw$ the cocycle identity gives $a(ghg^{-1})=g\cdot a(h)$ and $r(ghg^{-1})=g\cdot r(h)$, and $\psi_{25}(ghg^{-1})=\psi_{25}(h)$. So the image $\mathsf S$ of $(a,r,\psi_{25})\colon\Iw\to Q\oplus R\oplus\F$ is an $\F[I_5]$-submodule on which $\Iw$ acts trivially; as $I_5/\Iw$ has pro-order prime to $5$, $\mathsf S$ is a direct sum of simple modules. By Lemma~\ref{lem:inertia5} the summands $Q$, $R$, $\F$ are simple and pairwise nonisomorphic, so $\mathsf S$ is the sum of those among them onto which it projects nontrivially. It projects nontrivially onto $R$ by Proposition~\ref{prop:globalR} and onto $\F$ by Lemma~\ref{lem:scalar}(i). Thus $0\oplus R\oplus\F\subseteq\mathsf S$, which is the claim.

Choosing $h\in I_5^{\mathrm w,a}$ with $r(h)\ne0$ gives $\varsigma_1=0$, and then choosing $h$ with $\psi_{25}(h)\ne0$ gives $\varsigma_2=0$. So $\beta$ is a coboundary and $\psi=0$.
\end{proof}

\begin{corollary}\label{cor:criterion}
Let $\mathsf{Rel}\subseteq\mathcal U_5$ be the subspace spanned by the images of
\begin{itemize}
\item[(a)] the units of $\mathcal O_K$, and
\item[(b)] the elements $\gamma_1\gamma_2\gamma_3^{-2}$, where $\gamma_j\in\mathcal O_K$ generates a prime ideal $\mathfrak q_j$ not above $5$ and $\mathfrak q_j=\operatorname{Nm}_j(\mathfrak Q)$ for a prime $\mathfrak Q$ of $L$ of residue degree one over $\mathfrak q_1,\mathfrak q_2,\mathfrak q_3$.
\end{itemize}
Then $\mathsf{Rel}$ has codimension at least $2$ in $\mathcal U_5$. If $\mathsf W_0\subseteq\mathsf{Rel}$ has codimension exactly $2$ in $\mathcal U_5$ and $\gamma_0\in\mathcal O_K$ is a generator of $\mathfrak p_0$ whose image in $\mathcal U_5$ does not lie in $\mathsf W_0$, then $[\mathfrak p_0]\ne0$ in $\mathcal T$, and $\delta_{[7]}\ne0$.
\end{corollary}
\begin{proof}
Let $\psi\in\mathcal T^\vee$. For a unit $\gamma$, \eqref{eq:principal} gives $\lambda_\psi(\gamma)=-\psi([\mathcal O_K])=0$. For an element as in (b), $\lambda_\psi(\gamma_1\gamma_2\gamma_3^{-2})=-\psi\bigl((\operatorname{Nm}_1+\operatorname{Nm}_2-2\operatorname{Nm}_3)[\mathfrak Q]\bigr)=0$. So $\lambda_\psi$ annihilates $\mathsf{Rel}$, and by Proposition~\ref{prop:detection} and Theorem~\ref{thm:incidence}(i) the annihilator of $\mathsf{Rel}$ contains the two-dimensional space $\{\lambda_\psi\}$. If $\mathsf W_0$ has codimension $2$, its annihilator is exactly $\{\lambda_\psi:\psi\in\mathcal T^\vee\}$; if the image of $\gamma_0$ is not in $\mathsf W_0$, some $\lambda_\psi$ is nonzero on it, and $\psi([\mathfrak p_0])=-\lambda_\psi(\gamma_0)\ne0$. Theorem~\ref{thm:incidence}(iii) concludes.
\end{proof}

Corollary~\ref{cor:criterion} replaces the determination of a ray class group, which would require a certified class group of $K$, by the verification of finitely many norms and of two ranks over $\F$. The two-dimensionality of the global character space, its injection into the dual of the local units, and a subspace of certified relations of codimension two together establish sufficiency. A class-number bound is unnecessary.

\section{An explicit generator of \texorpdfstring{$\operatorname{Sel}_Q$}{SelQ} and the field \texorpdfstring{$K$}{K}}\label{sec:explicit}

To apply Corollary~\ref{cor:criterion} the field $K$, its midpoint structure and its prime $\mathfrak p_0$ must be known explicitly. They are obtained from a Kummer-theoretic description of $H^1(\GS,Q)$ in a field of degree $24$, in the style of explicit descent on elliptic curves \cite{SchaeferStoll,CFOSS}. The finite checks below use integer arithmetic or polynomial quotient rings over $\Q$. Their inputs and verification scripts are specified in Section~\ref{sec:certificates}.

\subsection{Kummer descent for \texorpdfstring{$Q$}{Q}}\label{subsec:descent}
Let $\Xi=\operatorname{Hom}(Q,\mu_5)$, a $\GS$-module isomorphic to $R(1)\simeq E[5](-1)$, with its evaluation pairing $\mathbf e(x,\xi)=\xi(x)\in\mu_5$ for $x\in Q$, $\xi\in\Xi$. Put $\Xi^\ast=\Xi\smallsetminus\{0\}$, $\mathsf N=\operatorname{Map}(\Xi^\ast,\mu_5)$ and $\mathsf N_2=\operatorname{Map}(\Xi^\ast\times\Xi^\ast,\mu_5)$, with $(g\phi)(\xi)=g(\phi(g^{-1}\xi))$, written multiplicatively. For a map $\phi$ from $\Xi^\ast$ to a multiplicative abelian group, extended by $\phi(0)=1$, define
\[
 (\nabla\phi)(\xi,\xi')=\frac{\phi(\xi)\,\phi(\xi')}{\phi(\xi+\xi')}\qquad(\xi,\xi'\in\Xi).
\]
This gives an equivariant homomorphism $\nabla\colon\mathsf N\to\mathsf N_2$ whose kernel is the group of homomorphisms $\Xi\to\mu_5$, that is, the image of $Q$ under $x\mapsto\mathbf e(x,\cdot)$. We write $\mathsf N'=\nabla(\mathsf N)$.

\begin{theorem}\label{thm:descent}
The map $H^1(\GS,Q)\to H^1(\GS,\mathsf N)$ is injective, and its image is the kernel of $\nabla_*\colon H^1(\GS,\mathsf N)\to H^1(\GS,\mathsf N_2)$. Moreover $\mathsf N^{\GS}=1$ and $(\mathsf N/Q)^{\GS}=1$.
\end{theorem}
\begin{proof}
All modules are inflated from $G_0=\rho(\GS)=\operatorname{GL}_2(\F)$, since $\det\rho=\eps$. Relative to the basis of $R$, the matrix $g$ of $G_0$ acts on $\Xi=R(1)$ as $(\det g)g$. This endomorphism of $\operatorname{GL}_2(\F)$ is bijective: a matrix in its kernel is scalar $cI$ with $c^3=1$, hence $c=1$ in $\F_5^\times$. In these coordinates a vector stabilizer contains all matrices $\mathrm{diag}(1,d)$ in a basis starting with that vector. Their determinants run over $\F^\times$. As $\det((\det g)g)=(\det g)^3$ and cubing permutes $\F^\times$, the original determinants also exhaust $\F^\times$. By Lemma~\ref{lem:rho}(ii), $H^i(G_0,Q)=0$ for all $i$, so $\mathsf N^{G_0}\to\mathsf N'^{G_0}$ is surjective and $H^1(G_0,\mathsf N)\to H^1(G_0,\mathsf N')$ is an isomorphism. The invariants $\mathsf N^{G_0}$ are the $\GS$-equivariant maps $\Xi^\ast\to\mu_5$; since $G_0$ is transitive on $\Xi^\ast$ and the stabilizer of a point contains elements of every determinant, which do not fix $\mu_5$, $\mathsf N^{G_0}=1$ and hence $(\mathsf N/Q)^{\GS}=\mathsf N'^{G_0}=1$. It follows that $H^1(\GS,Q)\to H^1(\GS,\mathsf N)$ is injective with image the kernel of $H^1(\GS,\mathsf N)\to H^1(\GS,\mathsf N')$.

It remains to show that $H^1(\GS,\mathsf N')\to H^1(\GS,\mathsf N_2)$ is injective, that is, that $\mathsf N_2^{G_0}\to(\mathsf N_2/\mathsf N')^{G_0}$ is surjective; this holds if $H^1(G_0,\mathsf N')\to H^1(G_0,\mathsf N_2)$ is injective. Restriction to the diagonal is an equivariant map $\mathsf N_2\to\mathsf N$, and its composite with $\nabla$ is $\phi\mapsto(\xi\mapsto\phi(\xi)^2/\phi(2\xi))$, that is, $2-[2]^\ast$ in additive notation, where $([2]^\ast\phi)(\xi)=\phi(2\xi)$. The scalar matrix $2\in G_0$ is central, acts on $\mu_5$ through $\det=4$ and on $\Xi\simeq R(1)$ by $2\cdot4=3$; so it acts on $\mathsf N$ as $\phi\mapsto(\xi\mapsto\phi(3^{-1}\xi)^4)$, that is, as $4\,[2]^\ast$. A central element acts trivially on $H^1(G_0,\mathsf N)$; therefore $[2]^\ast$ acts there as $4^{-1}=4$ and $2-[2]^\ast$ as the invertible scalar $3$. So the composite $H^1(G_0,\mathsf N)\simeq H^1(G_0,\mathsf N')\to H^1(G_0,\mathsf N_2)\to H^1(G_0,\mathsf N)$ is an isomorphism, and the middle map is injective.
\end{proof}

\subsection{The field of degree \texorpdfstring{$24$}{24}}\label{subsec:K24}
Fix $\xi_0\in\Xi^\ast$, let $G_{K_{24},\Sigma}\subseteq\GS$ be its stabilizer and $K_{24}\subset\Q_\Sigma$ the fixed field; $[K_{24}:\Q]=24$, and $\mu_5(K_{24})=\{1\}$ because the stabilizer contains elements of every determinant. By Shapiro's lemma and Kummer theory,
\[
 H^1(\GS,\mathsf N)\simeq H^1(G_{K_{24},\Sigma},\mu_5)=\bigl\{[\eta]\in K_{24}^\times/K_{24}^{\times5}:\ 5\mid v_{\mathfrak q}(\eta)\text{ for all primes }\mathfrak q\nmid70\bigr\}.
\]
For $\eta\in K_{24}$ and $\xi=g\xi_0\in\Xi^\ast$ put $\eta_\xi=g(\eta)$, and $\eta_0=1$; the family $(\eta_\xi)$ is the family of conjugates of $\eta$, indexed by $\Xi^\ast$. The scalars $\F^\times$ act on $\Xi$ commuting with $\GS$, so they induce automorphisms $\sigma_c$ of $K_{24}$, $c\in\F^\times$, with $\sigma_c(\eta)=\eta_{c\xi_0}$; $\sigma_2$ generates this cyclic group of order four. The pairs in $\Xi^\ast\times\Xi^\ast$ form five $\GS$-orbits: the four orbits of dependent pairs $(\xi,c\xi)$, whose stabilizer field is $K_{24}$, and the orbit of independent pairs, whose stabilizer field is $\Q(E[5])$, of degree $480$. Theorem~\ref{thm:descent} therefore reads as follows.

\begin{corollary}\label{cor:descent}
Let $\eta\in\mathcal O_{K_{24}}^\times$. The class $[\eta]$ lies in the image of $H^1(\GS,Q)$ if and only if
\begin{itemize}
\item[(D1)] $\eta\,\sigma_c(\eta)/\sigma_{c+1}(\eta)\in K_{24}^{\times5}$ for $c=1,2,3,4$, where $\sigma_5(\eta)$ is read as $1$, and
\item[(D2)] $\eta_{\xi}\eta_{\xi'}/\eta_{\xi+\xi'}\in\Q(E[5])^{\times5}$ for one, equivalently every, basis $(\xi,\xi')$ of $\Xi$.
\end{itemize}
If $\sigma_2(\eta)\in\eta^2K_{24}^{\times5}$, then \textup{(D1)} holds. If \textup{(D1)} and \textup{(D2)} hold, the corresponding class of $H^1(\GS,Q)$ lies in $\operatorname{Sel}_Q$, and it is nonzero if and only if $\eta\notin K_{24}^{\times5}$.
\end{corollary}
\begin{proof}
The first statement is Theorem~\ref{thm:descent} with the orbit decomposition. If $\sigma_2(\eta)\equiv\eta^2$ modulo fifth powers, then $\sigma_c(\eta)\equiv\eta^c$ for all $c\in\F^\times$, and (D1) follows: for $c=1,2,3$ the exponent is $1+c-(c+1)=0$, while for $c=4$ the denominator is $1$ and the exponent is $5$. At $2$ every local $Q$-class is unramified by Proposition~\ref{prop:local27}, and at $5$ the local condition defining $\operatorname{Sel}_Q$ is the full space. It remains to show that the class $[a]$ attached to a unit $\eta$ vanishes on $G_7$. The module $\Xi\simeq R(1)$ has $\Xi^{G_7}\ne0$ by Lemma~\ref{lem:tate} (the eigenvalue of $\mathsf f_7$ on $R(1)^{I_7}$ is $3\cdot2=1$). Let $\xi\in\Xi^{G_7}$ be nonzero. Evaluation at $\xi$ is a $G_7$-equivariant surjection $Q\to\mu_5$ whose kernel is the line $Q^{I_7}$, an unramified character with Frobenius eigenvalue $4$. Its Tate dual has eigenvalue $2/4=3$ in $\F_5$, so neither line has $G_7$-invariants. Local duality and (LE) at $7$ now give $H^0=H^1=H^2=0$ for the kernel and $H^1(\Q_7,Q)\to H^1(\Q_7,\mu_5)=\Q_7^\times\otimes\F$ is injective. The image of $[a]|_{G_7}$ is the Kummer class of $\eta_\xi\in\Q_7^\times$, which is trivial because $\eta_\xi$ is a unit and $\Z_7^\times\otimes\F=0$. Injectivity of $H^1(\GS,Q)\to H^1(\GS,\mathsf N)$ gives the nonvanishing criterion.
\end{proof}

To make $K_{24}$ explicit we use the curve $E_0$ of Section~\ref{subsec:manin}, written as $\mathsf Y^2=4x^3+x^2+18x-23$ with $\mathsf Y=2y+x+1$. The isogeny $E_0\to E$ of degree $6$ identifies $E_0[5]$ with $E[5]$ compatibly with the Weil pairings up to the exponent $6\equiv1\pmod5$. Use the primitive root $\zeta$ fixed in Section~\ref{subsec:scalar} and, for a nonzero $\mathsf P\in E_0[5]$, put
\[
 \mathsf y(\mathsf P)=\sum_{c=1}^{4}\zeta^{c}\,\mathsf Y(c\mathsf P).
\]
Since $g\zeta=\zeta^{\det g}$ for the action on $E_0[5]$, one has $g\,\mathsf y(\mathsf P)=\mathsf y\bigl(\det(g)^{-1}g\mathsf P\bigr)$: the conjugates of $\mathsf y(\mathsf P)$ are permuted as the nonzero elements of $E[5](-1)\simeq\Xi$. The following facts are obtained from the defining polynomial and its trace form. The polynomials identifying the primitive parameter with the torsion coordinates are printed in Appendix~\ref{app:seedtable}; their quotient-ring verification is in Section~\ref{app:geo-seed}.
\begin{itemize}
\item[(K1)] The minimal polynomial of $\mathsf y=\mathsf y(\mathsf P)$ over $\Q$ has degree $24$; it is irreducible modulo $3$. Hence the $24$ numbers $\mathsf y(\mathsf P)$ are distinct, $K_{24}=\Q(\mathsf y)$ after a choice of identification $\Xi\simeq E_0[5](-1)$, and $\sigma_c(\mathsf y(\mathsf P))=\mathsf y(c\mathsf P)$; in particular $\sigma_4(\mathsf y)=-\mathsf y$.
\item[(K2)] $K_{24}$ has signature $(4,10)$ and discriminant $2^{16}5^{23}7^{16}$; the integral lattice is given in Section~\ref{app:integralbasis}. The verification of the marked class in Appendix~\ref{app:fourier-direct} uses the power coordinate $\tau_0$ directly. The basis is expressed in the reduced primitive coordinate $\tau_0$, where $\tau_0$ is a root of the degree-$24$ reciprocal polynomial in Section~\ref{app:seedtable}. In this basis all multiplication coefficients are integers, and the trace Gram determinant has the displayed value. For $v=2,5,7$, let $J_v$ be the radical of the ideal generated by $v$ in the candidate order. The pairs $(\log_v[\mathcal O:J_v],\log_v[\mathcal O:J_v^2])$ in this order $\mathcal O$ are respectively $(8,16),(1,2),(8,16)$. The local regularity argument in Section~\ref{subsec:maxorder} proves maximality at these three primes. At all other primes the discriminant is a unit. The reduced defining polynomial has exactly four real roots by Sturm\textquotesingle s theorem.
\end{itemize}

\subsection{The unit}\label{subsec:unit}
We exhibit a unit whose class generates $\operatorname{Sel}_Q$ once the dimension bound in Theorem~\ref{thm:SelQ} is applied. The degree-$24$ coordinates for the following unit and its dependent-pair root are given in Appendix~\ref{app:seedtable}. For the independent pairs, Section~\ref{app:root80} constructs the fifth root as a monic linear gcd. The electronic tables also contain a check with an ordinary secant slope as primitive coordinate.
\begin{itemize}
\item[(U1)] There is $\alpha\in K_{24}$ whose minimal polynomial is monic with integer coefficients and constant term $\pm1$; hence $\alpha\in\mathcal O_{K_{24}}^\times$.
\item[(U2)] There is $\eta_{(2)}\in K_{24}^\times$ with $\sigma_2(\alpha)=\alpha^2\eta_{(2)}^5$.
\item[(U3)] For an unordered triple $T=\{\xi,\xi',-\xi-\xi'\}\subset\Xi^\ast$ with $\xi,\xi'$ independent, let $K_{80}$ be the fixed field of its stabilizer in $\Q(E[5])$. Put $\tilde\alpha=(\alpha/\sigma_4(\alpha))^3$. The product $D_T=\prod_{v\in T}\tilde\alpha_v$ generates $K_{80}$, and the monic linear gcd described below gives an element $\varrho\in K_{80}$ with $\varrho^5=D_T$.
\item[(U4)] At the simple root $\tau_0=156\bmod1301$ of the reduced degree-$24$ model in (K2), one obtains $\alpha\equiv1214$ and $1214^{260}\equiv1019\ne1\pmod{1301}$. In this calculation $260=(1301-1)/5$.
\end{itemize}
The element $\tilde\alpha$ of (U3) is the \emph{odd normalization} of $\alpha$: it satisfies $\tilde\alpha_{-\xi}=\tilde\alpha_\xi^{-1}$ exactly, and $\tilde\alpha\in\alpha\,K_{24}^{\times5}$ by (U2), because $\sigma_4(\alpha)\equiv\alpha^4$ modulo fifth powers and $\alpha^{-9}=\alpha\cdot\alpha^{-10}$.

\paragraph{Why the root belongs to the required field.}
The $80$ triples form one orbit because $\operatorname{GL}_2(\F)$ acts transitively on ordered bases of the twisted plane. Their products $D_T$ are distinct by the calculation modulo $15461^2$ in Section~\ref{app:root80}, so the stabilizer of $D_T$ is exactly the stabilizer of $T$. For the integer polynomial $G$ printed there, the equality $\prod_T(Y-D_T)=\prod_{G(r)=0}(Y-r^5)$ implies that precisely one root $r$ satisfies $r^5=D_T$. Hence $\gcd(G(Z),Z^5-D_T)=Z-r$ in $\Q(D_T)[Z]$. The index $-\xi-\xi'$ in $T$ contributes $\tilde\alpha_{\xi+\xi'}^{-1}$ by the odd normalization. Thus the computed fifth power is the multiplicative difference for this independent pair in (D2). The coefficient bound and the exact finite operations proving the product identity are given in Section~\ref{app:root80}.

\begin{theorem}\label{thm:class}
The unit $\tilde\alpha$ satisfies \textup{(D1)} and \textup{(D2)}, and the corresponding class is a generator of $\operatorname{Sel}_Q$.
\end{theorem}
\begin{proof}
(D1) follows from (U2) and Corollary~\ref{cor:descent}. For (D2), take the triple of (U3): since $\xi''=-(\xi+\xi')$ and $\tilde\alpha_{-\xi}=\tilde\alpha_\xi^{-1}$, the product $\tilde\alpha_\xi\tilde\alpha_{\xi'}\tilde\alpha_{\xi''}$ equals $\tilde\alpha_\xi\tilde\alpha_{\xi'}/\tilde\alpha_{\xi+\xi'}$, which is the fifth power of $\varrho\in K_{80}\subset\Q(E[5])$. By (U4), $\tilde\alpha$ is not a fifth power. Corollary~\ref{cor:descent} gives a nonzero class of $\operatorname{Sel}_Q$, which generates by Theorem~\ref{thm:SelQ}.
\end{proof}

\subsection{Admissible systems of radicals}\label{subsec:radicals}
We now describe the torsor $\mathcal A$ of Section~\ref{sec:torsor} in terms of fifth roots of the conjugates of $\tilde\alpha$. A \emph{system of radicals} is a family $b=(b(\xi))_{\xi\in\Xi}$ of algebraic numbers with $b(0)=1$ and $b(\xi)^5=\tilde\alpha_\xi$. Regarding $b$ as an element of $\operatorname{Map}(\Xi^\ast,\overline{\Q}^\times)$, its coboundary is
\[
 (\dd b)(g)\colon\ \xi\longmapsto\frac{g\bigl(b(g^{-1}\xi)\bigr)}{b(\xi)}\in\mu_5\qquad(g\in\GS),
\]
so that $\dd b$ is a cocycle with values in $\mathsf N$. The system is \emph{admissible} if every $(\dd b)(g)$ is a homomorphism $\Xi\to\mu_5$, that is, $(\dd b)(g)=\mathbf e(a_b(g),\cdot)$ for some $a_b(g)\in Q$. The group $Q$ acts on systems of radicals by $(y\cdot b)(\xi)=\mathbf e(y,\xi) b(\xi)$.

\begin{proposition}\label{prop:admissible}
\begin{enumerate}
\item[(i)] Admissible systems exist. For an admissible system $b$, the map $a_b$ is a cocycle representing the class of Theorem~\textup{\ref{thm:class}}, and $b(-\xi)=b(\xi)^{-1}$ for all $\xi$.
\item[(ii)] The admissible systems form a single orbit of $Q$, of cardinality $25$, and $a_{y\cdot b}(g)=a_b(g)+g\cdot y-y$.
\item[(iii)] Exactly one admissible system has $a_b|_{G_7}=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $a'$ be a cocycle representing the class of Theorem~\ref{thm:class}. The cocycle $g\mapsto\mathbf e(a'(g),\cdot)$ with values in $\mathsf N\subset\operatorname{Map}(\Xi^\ast,\overline{\Q}^\times)$ is a coboundary in the latter module, because $H^1(G_{\Q},\operatorname{Map}(\Xi^\ast,\overline{\Q}^\times))=H^1(G_{K_{24}},\overline{\Q}^\times)=0$ by Shapiro's lemma and Hilbert's Theorem~90. So there is $b_0\colon\Xi^\ast\to\overline{\Q}^\times$ with $(\dd b_0)(g)=\mathbf e(a'(g),\cdot)$. Then $\xi\mapsto b_0(\xi)^5$ is equivariant, so $b_0(\xi_0)^5\in K_{24}^\times$, and by the definition of the correspondence in Section~\ref{subsec:K24} this element and $\tilde\alpha$ give the same class in $H^1(G_{K_{24}},\mu_5)$. Explicitly their crossed homomorphisms differ by a coboundary. The Kummer isomorphism with $K_{24}^\times/K_{24}^{\times5}$ gives equality of their multiplicative classes; hence $b_0(\xi_0)^5=\tilde\alpha\,\eta^5$ with $\eta\in K_{24}^\times$, and $b(\xi)=b_0(\xi)/\eta_\xi$ is an admissible system with $a_b=a'$. For any admissible $b$, the class of the cocycle $\dd b$ in $H^1(\GS,\mathsf N)$ is the Kummer class $[\tilde\alpha]$, so $a_b$ represents the class of Theorem~\ref{thm:class} by the injectivity in Theorem~\ref{thm:descent}. The function $\xi\mapsto b(\xi)b(-\xi)$ takes values in $\mu_5$ and is equivariant, because each $(\dd b)(g)$ is a homomorphism; so it is trivial, as $\mathsf N^{\GS}=1$.

(ii) If $b$ is admissible and $\phi\colon\Xi^\ast\to\mu_5$ is any map, then $\dd(\phi b)=\dd\phi\cdot\dd b$ in $\mathsf N$. So $\phi b$ is admissible if and only if $\dd\phi$ has values in $Q$, that is, the image of $\phi$ in $\mathsf N/Q$ is $\GS$-invariant; by Theorem~\ref{thm:descent} this means $\phi=\mathbf e(y,\cdot)$ for some $y\in Q$. The formula for $a_{y\cdot b}$ is a direct computation.

(iii) The class of $a_b$ vanishes on $G_7$, so $a_b|_{G_7}=\dd y_0$ for some $y_0\in Q$, unique since $H^0(\Q_7,Q)=0$; by (ii), $(-y_0)\cdot b$ is the unique admissible system in the orbit whose cocycle vanishes on $G_7$.
\end{proof}

The next statement shows how admissible systems are computed from the relations (D1) and (D2). Let $\mathsf n$ denote the element $-1\in\operatorname{GL}_2(\F)=\operatorname{Gal}(\Q(E[5])/\Q)$; it fixes $\mu_5$ and maps $\tilde\alpha_\xi$ to $\tilde\alpha_{-\xi}=\tilde\alpha_\xi^{-1}$. For $\xi,\xi'\in\Xi$ the element $(\nabla\tilde\alpha)(\xi,\xi')=\tilde\alpha_\xi\tilde\alpha_{\xi'}/\tilde\alpha_{\xi+\xi'}$ is a fifth power in $\Q(E[5])$ by Theorem~\ref{thm:class}, and among its five fifth roots there is exactly one, denoted $\varrho(\xi,\xi')$, with $\mathsf n(\varrho(\xi,\xi'))\,\varrho(\xi,\xi')=1$: if $\varrho$ is a fifth root then $\mathsf n(\varrho)\varrho\in\mu_5$, and replacing $\varrho$ by $\zeta^j\varrho$ multiplies this by $\zeta^{2j}$. By uniqueness, $\varrho(-\xi,-\xi')=\mathsf n(\varrho(\xi,\xi'))=\varrho(\xi,\xi')^{-1}$. Moreover $\xi\mapsto\tilde\alpha_\xi$ induces an injective homomorphism $\Xi\to\Q(E[5])^\times/\Q(E[5])^{\times5}$. Indeed, if $a'$ is a cocycle representing the class of Theorem~\ref{thm:class}, the Kummer character of $\tilde\alpha_\xi$ on $G_{\Q(E[5])}$ is $h\mapsto\mathbf e(a'(h),\xi)$, by the correspondence of Section~\ref{subsec:K24}; this is additive in $\xi$, and it is nontrivial for $\xi\ne0$ because $a'$ maps $\ker\rho$, the image of $G_{\Q(E[5])}$ in $\GS$, onto $Q$ (proof of Lemma~\ref{lem:torsor}).

\begin{proposition}\label{prop:radicalconstruction}
Let $(\xi_1,\xi_2)$ be a basis of $\Xi$ and let $b_1,b_2$ be fifth roots of $\tilde\alpha_{\xi_1},\tilde\alpha_{\xi_2}$. Define $b(0)=1$, $b(\xi_i)=b_i$, $b(2\xi_i)=b_i^2/\varrho(\xi_i,\xi_i)$, $b(-\xi)=b(\xi)^{-1}$ on the two axes, and
\[
 b(i\xi_1+j\xi_2)=\frac{b(i\xi_1)\,b(j\xi_2)}{\varrho(i\xi_1,j\xi_2)}\qquad(i,j\in\F^\times).
\]
Then $b$ is an admissible system, and every admissible system arises in this way from exactly one pair $(b_1,b_2)$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:admissible}(i) there exists an admissible system $b^0$. The homomorphism $Q\to\mu_5^2$ given by $y\mapsto(\mathbf e(y,\xi_1),\mathbf e(y,\xi_2))$ is an isomorphism, since $(\xi_1,\xi_2)$ is a basis of the dual plane. Exactly one translate $b'$ of $b^0$ therefore has the two prescribed axis values. For all pairs $(\xi,\xi')$, its multiplicative difference $(\nabla b')(\xi,\xi')$ is equivariant: the factors contributed by $\dd b'(g)$ cancel by additivity. Thus it lies in the torsion field, and since $b'(-\xi)=b'(\xi)^{-1}$ it is the unique fifth root with $\mathsf n(r)r=1$. It equals $\varrho(\xi,\xi')$. Applying this identity first to the doubled basis vectors and then to the pairs on different axes recovers exactly the displayed construction of $b$. Thus $b=b'$ and it is admissible. Uniqueness follows from the same isomorphism on the two axis values.
\end{proof}

\subsection{The polynomial of degree \texorpdfstring{$25$}{25} and the midpoint polynomial}\label{subsec:f25}
Let $b$ be the admissible system of Proposition~\ref{prop:admissible}(iii) and $a=a_b$ the corresponding normalized cocycle; this is the cocycle used in Section~\ref{sec:torsor}. For $x\in\mathcal A$ put
\[
 s_x=\sum_{\xi\in\Xi^\ast}\mathbf e(x,\xi)\,b(\xi),\qquad\mathsf m_K(T)=\prod_{x\in\mathcal A}(T-s_x).
\]
Equivalently, $s_x$ is the sum of the radicals of the admissible system $x\cdot b$, so the set $\{s_x\}$ does not depend on the normalization.

\begin{proposition}\label{prop:f25}
\begin{enumerate}
\item[(i)] $g(s_x)=s_{g*x}$ for all $g\in\GS$ and $x\in\mathcal A$.
\item[(ii)] The $25$ numbers $s_x$ are distinct algebraic integers; $\mathsf m_K\in\Z[T]$ is irreducible, and $K=\Q(s_0)$. Thus $\mathsf m_K$ is the minimal polynomial of the generator $s_0$ of $K$.
\item[(iii)] The polynomial
\[
 D(T_1,T_2)=\sum_{x,y\in\mathcal A}s_{x\diamond y}\,\frac{\mathsf m_K(T_1)}{T_1-s_x}\cdot\frac{\mathsf m_K(T_2)}{T_2-s_y}
\]
has integer coefficients, and $s_{x\diamond y}=D(s_x,s_y)/\bigl(\mathsf m_K'(s_x)\mathsf m_K'(s_y)\bigr)$ for all $x,y\in\mathcal A$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) From $g(b(\xi))=\mathbf e(a(g),g\xi) b(g\xi)$ and $g\mathbf e(x,\xi)=\mathbf e(g\cdot x,g\xi)$ we get $g(s_x)=\sum_\xi\mathbf e(g\cdot x+a(g),g\xi) b(g\xi)=s_{g*x}$. (ii) For $h\in G_{\Q(E[5])}$, $h(b(\xi))=\mathbf e(a(h),\xi) b(\xi)$, and $a$ maps $G_{\Q(E[5])}$ onto $Q$ (proof of Lemma~\ref{lem:torsor}); so the $b(\xi)$, $\xi\in\Xi$, are eigenvectors for $25$ distinct characters and are linearly independent over $\Q(E[5])$. If $s_x=s_y$ then $\mathbf e(x,\xi)=\mathbf e(y,\xi)$ for all $\xi$, so $x=y$. The $b(\xi)$ are units, so the $s_x$ are algebraic integers; by (i) and transitivity $\mathsf m_K$ is irreducible over $\Q$ with integer coefficients, and the stabilizer of $s_0$ is that of $0\in\mathcal A$. (iii) The coefficients of $D$ are algebraic integers invariant under $\GS$, because $g*(x\diamond y)=(g*x)\diamond(g*y)$. Evaluating at $(s_x,s_y)$ leaves only the term indexed by $(x,y)$.
\end{proof}

By Proposition~\ref{prop:radicalconstruction}, the numbers $s_x$ are computed from the conjugates of $\tilde\alpha$ and from the fifth roots $\varrho(\xi,\xi')$, which are determined by the data (U2) and (U3). The following is \emph{certified}.
\begin{itemize}
\item[(F1)] The polynomial $\mathsf m_K$ is printed in Section~\ref{app:fieldcoeff}; all $625$ coefficients of $D$ are obtained from the bounded interpolation in Section~\ref{app:fourier-direct} (there denoted $M$). In particular $\mathsf m_K(T)=T^{25}-300\,T^{23}-319843100975\,T^{22}-144476197824586325\,T^{21}-\cdots$.
\end{itemize}
With $\gamma$ as in Section~\ref{app:geo-seed}, take $\eta_{\mathrm{odd}}=(\gamma/\sigma_4(\gamma))^3$. The identity $\sigma_2(\alpha)=\alpha^2\gamma^5$ gives $\sigma_2(\tilde\alpha)=\tilde\alpha^2\eta_{\mathrm{odd}}^5$ and $\sigma_4(\eta_{\mathrm{odd}})=\eta_{\mathrm{odd}}^{-1}$ in $K_{24}$. Hence the denominator $\varrho(\xi_i,\xi_i)$ in Proposition~\ref{prop:radicalconstruction} is precisely $\eta_{\mathrm{odd},\xi_i}^{-1}$. At the two split primes below the eighty values $D_T$ of (U3), indexed by the unordered triples $T$, are distinct at the working precision; their odd roots are thus indexed by their fifth powers. Together these facts fix every phase entering (F1). The reconstruction is carried out modulo $\mathfrak P^{112}$ for a prime $\mathfrak P$ above $15461$, a prime that splits completely in $\Q(E[5])$, by Hensel lifting of the $24$ torsion points and of $\zeta$, with all power sums formed in the free rank-$25$ Kummer algebra in the basis $b_1^ib_2^j$, $0\le i,j<5$, so that no fifth root of $\tilde\alpha_{\xi_1},\tilde\alpha_{\xi_2}$ is needed. Every archimedean absolute value of $\mathsf y$ is less than $256$, and from the expression of $\tilde\alpha$ as a polynomial in $\mathsf y$ one gets $|b(\xi)|\le2^{27}$ and $|s_x|\le\Theta_\infty:=24\cdot2^{27}$ in every complex embedding. Hence the coefficients of $\mathsf m_K$ are bounded by $(1+\Theta_\infty)^{25}$ and those of $D$ by $625\,\Theta_\infty(1+\Theta_\infty)^{48}$, and
\[
 2\cdot625\,\Theta_\infty(1+\Theta_\infty)^{48}<15461^{112},
\]
so the integers are recovered from their residues. A second computation modulo $21601^{109}$ gives the same integers. At either prime one computes the trace by summing over the $25$ character translates, equivalently $25$ times the coefficient of the trivial character. Newton identities recover the coefficients of $\mathsf m_K$, since $1,\ldots,25$ are units at each working prime. The formula in (iii) gives the coefficients of $D$ by the same finite character orthogonality in two variables. The factor $625$ in the archimedean bound accounts for all ordered pairs, and each quotient $\mathsf m_K(T)/(T-s_x)$ is a product of $24$ linear factors.

\subsection{The primes of \texorpdfstring{$K$}{K} above \texorpdfstring{$7$}{7}}\label{subsec:above7}
The reduction of $\mathsf m_K$ modulo $7$ identifies the marked prime.

\begin{proposition}\label{prop:above7}
One has
\[
 \mathsf m_K(T)\equiv(T+2)\,(T+1)^{20}\,(T^2+2T+3)\,(T^2+4T+6)\pmod7 ,
\]
and $\mathsf m_K'(5)\equiv6\pmod7$. The prime $\mathfrak p_0$ is the unique prime of $K$ above $7$ of residue degree one at which $7$ is unramified; under $K=\Q(s_0)$ it is the kernel of the homomorphism $\mathcal O_K\to\F_7$ extending $s_0\mapsto5$. The primes of $K$ above $7$ are $\mathfrak p_0$, two unramified primes $\mathfrak p_1,\mathfrak p_2$ of residue degree two, and one prime of ramification index five and residue degree four.
\end{proposition}
\begin{proof}
The factorization and the value of $\mathsf m_K'(5)$ are verified by direct computation with the integers of (F1). The simple root $5$ and the two quadratic factors, which are irreducible and coprime to the rest, lift by Hensel's lemma to factors of $\mathsf m_K$ over $\Z_7$, giving primes with ramification index $1$ and residue degrees $1,2,2$. By Lemma~\ref{lem:torsor}(iii) exactly one prime above $7$ has ramification index and residue degree $1$, namely $\mathfrak p_0$. The remaining $20$ points of $\mathcal A$ are those not fixed by $I_7$; they form $I_7$-orbits of length five, and the factor $(T+1)^{20}$ corresponds to a single prime because $\mathsf f_7$ permutes the four orbits cyclically, its eigenvalue $2$ on $\mathcal A/\mathcal A^{I_7}$ having order four.
\end{proof}

\begin{remark}\label{rem:quadratic}
The two roots of each quadratic factor in $\F_{49}$ are exchanged by Frobenius; they correspond to a pair of points $\{x,-x\}$ on the line $\mathcal A^{I_7}$, whose midpoint is $0$. Accordingly the reduction of $D(T_1,T_2)/(\mathsf m_K'(T_1)\mathsf m_K'(T_2))$ at each such pair of roots equals $5$, as one checks directly. The corresponding prime $\mathfrak Q$ of $L$ has residue degree $1$ over $\mathfrak p_i$ and $2$ over $\mathfrak p_0$, so $\operatorname{Nm}_1+\operatorname{Nm}_2-2\operatorname{Nm}_3$ maps it to $2[\mathfrak p_i]-4[\mathfrak p_0]$: in $\mathcal T$ one has $[\mathfrak p_1]=[\mathfrak p_2]=2[\mathfrak p_0]$. This relation does not decide whether $[\mathfrak p_0]$ vanishes, but it provides an independent test of the computation in Section~\ref{sec:marked}.
\end{remark}

\section{The maximal order of \texorpdfstring{$K$}{K} and the local units at \texorpdfstring{$5$}{5}}\label{sec:order}

Corollary~\ref{cor:criterion} is a statement about the image of global elements in $\mathcal U_5$. To evaluate it one needs the ring of integers of $K$, the decomposition of $5$, and explicit coordinates on $\mathcal U_5$. The ring of integers is obtained from an order with known discriminant by enlargement at the single prime $5$; no factorization of the discriminant of $\mathsf m_K$ is required.

\subsection{An order from the Fourier description}\label{subsec:fourierorder}
For $\eta\in K_{24}$, with conjugates $\eta_\xi$ as in Section~\ref{subsec:K24}, define
\[
 \mathcal G(\eta)_x=\sum_{\xi\in\Xi^\ast}\mathbf e(x,\xi)\,b(\xi)\,\eta_\xi\qquad(x\in\mathcal A).
\]
As in Proposition~\ref{prop:f25}(i), $g(\mathcal G(\eta)_x)=\mathcal G(\eta)_{g*x}$, so $\mathcal G(\eta):=\mathcal G(\eta)_0$ lies in $K$ and the $\mathcal G(\eta)_x$ are its conjugates; for example $s_0=\mathcal G(1)$.

\begin{proposition}\label{prop:fourierorder}
The lattice $\mathcal O_0=\Z\oplus\mathcal G(\mathcal O_{K_{24}})$ is an order of $K$ with $25\,\mathcal O_K\subseteq\mathcal O_0\subseteq\mathcal O_K$, and its discriminant has absolute value $25^{25}\,|d_{K_{24}}|=2^{16}5^{73}7^{16}$.
\end{proposition}
\begin{proof}
By admissibility $(\nabla b)(\xi,\xi')=b(\xi)b(\xi')/b(\xi+\xi')$ is a unit of $\Q(E[5])$ with $g\bigl((\nabla b)(\xi,\xi')\bigr)=(\nabla b)(g\xi,g\xi')$ for $g\in\GS$, and $(\nabla b)(\xi,-\xi)=1$. For $\eta,\eta'\in\mathcal O_{K_{24}}$, collecting the terms of the product according to the sum of the two indices gives
\begin{equation}\label{eq:fourierproduct}
 \mathcal G(\eta)\mathcal G(\eta')=\operatorname{Tr}_{K_{24}/\Q}\bigl(\eta\,\sigma_4(\eta')\bigr)+\mathcal G(\eta''),\qquad
 \eta''_\xi=\sum_{\substack{\xi_1+\xi_2=\xi\\ \xi_1,\xi_2\ne0}}(\nabla b)(\xi_1,\xi_2)\,\eta_{\xi_1}\eta'_{\xi_2},
\end{equation}
where the family $(\eta''_\xi)$ is equivariant and integral, so it is the family of conjugates of an element $\eta''\in\mathcal O_{K_{24}}$. Hence $\mathcal O_0$ is a ring; it consists of algebraic integers and has rank $25$, because $\eta$ is recovered from $\mathcal G(\eta)$ by Fourier inversion. Conversely let $y\in\mathcal O_K$ with conjugates $y_x$. Then $y=c+\mathcal G(\eta)$ with $c=\tfrac1{25}\operatorname{Tr}_{K/\Q}(y)$ and $\eta_\xi=(25\,b(\xi))^{-1}\sum_x\mathbf e(x,\xi)^{-1}y_x$; the family $(25\,\eta_\xi)$ is equivariant and integral, so $25y\in\mathcal O_0$. Finally $\operatorname{Tr}_{K/\Q}\mathcal G(\eta)=0$, and \eqref{eq:fourierproduct} gives $\operatorname{Tr}_{K/\Q}(\mathcal G(\eta)\mathcal G(\eta'))=25\operatorname{Tr}_{K_{24}/\Q}(\eta\sigma_4(\eta'))$. In a basis consisting of $1$ and the images of a $\Z$-basis of $\mathcal O_{K_{24}}$, the Gram matrix of the trace form of $\mathcal O_0$ is therefore the block sum of $(25)$ and $25$ times the Gram matrix of $(\eta,\eta')\mapsto\operatorname{Tr}(\eta\sigma_4(\eta'))$, whose determinant is $\pm d_{K_{24}}$ because $\sigma_4$ is an automorphism of $\mathcal O_{K_{24}}$. The value of $d_{K_{24}}$ is (K2).
\end{proof}

\subsection{The ring of integers and the prime above \texorpdfstring{$5$}{5}}\label{subsec:maxorder}
By Proposition~\ref{prop:fourierorder}, $[\mathcal O_K:\mathcal O_0]$ divides a power of $5$, so the order $\mathcal O_0$ is maximal at every prime different from $5$. At $5$ one computes with successive endomorphism rings of radical ideals, as in the standard order algorithms of \cite{Cohen}. For any tested order $\mathcal O'$ put $\mathfrak j_5=\sqrt{5\mathcal O'}$. The map $z\mapsto z^{25}$ on the $25$-dimensional algebra $\mathcal O'/5\mathcal O'$ has kernel $\mathfrak j_5/5\mathcal O'$: each nilpotent element has nilpotence index at most the dimension, whereas Frobenius is injective on the reduced algebra. Compute the multiplier ring $(\mathfrak j_5:\mathfrak j_5)$ by testing products of a basis of $\mathfrak j_5$. It lies in $5^{-1}\mathcal O'$ because $5\in \mathfrak j_5$. At each step the new lattice is checked to be an order. Its final maximality will follow from a separate local calculation.
The following is \emph{certified}.
\begin{itemize}
\item[(O1)] Starting from $\mathcal O_0$, with its multiplication table computed from \eqref{eq:fourierproduct}, the iteration $\mathcal O'\mapsto$ (multiplier ring of the radical of $5\mathcal O'$) produces seven strict enlargements $\mathcal O_0\subsetneq\mathcal O_1\subsetneq\dots\subsetneq\mathcal O_7$, of indices $5^2,5^3,5^4,5,5^2,5^3,5^4$, and then stabilizes. The quotient of $\mathcal O_7/5\mathcal O_7$ by its radical is $\F_5$.
\end{itemize}

\begin{proposition}\label{prop:OK}
$\mathcal O_7=\mathcal O_K$, and $|d_K|=2^{16}\,5^{35}\,7^{16}$. There is a unique prime $\mathfrak p_5$ of $K$ above $5$; it has residue degree one and ramification index $25$. The field $K$ has five real and ten complex places, so $\mathcal O_K^\times$ has rank $14$.
\end{proposition}
\begin{proof}
Set $\mathfrak j_5=\sqrt{5\mathcal O_7}$. The multiplication table of (O1) gives $[\mathcal O_7:\mathfrak j_5]=5$ and $[\mathcal O_7:\mathfrak j_5^2]=25$. Here is the local criterion underlying the computation, also used in (K2). For an order $A$ in a number field and a prime $v$, put $J_v=\sqrt{vA}$. The ring $A/J_v$ is a product of residue fields $k_{\mathfrak m}$ over the maximal ideals above $v$. The module $J_v/J_v^2$ decomposes as the direct sum of the spaces $\mathfrak m A_{\mathfrak m}/(\mathfrak m A_{\mathfrak m})^2$. Each space has positive dimension over $k_{\mathfrak m}$ by Nakayama's lemma, since $A_{\mathfrak m}$ is a one-dimensional Noetherian local domain. If $[A:J_v^2]=[A:J_v]^2$, then the sums of residue degrees weighted by these dimensions and by $1$ coincide. Thus every dimension is $1$ and each local ring is regular of dimension one, hence a discrete valuation ring. This proves maximality at $v$. The index calculation uses the kernel of a sufficiently high Frobenius power modulo $v$ and the products of lifts of a basis of this kernel together with $v$ times those lifts, modulo $v^2$. The equality of indices for $v=5$ proves that $\mathcal O_7$ is maximal there, and Fourier inversion proves maximality away from $5$. The total index is $5^{19}$, so $|d_K|=2^{16}5^{73-38}7^{16}$. The maximal ideals of $\mathcal O_K$ above $5$ correspond to the simple factors of $\mathcal O_K/5\mathcal O_K$ modulo its radical; by (O1) there is one, with residue field $\F_5$. For the signature, a complex conjugation acts on $\mathcal A$ as an affine involution whose linear part has eigenvalues $1,-1$; it has a fixed point because $H^1(\R,Q)=0$, so its fixed points form a line of five points, which are the real embeddings of $K$.
\end{proof}

Let $K_{\mathfrak p_5}$ be the completion of $K$ at $\mathfrak p_5$; it is a totally ramified extension of $\Q_5$ of degree $25$, and $\mathcal U_5=\mathcal O_{K_{\mathfrak p_5}}^\times\otimes\F$. In particular $I_5$ acts transitively on $\mathcal A$. The same local calculation at all primes in the discriminant gives the following checks: for $v\in\{2,5,7\}$ the radical $\mathfrak J_v$ of $v\mathcal O_7$ satisfies $[\mathcal O_7:\mathfrak J_v^2]=[\mathcal O_7:\mathfrak J_v]^2$, with $[\mathcal O_7:\mathfrak J_v]=2^9,5,7^9$ respectively; so every localization of $\mathcal O_7$ at a prime above $2$, $5$ or $7$ has a principal maximal ideal, which again shows that $\mathcal O_7$ is integrally closed.

\subsection{Coordinates on the local units}\label{subsec:localunits}
Use the element $\pi\in\mathcal O_K$ specified by the uniformizer row in Section~\ref{app:witnessrows}. Its integral characteristic polynomial is Eisenstein at $5$ by Section~\ref{app:fourier-direct}, so $v_{\mathfrak p_5}(\pi)=1$ for the valuation with $v_{\mathfrak p_5}(5)=25$. Write $U^{(n)}=1+\pi^n\mathcal O_{K_{\mathfrak p_5}}$ for $n\ge1$.

\begin{proposition}\label{prop:unitbasis}
The space $\mathcal U_5$ has dimension $25$, and the classes of
\[
 \upsilon_i=1+\pi^i,\qquad 1\le i\le31,\quad 5\nmid i,
\]
form a basis.
\end{proposition}
\begin{proof}
The field $K_{\mathfrak p_5}$ does not contain $\mu_5$, since $[\Q_5(\mu_5):\Q_5]=4$ does not divide $25$. By the structure of the unit group of a local field \cite[Chap.~II, \S5]{NeukirchANT}, $\mathcal O_{K_{\mathfrak p_5}}^\times\simeq\mu_4\times\Z_5^{25}$, so $\dim\mathcal U_5=25$ and $\mathcal U_5$ is the image of $U^{(1)}$. There are $31-6=25$ elements $\upsilon_i$, so it suffices to show that they span. Each quotient $U^{(n)}/U^{(n+1)}$ is isomorphic to $\F_5$, and $\upsilon_n^{\,c}\equiv1+c\pi^n$ modulo $U^{(n+1)}$. Since $v_{\mathfrak p_5}(5)=25$, the binomial expansion gives, for $1\le i\le6$,
\[
 (1+\pi^i)^5\equiv1+\pi^{5i}\pmod{U^{(5i+1)}},
\]
the other terms having valuation at least $\min(25+i,\,25+2i)>5i$. Thus for $n\in\{5,10,\dots,30\}$ every class of $U^{(n)}/U^{(n+1)}$ is represented by a fifth power of an element of $U^{(n/5)}$. For $n\ge32$ every element of $U^{(n)}$ is a fifth power: the logarithm maps $U^{(n)}$ isomorphically onto $\pi^n\mathcal O_{K_{\mathfrak p_5}}$ when $n>25/4$, and $\tfrac15\pi^n\mathcal O_{K_{\mathfrak p_5}}=\pi^{n-25}\mathcal O_{K_{\mathfrak p_5}}$ with $n-25\ge7>25/4$. By successive approximation through the levels $n=1,\dots,31$, every element of $U^{(1)}$ is the product of a fifth power and of powers of the $\upsilon_i$.
\end{proof}

The proof is an algorithm. For $\gamma\in\mathcal O_K$ prime to $\mathfrak p_5$, the element $\gamma^4$ lies in $U^{(1)}$; removing the levels $n=1,\dots,31$ in order, by a power of $\upsilon_n$ if $5\nmid n$ and by a fifth power of $\upsilon_{n/5}$ otherwise, yields a vector $\mathsf c(\gamma)\in\F^{25}$ with $[\gamma^4]=\sum_i\mathsf c_i(\gamma)[\upsilon_i]$ in $\mathcal U_5$. The map $\gamma\mapsto\mathsf c(\gamma)$ is a homomorphism, equal to $4$ times the coordinate map of $\mathcal U_5$ in the basis $([\upsilon_i])$. Since $25\,\mathcal O_K=\mathfrak p_5^{50}$ and only the levels below $32$ are needed, the computation takes place in $\mathcal O_K/25\,\mathcal O_K$ and involves only the multiplication table of $\mathcal O_K$.

\section{The marked class: proofs of Theorems~\ref{thm:C} and~\ref{thm:A}}\label{sec:marked}

Everything is now in place to evaluate the criterion of Corollary~\ref{cor:criterion}. The global elements required are fourteen units and generators of a few principal prime ideals; each is certified by an exact norm, and the conclusion is a comparison of two ranks over $\F$.

\subsection{Incidence relations from split primes}\label{subsec:splitprimes}
For a prime number $p$ and a simple root $\bar s\in\F_p$ of $\mathsf m_K$ modulo $p$, Hensel's lemma gives an embedding $K\hookrightarrow\Q_p$ with $s_0\mapsto\tilde s\equiv\bar s$; let $\mathfrak q_{p,\bar s}$ be the corresponding prime of $K$, of residue degree one. Write $\operatorname{Mid}(T_1,T_2)=D(T_1,T_2)/(\mathsf m_K'(T_1)\mathsf m_K'(T_2))$.

\begin{lemma}\label{lem:splitincidence}
Let $p\notin\{2,5,7\}$ be a prime such that $\mathsf m_K$ is separable modulo $p$, and let $\bar s_1\ne\bar s_2$ be roots of $\mathsf m_K$ in $\F_p$. Then $\bar s_3=\operatorname{Mid}(\bar s_1,\bar s_2)$ is a root of $\mathsf m_K$ in $\F_p$, and there is a prime $\mathfrak Q$ of $L$ with $\operatorname{Nm}_j(\mathfrak Q)=\mathfrak q_{p,\bar s_j}$ for $j=1,2,3$. Consequently
\[
 [\mathfrak q_{p,\bar s_1}]+[\mathfrak q_{p,\bar s_2}]-2[\mathfrak q_{p,\bar s_3}]=0\quad\text{in }\mathcal T .
\]
\end{lemma}
\begin{proof}
Fix an embedding $\imath\colon\overline{\Q}\hookrightarrow\overline{\Q}_p$. The roots of $\mathsf m_K$ in $\overline{\Q}_p$ are the $\imath(s_x)$, so the Hensel lifts are $\tilde s_1=\imath(s_x)$ and $\tilde s_2=\imath(s_y)$ for unique $x\ne y$ in $\mathcal A$. By Lemma~\ref{lem:torsor}(i) there is $g\in\GS$ with $g*x_1=x$ and $g*x_2=y$, hence $g*x_3=x\diamond y$. The embedding $\imath\circ g$ maps $L=\Q(s_{x_1},s_{x_2})$ into $\Q_p$ and defines a prime $\mathfrak Q$ of $L$ of residue degree one. By Proposition~\ref{prop:f25}(iii) it maps $s_{x_3}$ to $\imath(s_{x\diamond y})=\operatorname{Mid}(\tilde s_1,\tilde s_2)\in\Z_p$, which is therefore a root of $\mathsf m_K$ reducing to $\bar s_3$. The prime of $K$ below $\mathfrak Q$ with respect to $\iota_j$ is given by $s_0\mapsto\imath(g(s_{x_j}))=\tilde s_j$, so it is $\mathfrak q_{p,\bar s_j}$, and all residue degrees are one.
\end{proof}

\subsection{The certificate}\label{subsec:certificate}
Each element in (M1)--(M3) is given in Section~\ref{app:witnessrows}
as a rational constant plus the Fourier transform of an explicit
polynomial of degree below $24$. Formula~\eqref{eq:z-print} gives all
its conjugates. Their product gives the signed norm, while the
interpolation in Section~\ref{app:fourier-direct} specifies the
prime generated by the element. The same construction gives its
local coordinates in the basis of Proposition~\ref{prop:unitbasis}.
The finite assertions used here are as follows.
\begin{itemize}
\item[(M1)] There are $\vartheta_1,\dots,\vartheta_{14}\in\mathcal O_K$ with $\operatorname{Nm}_{K/\Q}(\vartheta_i)=\pm1$.
\item[(M2)] For each $p\in\{103,641,673\}$ the polynomial $\mathsf m_K$ is separable modulo $p$ and has exactly five roots in $\F_p$. For each such root $\bar s$ there is $\gamma_{p,\bar s}\in\mathcal O_K$ with $|\operatorname{Nm}_{K/\Q}(\gamma_{p,\bar s})|=p$ whose image under the homomorphism $\mathcal O_K\to\F_p$ extending $s_0\mapsto\bar s$ is zero.
\item[(M3)] There is $\gamma_0\in\mathcal O_K$ with $|\operatorname{Nm}_{K/\Q}(\gamma_0)|=7$ whose image under the homomorphism $\mathcal O_K\to\F_7$ extending $s_0\mapsto5$ is zero.
\item[(M4)] In the coordinates $\mathsf c$ of Section~\ref{subsec:localunits},
start with the fourteen unit rows $\mathsf c(\vartheta_i)$. For each prime
in the order shown, append all rows
$\mathsf c(\gamma_{p,\bar s_1})+\mathsf c(\gamma_{p,\bar s_2})-
2\,\mathsf c(\gamma_{p,\bar s_3})$, where $\bar s_1\ne\bar s_2$
are roots modulo $p$ and $\bar s_3=\operatorname{Mid}(\bar s_1,\bar s_2)$.
The final row is $\mathsf c(\gamma_0)$. The rank after each addition is
\[
\begin{array}{@{}lrrrrr@{}}
\toprule
\text{Rows just added} & \text{units} & p=103 & p=641 & p=673 & \gamma_0\\
\midrule
\text{Cumulative rank over }\F_5 & 14 & 17 & 20 & 23 & 24\\
\bottomrule
\end{array}
\]
\end{itemize}
The elements of (M2) and (M3) generate the primes $\mathfrak q_{p,\bar s}$ and $\mathfrak p_0$: each lies in the prime and has the same norm. Indeed integrality and $\gamma\in\mathfrak q$ give $(\gamma)\subseteq\mathfrak q$, and equal ideal norms force equality. The proof only uses the outputs of these determinant, residue and rank calculations; discovery of the witnesses used PARI/GP \cite{PARI}.

\paragraph{The marked row and the minor.}
Write a digit string in blocks of five in increasing order of the
indices $1\le i\le31$ with $5\nmid i$. A unit row means
$\mathsf c(\vartheta_j)$. A row labelled $(p;a,b,m)$ means
$\mathsf c(\gamma_{p,a})+\mathsf c(\gamma_{p,b})-2\mathsf c(\gamma_{p,m})$
with each entry represented in $\{0,1,2,3,4\}$.
The last row is $\mathsf c(\gamma_0)$.
{\small
\begin{longtable}{@{}l l@{}}\toprule
Element or midpoint triple & Fourth-power local coordinates\\\midrule\endhead
$\vartheta_{1}$ & \texttt{03341 24221 00310 11033 13140}\\
$\vartheta_{2}$ & \texttt{14244 10330 20000 31141 34114}\\
$\vartheta_{3}$ & \texttt{33140 03301 40121 02200 02224}\\
$\vartheta_{4}$ & \texttt{33141 44204 23122 04434 13040}\\
$\vartheta_{5}$ & \texttt{10023 44243 24221 33433 21414}\\
$\vartheta_{6}$ & \texttt{43031 44112 41100 34330 12204}\\
$\vartheta_{7}$ & \texttt{44144 34300 20130 42131 00420}\\
$\vartheta_{8}$ & \texttt{02410 01231 32142 33410 24242}\\
$\vartheta_{9}$ & \texttt{32323 33421 33222 03333 00232}\\
$\vartheta_{10}$ & \texttt{24411 04142 42431 41103 13244}\\
$\vartheta_{11}$ & \texttt{00231 41214 43222 14043 03130}\\
$\vartheta_{12}$ & \texttt{44440 31340 02000 00313 31414}\\
$\vartheta_{13}$ & \texttt{10023 41302 33001 11212 14314}\\
$\vartheta_{14}$ & \texttt{22014 01200 03310 03202 40210}\\
\midrule
$(103;39,40,92)$ & \texttt{43444 01222 00430 21124 33322}\\
$(103;39,42,40)$ & \texttt{00112 14301 31034 04324 41301}\\
$(103;39,92,102)$ & \texttt{12221 23002 20212 33303 11224}\\
\midrule
$(641;145,296,622)$ & \texttt{24430 02301 34434 34401 02130}\\
$(641;145,384,296)$ & \texttt{10044 24220 04024 31430 04111}\\
$(641;145,464,384)$ & \texttt{01321 12112 11042 40144 00122}\\
\midrule
$(673;98,225,243)$ & \texttt{11141 10301 23103 30324 32132}\\
$(673;98,243,267)$ & \texttt{33440 01140 04322 10202 00442}\\
$(673;98,267,381)$ & \texttt{33033 21311 11201 11212 24104}\\
\midrule
$\gamma_0$ at $(7,5)$ & \texttt{24443 43331 31111 03313 33314}\\
\bottomrule\end{longtable}}
Let $M_*$ be the integer matrix formed by these $24$ rows. Remove
column $12$ (numbering the columns from $1$); the resulting square
matrix $M_*'$ has
\[
      \det M_*'=-1\,111\,380\,325\,439\,826\equiv4\pmod5 .
\]
For a second direct distinction between the last row and the
preceding ones, let
$\theta_*=(3,2,4,2,0,2,4,2,0,\ldots,0)^{\mathsf t}$ have $25$
entries. Then $M_*\theta_*=(0,\ldots,0,4)^{\mathsf t}$ in
$\F^{24}$. The marked dot product is
$3\cdot2+2\cdot4+4\cdot4+2\cdot4+2\cdot4+4\cdot3+2\cdot3
=64\equiv4$. The nonzero minor gives independence of the $24$ rows.
All incidence rows from the three primes annihilate the two
independent restrictions of global characters by
Corollary~\ref{cor:criterion}, so their span with the units has rank
at most $23$. The first $23$ rows give the other inequality.
In particular the printed $14$, then $17$, $20$ and $23$ independent
rows yield the claimed intermediate ranks: for each prime the five
rational roots correspond to the fixed points of one affine
Frobenius, hence form an affine line. The midpoint map on functions
on five points has kernel the two-dimensional space of affine
functions on that line, by the proof of Lemma~\ref{lem:jensen}.
Thus all ten relations of each prime add at most three dimensions.

The fixed column $\theta_*$ is written in the digit convention
$\mathsf c(z)=[z^4]$. The functional on local units that it defines
is $z\mapsto\mathsf c(z)\theta_*$. Its value $4$ at $\gamma_0$
depends upon that convention. The global assertion obtained from
it is the nonvanishing of the marked ray class.

\begin{theorem}\label{thm:marked}
The class of $\mathfrak p_0$ in the incidence quotient $\mathcal T$ is nonzero. Consequently $\delta_{[7]}\ne0$, $u(\Frob_7)\ne0$, and $\operatorname{Sel}_{\mathsf U}=0$ for the block $\mathsf B_{[7]}$.
\end{theorem}
\begin{proof}
Let $\mathsf W_0\subseteq\mathcal U_5$ be the span of the images of the units $\vartheta_i$ and of the elements $\gamma_{p,\bar s_1}\gamma_{p,\bar s_2}\gamma_{p,\bar s_3}^{-2}$ of (M4). By Lemma~\ref{lem:splitincidence} and (M2), these are elements of the types (a) and (b) of Corollary~\ref{cor:criterion}, so $\mathsf W_0\subseteq\mathsf{Rel}$. By Proposition~\ref{prop:unitbasis} the map $\mathsf c$ induces an isomorphism $\mathcal U_5\to\F^{25}$, and by (M4) the image of $\mathsf W_0$ has dimension $23$, that is, codimension $2$, and does not contain $\mathsf c(\gamma_0)$. By (M3) and Proposition~\ref{prop:above7}, $\gamma_0$ generates $\mathfrak p_0$. Corollary~\ref{cor:criterion} gives $[\mathfrak p_0]\ne0$ in $\mathcal T$ and $\delta_{[7]}\ne0$; the remaining assertions follow from Theorem~\ref{thm:reciprocity} and Proposition~\ref{prop:grouped}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
Parts (i) and (ii) are Theorem~\ref{thm:incidence} and Proposition~\ref{prop:detection}; part (iii) is Theorem~\ref{thm:marked} for the computed generator. To pass to all choices, write $[a']=s[a]$, $[r']=t[r]$ with $s,t\in\F^\times$. Uniqueness of the cocycles trivial on the fixed $G_7$ gives $a'=sa$ and $r'=tr$. Then $\dd(u'-st u)=0$ and $u'-st u$ is a multiple of $\psi_{25}$, so $u'(\Frob_7)=st\,u(\Frob_7)$. Multiplication $x\mapsto sx$ identifies the two affine actions, sends the origin to the origin and preserves midpoints. The absolute stabilizer of the origin and its marked decomposition group are therefore unchanged. This proves the nonvanishing assertion for the generators in the statement.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
Let $[a]$ be the nonzero class represented by the unit of
Theorem~\ref{thm:class}. Its affine torsor defines the field $K$ in
the calculation above. By Proposition~\ref{prop:detection}, restriction
to local units embeds $\mathcal T^\vee$ as a two-dimensional space.
The $23$ independent relations in the table annihilate its image.
Their annihilator also has dimension $25-23=2$, so the image is
that entire annihilator. In particular $z\mapsto\mathsf c(z)\theta_*$
is the restriction of a global character $\psi\in\mathcal T^\vee$.
The principal idèle formula \eqref{eq:principal} gives
$\psi([\mathfrak p_0])=-4\ne0$ in the stated Artin convention.

By Proposition~\ref{prop:affcoh}, $\psi$ is a linear
combination of the conductor-$25$ character and the character
of $(u,r)$ with $\dd u=\langle a\smile r\rangle$.
The first evaluates to zero on $\mathfrak p_0$ and the second
to $u(\Frob_7)$ by Theorem~\ref{thm:incidence}. Hence
$u(\Frob_7)\ne0$. Theorem~\ref{thm:reciprocity} gives
$\lambda_r(\delta_{[7]}([a]))=\varkappa_7 u(\Frob_7)\ne0$.
Here $\varkappa_7\ne0$ and $\lambda_r$ is an isomorphism;
the source $\operatorname{Sel}_Q$ of $\delta_{[7]}$ is a line.
It follows that $\ker\delta_{[7]}=0$. By
Proposition~\ref{prop:grouped}, projection identifies $\operatorname{Sel}_{\mathsf U}$ isomorphically with this kernel.

If $V$ were irreducible, Theorem~\ref{thm:extraction} would give
a stable lattice whose reduction realizes a nonsplit exact sequence
$0\to\mathsf B_{[7]}\to\overline\Lambda_V\to R\to0$.
Its extension class satisfies the local conditions at $5$ and $7$,
so would be a nonzero element of the zero group just computed.
This contradiction proves reducibility over $\Q_5$.
Theorem~\ref{thm:Dummigan}(iii), with the weight and twist
identifications in Section~\ref{subsec:threefold}, gives the
stated semisimplification for every prime $\ell$.
\end{proof}

\subsection{Consistency checks}\label{subsec:checks}
There is a second way to check the decisive ranks. Use the fourteen unit rows in order, then the nine rows $\mathsf c(\gamma_{p,x})+\mathsf c(\gamma_{p,y})-2\mathsf c(\gamma_{p,z})$ in the following order, and finally $\mathsf c(\gamma_0)$. Each listed $z$ is $\operatorname{Mid}(x,y)$ modulo $p$.
\[
\begin{array}{rrrr|rrrr|rrrr}
p&x&y&z &p&x&y&z &p&x&y&z\\ \hline
811&25&418&629 &103&39&40&92 &1229&92&475&1052\\
811&25&497&597 &103&39&42&40 &1229&92&681&475\\
811&25&597&418 &103&39&92&102 &673&98&225&243
\end{array}
\]
Read down each block of four columns and take the blocks from left to right. Of the $25$ unit-coordinate positions in the increasing order of Proposition~\ref{prop:unitbasis}, delete position $12$ (one-based). The resulting $24$-by-$24$ matrix has determinant $1$ in $\F$. Taking entries in $\{0,1,2,3,4\}$ gives the integer determinant $-13\,725\,203\,658\,265\,189\equiv1\pmod5$. The first $23$ rows are in the relation space, and Corollary~\ref{cor:criterion} bounds its dimension above by $23$. The unit determinant therefore certifies that they span this space and that the last row lies outside it. This check uses the same principal witnesses with a different selection of incidence relations.

The distinction between the digit functional and the normalization of
the central cochain is made in Section~\ref{subsec:certificate}.

\emph{Further primes.} By Theorem~\ref{thm:incidence} and Proposition~\ref{prop:detection}, the space $\mathsf{Rel}$ has codimension exactly $2$, so no further relation can enlarge $\mathsf c(\mathsf W_0)$. Indeed, adjoining the incidence vectors of the primes $811$, $1193$, $1229$ and $1291$, each of which also has five roots of $\mathsf m_K$, leaves the dimension equal to $23$, and equal to $24$ with $\mathsf c(\gamma_0)$. For each of the seven primes the five roots are closed under $\operatorname{Mid}$, and the abstract incidence relations on each such line have rank $5-2=3$ before mapping to the local units, since its affine functions form a plane by the proof of Lemma~\ref{lem:jensen}. The local images can add at most three to a previously accumulated rank; equality must be verified for the selected primes. Starting instead from the units and the three primes $1193$, $1229$, $1291$ gives the same dimensions $23$ and $24$.

\emph{The quadratic primes above $7$.} Generators $\gamma_1,\gamma_2$ of the primes $\mathfrak p_1,\mathfrak p_2$ of Proposition~\ref{prop:above7}, of norm $\pm49$, satisfy $\mathsf c(\gamma_i)-2\,\mathsf c(\gamma_0)\in\mathsf c(\mathsf W_0)$, while $\mathsf c(\gamma_i)\notin\mathsf c(\mathsf W_0)$, in agreement with Remark~\ref{rem:quadratic}.

\emph{The units.} At fourteen primes of degree one of $K$, with residue characteristics between $11$ and $281$ congruent to $1$ modulo $5$, the matrix of the fifth-power residue symbols of $\vartheta_1,\dots,\vartheta_{14}$ is invertible modulo $5$. As $\mu_5\not\subset K$ and the unit rank is $14$, the $\vartheta_i$ generate $\mathcal O_K^\times\otimes\F$. Thus the space spanned by the units in $\mathcal U_5$ is known exactly, although this is not needed.

\section{Frobenius traces and the Hasse--Witt scalars: proofs of Theorems~\ref{thm:B} and~\ref{thm:D}}\label{sec:traces}

From here on, $p$ denotes a prime with $p>5$ and $p\ne7$. The trace of Frobenius on $V_\ell$ is expressed through a point count on the torus, and that count is compared with Yu Fu's first Hasse--Witt scalar by an elementary character sum. Together with Theorem~\ref{thm:A} and the factorization of the second Hasse--Witt invariant proved in Appendix~\ref{app:native}, this gives Theorem~\ref{thm:B}.

\subsection{Yu Fu's Hasse--Witt invariants}\label{subsec:fuinvariants}
For $n\ge2$, set $\Phi_{[n]}=(\sum_{i=1}^{n}x_i)(\sum_{i=1}^{n}x_i^{-1})$ on $\mathbb G_m^n/\mathbb G_m$, with the diagonal scaling action. Let $\Phi=\Phi_{[5]}$, a Laurent polynomial on the torus $\mathbb T$ of Section~\ref{subsec:threefold} (its monomials have degree zero), and let $t_*=-1/7$. For a Laurent polynomial $\Psi$ write $\operatorname{CT}(\Psi)$ for its constant term. Put
\[
 c_k=\operatorname{CT}(\Phi^k)=\sum_{n_0+\dots+n_4=k}\binom{k}{n_0,\dots,n_4}^{2},\qquad F_p(t)=\sum_{k=0}^{p-1}c_kt^k .
\]
The \emph{first Hasse--Witt scalar} of \cite[Section~1.2]{Fu} is
\[
 h_p=\operatorname{CT}\bigl((1-t_*\Phi)^{p-1}\bigr)\bmod p=F_p(t_*)\bmod p,
\]
the two expressions being equal because $\binom{p-1}{k}\equiv(-1)^k\pmod p$. The \emph{second Hasse--Witt invariant} $h_p^{(2)}\in\F_p$ of \cite[Section~10.5]{Fu} is the reduction modulo $p$ of $p^{-1}\det\mathrm{HW}^{(2)}(t_*)$, where $\mathrm{HW}^{(2)}$ is the level-two Hasse--Witt matrix of the Dwork crystal of $1-t\Phi$ in the sense of Beukers and Vlasenko \cite{BV3}, in the basis $(1/(1-t\Phi),\theta(1/(1-t\Phi)))$, $\theta=t\,\dd/\dd t$, for the Frobenius lift $t\mapsto t^p$. Its definition by finite sums is recalled in Appendix~\ref{app:native}.

\begin{conjecture}[Yu Fu {\cite[Conjecture~10.3]{Fu}}]\label{conj:Fu}
For every prime $p>5$, $p\ne7$, one has $h_p^{(2)}=A_pB_p$ in $\F_p$.
\end{conjecture}

\subsection{The trace of Frobenius}\label{subsec:trace}
For a prime $\ell\ne p$ let $a_p(V)$ and $e_p(V)$ be the coefficients in
\[
 \det\bigl(1-T\,\Fr_p\mid V_\ell\bigr)=1-a_p(V)\,T+e_p(V)\,T^2-\cdots .
\]
The trace formula below will give the asserted independence of the trace from $\ell$. We first record the character sum, valid also for the three-variable calculation in Appendix~\ref{app:native}.

\begin{lemma}\label{lem:torussum}
Let $n\ge3$ be odd, let $p$ be an odd prime, $c\in\F_p^\times$, and let $\nu_n(c)$ be the number of points $x$ of the torus $\mathbb G_m^n/\mathbb G_m$ over $\F_p$ with $\Phi_{[n]}(x)=c$. Then
\[
 \operatorname{CT}\bigl((1-\Phi_{[n]}/c)^{p-1}\bigr)\equiv1-n(n-1)-\nu_n(c)\pmod p .
\]
\end{lemma}
\begin{proof}
The torus has $(p-1)^{n-1}\equiv1$ points over $\F_p$, because $n-1$ is even. By Fermat's little theorem the sum of $(1-\Phi_{[n]}(x)/c)^{p-1}$ over these points is $\equiv1-\nu_n(c)$. Expand the power into monomials $x^{\mathbf m}$, $\mathbf m\in\Z^n$ with coordinate sum $0$; the sum of $x^{\mathbf m}$ over the points is $\equiv1$ if all coordinates of $\mathbf m$ are divisible by $p-1$ and $0$ otherwise. The monomials of $\Phi_{[n]}$ are the constant $n$ and the $x_ix_j^{-1}$ with $i\ne j$, so in $\Phi_{[n]}^k$, $k\le p-1$, the positive coordinates of $\mathbf m$ sum to at most $p-1$. Hence the exponents that contribute are $\mathbf m=0$ and the $n(n-1)$ vectors with one coordinate $p-1$ and one coordinate $-(p-1)$; each of the latter occurs only in $\Phi_{[n]}^{p-1}$, from the single product $(x_ix_j^{-1})^{p-1}$, with coefficient $c^{-(p-1)}=1$. So the sum is $\equiv\operatorname{CT}\bigl((1-\Phi_{[n]}/c)^{p-1}\bigr)+n(n-1)$.
\end{proof}

\begin{proposition}\label{prop:trace}
The threefold $Y$ has good reduction at $p$, the representation $V_\ell$ is unramified at $p$, and
\[
 a_p(V)=p^3-5p^2+5p-19-\nu_5(-7)-4pB_p .
\]
\end{proposition}
\begin{proof}
The fibre \eqref{eq:HV} has good reduction at $p$ because $-7\not\equiv0,1,9,25\pmod p$ for $p\notin\{2,7\}$ \cite[Lemma~6.2]{HV}, \cite[Lemma~5.1]{Dummigan}. The complement of the torus in $Y$ has $50p^2+40p+20$ points over $\F_p$ \cite[Lemma~4.1]{Dummigan}, so $\#Y(\F_p)=\nu_5(-7)+50p^2+40p+20$. The geometric Frobenius acts on $H^2_{\mathrm{\acute et}}(Y_{\overline{\Q}},\Q_\ell)$, of dimension $45$, as multiplication by $p$ \cite[Lemma~4.2]{Dummigan}, hence on $H^4$ as multiplication by $p^2$ by Poincar\'e duality, and $H^1=H^5=0$. The Lefschetz trace formula gives
\[
 \operatorname{tr}\bigl(\Fr_p\mid H^3_{\mathrm{\acute et}}(Y_{\overline{\Q}},\Q_\ell)\bigr)=1+45p+45p^2+p^3-\#Y(\F_p)=p^3-5p^2+5p-19-\nu_5(-7).
\]
To pass to $X$, use the quotient of the span of the elliptic Gysin images by the radical of its intersection pairing. It has dimension eight by \cite[Proposition~4.4]{Dummigan} and is four copies of $H^1(E_{1,1,1,-7,\overline{\Q}},\Q_\ell)(-1)$ by the proof of Proposition~4.5 there; $E_{1,1,1,-7}$ denotes the elliptic curve in that proposition attached to $f_2$. The proof of Proposition~4.6 shows that a five-cycle invariant in this span belongs to the radical. Taking invariants of a finite group on a vector space over $\Q_\ell$ is exact by averaging, including when $\ell=5$. Thus the eight-dimensional quotient has no $G_{10}$-invariants. The complement of the invariant projector on $H^3(Y_{\overline{\Q}},\Q_\ell)$ has dimension eight, so its composition factors are precisely those of this quotient. Additivity of traces gives the subtraction of $4pB_p$. This argument uses the Galois representations constructed in the proofs of the two propositions; the finite list of primes used there to identify particular Euler polynomials imposes no restriction on the complement.
\end{proof}

\begin{proposition}[Theorem~\ref{thm:D}(i)]\label{prop:firstscalar}
For every prime $p>5$, $p\ne7$, one has $a_p(V)\equiv h_p\pmod p$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:torussum}, applied with $n=5$ and $c=-7$, gives $h_p=\operatorname{CT}((1+\Phi/7)^{p-1})\equiv1-20-\nu_5(-7)\pmod p$. Proposition~\ref{prop:trace} gives $a_p(V)\equiv-19-\nu_5(-7)\equiv h_p$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}\label{subsec:proofB}
Apply Theorem~\ref{thm:A} and fix $\ell\ne p$. Then the semisimplification of $V_\ell$ is $\rho_{f_4,\ell}\oplus\rho_{f_2,\ell}(-1)$, and both sides are unramified at $p$. The characteristic polynomial of $\Fr_p$ does not change under semisimplification. On $\rho_{f_4,\ell}$ it is $1-A_pT+p^3T^2$; on $\rho_{f_2,\ell}$ it is $1-B_pT+pT^2$, and the twist by $(-1)$ multiplies both eigenvalues of $\Fr_p$ by $p$. Therefore
\[
 \det\bigl(1-T\Fr_p\mid V_\ell\bigr)=\bigl(1-A_pT+p^3T^2\bigr)\bigl(1-pB_pT+p^3T^2\bigr),
\]
which is part (i), and comparing the coefficients of $T$ and $T^2$ gives $a_p(V)=A_p+pB_p$ and $e_p(V)=2p^3+pA_pB_p$. Part (ii) follows from Proposition~\ref{prop:firstscalar}: $h_p\equiv a_p(V)\equiv A_p\pmod p$. For part (iii), which is Conjecture~\ref{conj:Fu}, Theorem~\ref{thm:D}(ii), proved in Appendix~\ref{app:native}, gives $h_p^{(2)}=h_pB_p$ in $\F_p$, and $h_p=A_p$ in $\F_p$ by (ii). No division by $A_p$, $B_p$ or $h_p$ has been made. \qed

\paragraph{Deduction from the splitting of Xiao and Wu.}
Fix $p>5$, $p\ne7$. By the identification of models in Section~\ref{subsec:threefold}, equation~(2.1) of \cite[Theorem~2.1.1]{XiaoWu} supplies the entire hypothesis on modularity in \cite[Proposition~10.2]{Fu}. That proposition gives $h_p=A_p$ in $\F_p$ for this $p$. The calculation in Appendix~\ref{app:native}, specifically Theorem~\ref{thm:D}(ii), gives $h_p^{(2)}=h_p B_p$ in the same field. Substitution gives $h_p^{(2)}=A_pB_p$. When $h_p=0$, the first equality forces $A_p\equiv0$ even if $B_p$ is a unit. When $B_p\equiv0$, the second equality itself gives $h_p^{(2)}=0$. This proves Yu Fu's congruence throughout the stated range independently of the marked-ideal calculation.

Independently of the global decomposition, Theorem~\ref{thm:D}(ii) gives Conjecture~\ref{conj:Fu} at every prime in the stated range for which $B_p\equiv0\pmod p$. At the remaining primes it reduces the conjecture to the congruence $h_p\equiv A_p\pmod p$. This reduction allows $h_p=0$.
\medskip
Table~\ref{tab:traces} gives the direct point counts and the resulting
traces for the first seven primes in the stated range and for $53$, the
first prime in that range at which $h_p=0$. Counting the points of $E$
gives $B_p$. Subtracting $pB_p$ from $a_p(V)$ gives the integer in the
$A_p$ column by Theorem~\ref{thm:A}. The final two columns give the two
Hasse--Witt invariants. For $p=11,13,17,19,29,31$ the pairs $(B_p,A_p)$
also agree with Dummigan's table \cite[Section~4]{Dummigan}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}r rrrr rr@{}}
\toprule
& \multicolumn{4}{c}{Point counts and traces in $\Z$}
& \multicolumn{2}{c}{Invariants in $\F_p$}\\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
$p$ & $\nu_5(-7)$ & $a_p(V)$ & $A_p$ & $B_p$ & $h_p$ & $h_p^{(2)}$\\
\midrule
$11$ & $790$      & $-28$  & $-28$  & $0$  & $5$  & $0$\\
$13$ & $1\,640$   & $-34$  & $18$   & $-4$ & $5$  & $6$\\
$17$ & $2\,950$   & $176$  & $74$   & $6$  & $6$  & $2$\\
$19$ & $4\,860$   & $118$  & $80$   & $2$  & $4$  & $8$\\
$23$ & $9\,730$   & $-112$ & $-112$ & $0$  & $3$  & $0$\\
$29$ & $20\,990$  & $16$   & $190$  & $-6$ & $16$ & $20$\\
$31$ & $25\,670$  & $-52$  & $72$   & $-4$ & $10$ & $22$\\
\addlinespace
$53$ & $133\,170$ & $636$  & $318$  & $6$  & $0$  & $0$\\
\bottomrule
\end{tabular}
\caption{Frobenius traces and the two Hasse--Witt invariants at $t_*=-1/7$.
The last two columns use representatives in $[0,p)$.}\label{tab:traces}
\end{table}

\section{Computational certificates}\label{sec:certificates}

Appendix~\ref{app:printed} gives the integer vectors and the exact operations
that produce the marked row. Table~\ref{tab:certified} identifies the checks
performed in other field coordinates. Its file paths refer to the separate
reproducibility package available from the author.

\subsection{Exact arithmetic}\label{subsec:whatcertified}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.19\linewidth}p{.76\linewidth}@{}}
\toprule
Assertion & Verification and location relative to \texttt{anc/} \\ \midrule
Proposition~\ref{prop:Lvalues} & \texttt{selmer/}: the integral Manin relations, twisted cycles, primitive generators and a second verification using Farey paths. \\
(K1), (K2) & \texttt{kummer/}: computation in the five-division algebra, irreducibility modulo $3$, the signature and discriminant of the degree-$24$ field, and the change from the recorded basis to a maximal-order basis. \\
(U1)--(U4) & \texttt{kummer/}: characteristic polynomial of the unit, scalar and odd-normalization identities, twisted secant relation, two presentations of the fifth root and a non-fifth-power residue modulo $1301$. \\
(F1) & \texttt{dg/field25.py}: reconstruction in two split residue characteristics. \texttt{review/check\_field25\_by\_roots.py} also checks the phases of $480$ ordered independent pairs and the midpoint on $625$ ordered pairs. \\
Proposition~\ref{prop:above7}, (O1) & \texttt{dg/}: the marked simple root, Fourier order, trace forms, multiplications and integral-basis enlargements. \\
(M1)--(M4) & \texttt{dg/actual\_principal.txt}: global elements in the specified basis. The scripts in \texttt{dg/} and \texttt{review/} verify their norms, prime labels, local-unit coordinates and ranks. An explicit unit minor is in \texttt{global/midpoint\_minor.json}. \\
\bottomrule
\end{tabular}
\caption{Inputs to the arithmetic statements and their verification.}\label{tab:certified}
\end{table}

For example, (K2) can be verified with a fresh call to \texttt{nfinit} on the recorded reduced polynomial. Writing the proposed basis in the resulting integral basis gives an integer matrix of determinant $1$. The separate local-radical calculation checks maximality at $2$, $5$ and $7$. For (U1), the characteristic polynomial of multiplication by $\alpha$ has integral coefficients and constant term $1$. At the simple root $156$ of the reduced field polynomial modulo $1301$, one obtains $\alpha=1214$ and $1214^{260}=1019$ in $\mathbb F_{1301}$. This gives (U4). For (U3), the geometric relation is computed as a norm in the cubic algebra of the secant; the reduced degree-$80$ generator is checked against the original generator by substitution into its defining polynomial before taking the fifth power. The independent check over all $80$ embeddings at $15461$ uses a common denominator and precision $15461^{817}$ to certify the twisted product. The characteristic-zero check in the original secant presentation additionally verifies that conjugation by the sign involution takes the chosen root to its inverse.

For the marked prime computation, the integer norms of the principal witnesses are determinants in the given integral basis. The ideal labels are checked by reduction at the specified roots. Reduction in the local power basis yields the unit coordinates modulo fifth powers; multiplication of these residues uses the full integral multiplication table modulo $25$. Row reduction over $\mathbb F_5$ gives ranks $23$ and $24$ before and after the marked row is added. The different local-coordinate algorithm in \texttt{review/check\_marked\_artin.py} recomputes these data from the principal generators. The minor check uses already certified local coordinates. The passage from these finite facts to the dimension and marked class of the incidence quotient is the mathematical argument of Sections~\ref{sec:torsor} and~\ref{sec:marked}.

\subsection{Finite consistency checks}\label{subsec:tests}
The three short programs at the top of \texttt{anc/} check the indicated factorization types and midpoint residues, the stated curve and isogeny formulae, and the examples in Table~\ref{tab:traces} and Remark~\ref{rem:nativechecks}. The second Hasse--Witt identities are tested for the $42$ primes between $11$ and $199$; the divided determinant computed directly from Yu Fu's formula is also tested at $11$ and $13$. A separate implementation, \path{anc/native/check_grouping.py}, groups the five multinomial indices into blocks of two and three. At all fifteen primes from $11$ to $67$ it computes the four entries from the same formula modulo $p^2$, verifies divisibility of their determinant by $p$, and compares the quotient with Fourier coefficients obtained from the normalized eta and Eisenstein expansions. The uniform argument is in Appendix~\ref{app:native}. These finite-field tests require no ordinary-prime hypothesis.

\subsection{Inputs from the literature}\label{subsec:cited}
The independent modular splitting and the dictionary for the proper models are \cite[Theorem~2.1.1 and Appendix~D]{XiaoWu}. The geometric, residual and modularity inputs used for the Selmer proof are identified in Theorem~\ref{thm:Dummigan} and its application. In particular, the bounded continuation reported in~\cite[Section~3]{Dummigan} and the Hecke-kernel calculation used in~\cite[Proposition~5.3]{Dummigan} are invoked at the strength of the cited results. The arithmetic checks described here do not reproduce those two source computations. The signed Selmer input is distinguished from the finite Manin calculation in Section~\ref{subsec:SV}. For the Hasse--Witt determinant, the two numerator rows in the normalization of~\cite[Proposition~B.1]{Fu} are derived in Appendix~\ref{app:native}.

\section{Concluding remarks and open questions}\label{sec:conclusion}

The proof of Theorem~\ref{thm:A} is specific to the prime $\ell=5$ and to the fibre $-1/7$ in several places, and it leaves a number of natural questions open. We record them together with the points at which the argument would have to change.

\subsection{What the method uses}\label{subsec:whatuses}
Three features of the situation make the argument work. First, the residual representation at $5$ has three distinct constituents, one of which is the absolutely irreducible module $R$ with full image; this is what allows a lattice with cosocle $R$ (Lemma~\ref{lem:cosocle}) and the vanishing of the cohomology of the finite image (Lemmas~\ref{lem:rho} and~\ref{lem:Jcoh}). Second, the degeneration at $7$ has exactly two components, which gives square-zero inertia (Corollary~\ref{cor:squarezero}) and the splitting of Proposition~\ref{prop:sqz}; at the prime $2$ no information on the threefold is needed, because the local cohomology of $R$ vanishes and every class of $H^1(\Q_2,Q)$ is unramified. Third, the two Selmer groups $\operatorname{Sel}_5(E^{(5)}/\Q)$ and $\operatorname{Sel}_Q$ are as small as the Euler characteristic allows, which reduces the question to one scalar.

The third feature alone is not sufficient. Dummigan observes in \cite[Remark~8.4]{Dummigan} that an argument deriving a nonzero class in the Selmer group of $R$ from irreducibility alone would apply equally at the parameter $1/2$ of the same family, where the same elliptic curve occurs. At that parameter the four-dimensional representation is now known to be absolutely irreducible over $\overline{\Q}_{31}$ by \cite[Theorem~2.2.1(iii)]{XiaoWu}. This observation motivates the use of fibre-specific local information. This is consistent with the present argument: the class extracted in Theorem~\ref{thm:extraction} lies in the grouped Selmer group $\operatorname{Sel}_{\mathsf U}$, its construction uses the local structure at the bad primes, and the vanishing of $\operatorname{Sel}_{\mathsf U}$ is the arithmetic statement $u(\Frob_7)\ne0$, which has no reason to hold in general.

\subsection{Open questions}\label{subsec:open}
The following questions are suggested by the results.
\begin{enumerate}
\item \emph{The two other attractors.} For the parameters $33\pm8\sqrt{17}$, \cite[Conjecture~1.2]{Dummigan} predicts the forms \texttt{34.4.b.a} and \texttt{34.2.b.a} over $\Q(\sqrt{17})$. Xiao and Wu establish the rational Betti Hodge splittings at these two complex fibres in \cite[Section~6.3]{XiaoWu}. Identifying the Galois constituents with the specified newforms over $\Q(\sqrt{17})$ is a further assertion. The prime $5$ does not split in $\Q(\sqrt{17})$, which obstructs the modularity step \cite[Remark~8.2]{Dummigan}; it is not known whether an analogue of Theorem~\ref{thm:C} holds for a suitable auxiliary prime.
\item \emph{Integral structure.} Theorem~\ref{thm:A} concerns semisimplifications. The polarization argument in Section~\ref{subsec:results} splits $V_\ell$ over $\Q_\ell$. Whether the integral cohomology splits accordingly, and at which primes $\ell$ it does not, is not addressed here.
\item \emph{A correspondence.} Theorem~\ref{thm:A} is a statement about Galois representations. A cycle on $E\times X$ inducing the factor $\rho_{f_2,\ell}(-1)$ is predicted by the Tate conjecture \cite[Conjecture~10.1]{Fu}. Xiao and Wu already establish the rational Hodge splitting \cite[Theorem~2.1.1]{XiaoWu}. The additional problem is to construct an algebraic cycle inducing the stated modular factor.
\item \emph{The value of the obstruction.} Theorem~\ref{thm:C} shows that $u(\Frob_7)\ne0$. This scalar depends on the choice of generators of two lines; we do not know a normalization that makes it canonical, nor an interpretation of it as a special value.
\item \emph{A conceptual proof of nonvanishing.} The nonvanishing of the marked class is proved by an explicit computation in a field of degree $25$. A proof that explains it, for instance through the congruence modulo $5$ between $f_4$ and an Eisenstein series, would be of interest, as would a criterion applying to other fibres.
\item \emph{Density of ordinary primes.} By Theorem~\ref{thm:B}, a prime $p>5$, $p\ne7$ is two-Dwork-ordinary at $-1/7$ in the sense of \cite{Fu} if and only if $A_pB_p\not\equiv0\pmod p$. The density of this set is the subject of \cite[Conjecture~10.4]{Fu}, which contains the open problem of the ordinary primes of $f_4$.
\end{enumerate}

\appendix

\section{The second Hasse--Witt invariant}\label{app:native}

The aim is Theorem~\ref{thm:D}(ii): $h_p^{(2)}=h_pB_p$ in $\F_p$ for every prime $p>5$, $p\ne7$. The calculation uses finite sums and the identification of the elliptic curve with the form $f_2$. It is independent of the reducibility argument. It has three steps: the invariant $h_p^{(2)}$ is a truncated Wronskian of the period $F_p$ and of a harmonic companion $\dot F_p$ (Section~\ref{subsec:wronskian}); at $t_*=-1/7$ both functions are eigenfunctions of a partial Euler operator, because $t_*$ is a fixed point of a reciprocity of the Domb numbers (Section~\ref{subsec:reciprocal}); and a boundary term in the symmetry of the companion is the Hasse invariant of an elliptic curve of conductor $14$ (Sections~\ref{subsec:anomaly} and~\ref{subsec:elliptictarget}). Throughout, $p$ is a prime with $p>5$, $p\ne7$, congruences are in $\Z_{(p)}$ or its polynomial rings, $\theta=t\,\dd/\dd t$. Define $H_0=0$ and $H_j=\sum_{i=1}^j1/i\in\Q$ for $j\ge1$. The harmonic numbers with $j<p$ lie in $\Z_{(p)}$ and may be reduced individually.

\subsection{The finite Wronskian}\label{subsec:wronskian}
For $\mathbf n=(n_0,\dots,n_{4})\in\Z_{\ge0}^5$ write $|\mathbf n|=\sum n_i$ and $\binom{|\mathbf n|}{\mathbf n}$ for the multinomial coefficient. For $n\ge2$, using $\Phi_{[n]}$ from Section~\ref{subsec:fuinvariants}, put
\[
 c^{[n]}_k=\operatorname{CT}\bigl(\Phi_{[n]}^k\bigr)=\sum_{\mathbf n\in\Z_{\ge0}^n,\ |\mathbf n|=k}\binom{k}{\mathbf n}^2,\qquad F^{[n]}_p(t)=\sum_{k=0}^{p-1}c^{[n]}_kt^k ,
\]
so that $c_k=c^{[5]}_k$ and $F_p=F^{[5]}_p$ in the notation of Section~\ref{subsec:fuinvariants}; the numbers $c^{[4]}_k$ are the Domb numbers. For $0\le j<p$ put
\[
 \dot c_j=\sum_{|\mathbf n|=j}\binom{j}{\mathbf n}^2\bigl(H_j-H_{n_0}\bigr),\qquad
 \dot F_p(t)=\sum_{j=0}^{p-1}\dot c_jt^j,\qquad F^{\mathrm H}_p(t)=\sum_{j=0}^{p-1}H_jc_jt^j ,
\]
the first sum being over $\mathbf n\in\Z_{\ge0}^5$. The dot recalls that $H_j-H_{n_0}$ is the derivative of a deformed multinomial coefficient with respect to a deformation parameter (see the proof of Lemma~\ref{lem:kernels}); it does not denote a derivative with respect to $t$.

We recall the finite formula of \cite[Appendix~B]{Fu}. For $k\ge p$ let
\[
 d_{k,p}=\sum_{r_0+\dots+r_4=k-p}\frac{k!^2}{r_0!\,(r_0+p)!\,r_1!\,(r_1+p)!\,(r_2!\,r_3!\,r_4!)^2},
\]
where the five $r_i$ are nonnegative integers. This is the coefficient of $(x_1/x_0)^p$ in $\Phi^k$, the five variables being numbered from $0$ to $4$. For $m\ge0$ put $\mathfrak A_m(t)=\sum_{k=0}^m\binom mk(-t)^kc_k$ and $\mathfrak B_m(t)=\sum_{k=p}^m\binom mk(-t)^kd_{k,p}$. For $t\in\Z_p^\times$ put
\[
 \mathsf w_{11}=2\mathfrak A_{p-1}+\frac{\mathfrak B_{2p-1}}{t^p},\qquad\mathsf w_{12}=2(1-5t^p)\mathfrak A_{p-1}-\mathfrak A_{2p-1}-(1-5t^p)\mathsf w_{11},
\]
\[
 \mathsf w_{21}=2\mathfrak A_{p-2}+\frac{\mathfrak B_{2p-2}}{t^p},\qquad\mathsf w_{22}=2(1-5t^p)\mathfrak A_{p-2}-\mathfrak A_{2p-2}-(1-5t^p)\mathsf w_{21},
\]
all evaluated at $t$. \paragraph{Derivation of the two rows.}
Let $\Lambda_0=\{(n_i)_{i=0}^4\in\Z^5:\sum_i n_i=0\}$
and for $v\in\Lambda_0$ put $|v|_+=\sum_{v_i>0}v_i$.
Write $x^v=\prod_i x_i^{v_i}$, $f_t=1-t\Phi$,
$u_0=t^p$ and $v_0=e_1-e_0$, where $e_i$ is the $i$th
coordinate vector. On a Laurent polynomial
$H=\sum_{v\in\Lambda_0}h_vx^v$ put
$\mathcal C_p H=\sum_v h_{pv}x^v$. For a rational fraction
with denominator $f_{u_0}(x^p)^2$ this takes its numerator to
$\mathcal C_p H$ and its denominator to $f_{u_0}(x)^2$.
This rule follows term by term from
$\mathcal C_p(H(x)J(x^p))=(\mathcal C_pH)(x)J(x)$; it is the
finite level-two coefficient rule in \cite[Proposition~B.1]{Fu}.
For $i=1,2$ the two Laurent numerators to which it applies are
\[
 L_i=2f_t^{p-i}f_{u_0}(x^p)-f_t^{2p-i}.
\]
In fact $f_t^p-f_{u_0}(x^p)\equiv0\pmod p$, while
\[
 f_t^i L_i=f_{u_0}(x^p)^2-
                 \bigl(f_t^p-f_{u_0}(x^p)\bigr)^2 .
\]
In the localization in which the denominators are inverted this
is precisely $f_t^{-i}\equiv L_i/f_{u_0}(x^p)^2\pmod{p^2}$.

Every exponent of $f_t^m$ has positive mass at most $m$.
Therefore $\mathcal C_p L_i$ has positive mass at most
$\lfloor(2p-i)/p\rfloor=1$. The only possibilities are $0$
and the twenty roots $e_j-e_k$ with $j\ne k$. Their coefficients
are equal by permutation of coordinates. Denote the coefficient
at zero by $s_i$ and that at any root by $v_i$. In
$f_t^{p-i}f_{u_0}(x^p)$ the term indexed by an exponent $w$ of
$f_{u_0}$ contributes at $pv$ only if $|p(v-w)|_+\le p-i$.
If $v\ne w$ the left side is at least $p$. Hence the constant and
root coefficients come only from $w=0$ and $w=v$, respectively:
\[
 s_i=2(1-5u_0)\mathfrak A_{p-i}-\mathfrak A_{2p-i},\qquad
 v_i=-2u_0\mathfrak A_{p-i}-\mathfrak B_{2p-i}.
\]
In particular $\mathcal C_p L_i=a_i f_{u_0}+b_i$ with
$a_i=-v_i/u_0$ and $b_i=s_i-(1-5u_0)a_i$. Dividing by
$f_{u_0}^2$ reads off the two entries of row $i$ in the order
$(1/f_{u_0},1/f_{u_0}^2)$. This gives exactly
$(a_i,b_i)=(\mathsf w_{i1},\mathsf w_{i2})$ above.
The inversion of $t^p$ is valid at every $t\in\Z_p^\times$,
including at a zero of either Hasse--Witt scalar.

Thus, in the notation of \cite[Proposition~B.1]{Fu}, the level-two Hasse--Witt matrix for the Frobenius lift $t\mapsto t^p$, in the basis $(1/(1-t\Phi),1/(1-t\Phi)^2)$, is $(\mathsf w_{ij})$ modulo $p^2$. Since $(1-t\Phi)^{-2}=(1-t\Phi)^{-1}+\theta\bigl((1-t\Phi)^{-1}\bigr)$, the column of basis elements $(f_t^{-1},\theta f_t^{-1})^t$ equals $S(f_t^{-1},f_t^{-2})^t$ with $S=\bigl(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\bigr)$. The same constant matrix changes the target basis at $u_0$. In the row convention the matrix becomes $S(\mathsf w_{ij})S^{-1}$, with the same determinant. Thus, by definition,
\begin{equation}\label{eq:h2def}
 h_p^{(2)}=p^{-1}\bigl(\mathsf w_{11}\mathsf w_{22}-\mathsf w_{21}\mathsf w_{12}\bigr)\bmod p\qquad\text{at }t=t_* .
\end{equation}

\begin{lemma}\label{lem:zerocarry}
For $0\le j<p$, $c_{p+j}\equiv5c_j+10p\,\dot c_j$ and $d_{p+j,p}\equiv c_j+2p\,\dot c_j$ modulo $p^2$.
\end{lemma}
\begin{proof}
In a multinomial coefficient of total degree $p+j<2p$ at most one part is $\ge p$. If no part is, the coefficient is divisible by $p$ and its square by $p^2$. Otherwise the large part is $p+m_r$ for a unique index $r$, with $\mathbf m\in\Z_{\ge0}^5$, $|\mathbf m|=j$, and
\[
 \binom{p+j}{\dots,p+m_r,\dots}\Big/\binom j{\mathbf m}=\prod_{i=m_r+1}^{j}\Bigl(1+\frac pi\Bigr)\equiv1+p(H_j-H_{m_r})\pmod{p^2}.
\]
Squaring and summing over $r$ and $\mathbf m$, with the symmetry of the five indices, gives the first congruence. Similarly the quotient of the general term of $d_{p+j,p}$ by $\binom j{\mathbf r}^2$, $\mathbf r=(r_0,\dots,r_4)$, is $L_j^2/(L_{r_0}L_{r_1})\equiv1+p(2H_j-H_{r_0}-H_{r_1})$, where $L_s=\prod_{i=1}^s(1+p/i)$, and summation gives the second.
\end{proof}

\begin{theorem}\label{thm:wronskian}
For $t\in\Z_p^\times$,
\[
 \mathsf w_{11}\mathsf w_{22}-\mathsf w_{21}\mathsf w_{12}\equiv p\,\bigl(F_p^2+2F_p\,\theta\dot F_p-2\dot F_p\,\theta F_p\bigr)(t)\pmod{p^2}.
\]
Consequently $h_p^{(2)}=\bigl(F_p^2+2F_p\,\theta\dot F_p-2\dot F_p\,\theta F_p\bigr)(t_*)$ in $\F_p$.
\end{theorem}
\begin{proof}
All congruences are modulo $p^2$, and $F,\dot F,F^{\mathrm H}$ stand for $F_p(t),\dot F_p(t),F^{\mathrm H}_p(t)$. Split $\mathfrak A_{2p-1}=\mathfrak A_{2p-1}^{<}+\mathfrak A_{2p-1}^{\ge}$ according to $k<p$ and $k\ge p$, and likewise $\mathfrak A_{2p-2}$. By Lemma~\ref{lem:zerocarry}, $c_{p+j}\equiv5d_{p+j,p}$, so $\mathfrak A_m^{\ge}\equiv5\mathfrak B_m$ for $m=2p-1,2p-2$. Substituting,
\begin{equation}\label{eq:alphabeta}
\begin{aligned}
 \mathsf w_{12}&\equiv-\mathfrak A_{2p-1}^{<}-\frac{\mathfrak B_{2p-1}}{t^p},&\mathsf w_{11}+\mathsf w_{12}&\equiv2\mathfrak A_{p-1}-\mathfrak A_{2p-1}^{<},\\
 \mathsf w_{22}&\equiv-\mathfrak A_{2p-2}^{<}-\frac{\mathfrak B_{2p-2}}{t^p},&\mathsf w_{21}+\mathsf w_{22}&\equiv2\mathfrak A_{p-2}-\mathfrak A_{2p-2}^{<}.
\end{aligned}
\end{equation}
For $0\le k\le p-1$ one has the congruences
\begin{align*}
 (-1)^k\tbinom{p-1}k&\equiv1-pH_k,& (-1)^k\tbinom{2p-1}k&\equiv1-2pH_k,\\
 (-1)^k\tbinom{p-2}k&\equiv(k+1)+pk-p(k+1)H_k,& (-1)^k\tbinom{2p-2}k&\equiv(k+1)+2pk-2p(k+1)H_k.
\end{align*}
The first two follow from $(-1)^k\binom{m}{k}=\prod_{i=1}^k(1-(m+1)/i)$ with $m+1=p,2p$. For the last two, $(-1)^k\binom mk=(k+1)\prod_{i=2}^{k+1}(1-(m+2)/i)$ with $m+2=p,2p$; for $k\le p-2$ this is $(k+1)\bigl(1-(m+2)(H_{k+1}-1)\bigr)$, which is the stated value, and for $k=p-1$ one has $\binom{p-2}{p-1}=0$ and
$\binom{2p-2}{p-1}=\frac p{2p-1}\binom{2p-1}{p-1}\equiv-p\pmod{p^2}$.
These values agree with the displayed right-hand sides, so no inverse of $p$ occurs at the endpoint. Hence
\[
 \mathfrak A_{p-1}\equiv F-pF^{\mathrm H},\qquad\mathfrak A_{2p-1}^{<}\equiv F-2pF^{\mathrm H},
\]
\[
 \mathfrak A_{p-2}\equiv(\theta+1)F+p\,\theta F-p(\theta+1)F^{\mathrm H},\qquad\mathfrak A_{2p-2}^{<}\equiv(\theta+1)F+2p\,\theta F-2p(\theta+1)F^{\mathrm H},
\]
so that $\mathsf w_{11}+\mathsf w_{12}\equiv F$ and $\mathsf w_{21}+\mathsf w_{22}\equiv(\theta+1)F$. Next, for $0\le j\le p-1$, symmetry of the binomial coefficients, the congruences above and $H_{p-1-j}\equiv H_j\pmod p$ give
\[
 \tbinom{2p-1}{p+j}\equiv(-1)^j(1-2pH_j),\qquad\tbinom{2p-2}{p+j}\equiv(-1)^j\bigl((j+1)(1-2pH_j)+p(2j+1)\bigr).
\]
The factor between the second binomial and the first is $(p-1-j)/(2p-1)\equiv (j+1)+p(2j+1)\pmod{p^2}$, with unit denominator. At $j=p-1$ the second binomial coefficient is zero and its displayed right-hand side is zero modulo $p^2$. With $(-t)^{p+j}=-t^p(-t)^j$ and $d_{p+j,p}\equiv c_j+2p\,\dot c_j$ we obtain
\[
 \mathfrak B_{2p-1}\equiv-t^p\bigl(F-2p(F^{\mathrm H}-\dot F)\bigr),\qquad\mathfrak B_{2p-2}\equiv-t^p\bigl((\theta+1)F+p(2\theta+1)F-2p(\theta+1)(F^{\mathrm H}-\dot F)\bigr).
\]
From \eqref{eq:alphabeta},
\[
 \mathsf w_{12}\equiv2p\,\dot F,\qquad\mathsf w_{22}\equiv p\,\bigl(F+2(\theta+1)\dot F\bigr).
\]
Finally $\mathsf w_{11}\mathsf w_{22}-\mathsf w_{21}\mathsf w_{12}=(\mathsf w_{11}+\mathsf w_{12})\mathsf w_{22}-(\mathsf w_{21}+\mathsf w_{22})\mathsf w_{12}\equiv F\,\mathsf w_{22}-(\theta+1)F\cdot\mathsf w_{12}$, in which the terms $2pF\dot F$ cancel, leaving $p\,(F^2+2F\theta\dot F-2\dot F\theta F)$. The determinant thus belongs to $p\Z_p$. The map $p\Z_p/p^2\Z_p\to\F_p$, $px\mapsto x\bmod p$, is well defined since $px\equiv py\pmod{p^2}$ implies $x\equiv y\pmod p$. Applying it proves \eqref{eq:h2def} even when the determinant vanishes modulo $p^2$.
\end{proof}

If the Frobenius lift sends $t$ to another unit $t'\equiv t^p\pmod p$ and $t^p$ is replaced by $t'$ in the definition of the $\mathsf w_{ij}$, the same computation gives $\mathsf w_{12}\equiv p(2\dot F+\varsigma F)$ and $\mathsf w_{22}\equiv p(F+2(\theta+1)\dot F+\varsigma(\theta+1)F)$ with $t^p/t'=1+p\varsigma$, and the terms containing $\varsigma$ cancel in the determinant. This is the independence of the Frobenius lift noted in \cite[Section~10.5]{Fu}; it is not used below.

\subsection{A reciprocity and its fixed point}\label{subsec:reciprocal}
Separate one of the five indices: for $k,r\ge0$ with $k+r<p$ the sum of $\binom{k+r}{\mathbf n}^2$ over $\mathbf n$ with $n_0=r$ is $\binom{k+r}k^2c^{[4]}_k$. Define the two-variable polynomials
\[
 \mathcal F_p(t,t_0)=\sum_{k+r<p}c^{[4]}_k\tbinom{k+r}k^2\,t^kt_0^r,\qquad
 \dot{\mathcal F}_p(t,t_0)=\sum_{k+r<p}c^{[4]}_k\tbinom{k+r}k^2\bigl(H_{k+r}-H_r\bigr)\,t^kt_0^r,
\]
so that $\mathcal F_p(t,t)=F_p(t)$ and $\dot{\mathcal F}_p(t,t)=\dot F_p(t)$; the variable $t_0$ is the weight of the distinguished index $n_0$ and $t$ the common weight of the other four.

\begin{lemma}\label{lem:domb}
For $0\le k\le p-1$, $c^{[4]}_{p-1-k}\equiv64^{-k}c^{[4]}_k\pmod p$.
\end{lemma}
\begin{proof}
The Domb numbers satisfy $c^{[4]}_k=\sum_j\binom kj^2\binom{2j}j\binom{2k-2j}{k-j}$, by grouping the four indices in two pairs, and the recurrence
\begin{equation}\label{eq:dombrec}
 (k+1)^3c^{[4]}_{k+1}=2(2k+1)(5k^2+5k+2)c^{[4]}_k-64k^3c^{[4]}_{k-1}
\end{equation}
for $k\ge1$. Here is a finite proof of the recurrence, also recorded in
\cite[equations (4.13)--(4.15)]{CCL} with a factor $(-1)^k$
in the sequence. Let $N\ge2$, and for $0\le j\le N$ put
\[
 t_{N,j}=\frac{N!^2(2j)!(2N-2j)!}{j!^4(N-j)!^4}.
\]
Set $t_{n,j}=0$ if $j<0$ or $j>n$. Pairing the indices gives
$c^{[4]}_N=\sum_jt_{N,j}$. Define
\begin{align*}
 q_N(j)={}&4j^3+(6N-18)j^2+(2N^2-15N+24)j-3N^2+9N-10,\\
 Z_{N,j}={}&
 t_{N,j}\frac{j^3(2N-2j+1)q_N(j)}
 {N^2(2j-1)(2j-3)}\qquad(0\le j\le N+1).
\end{align*}
For $0\le j\le N$ one has the finite difference
\begin{align*}
 Z_{N,j+1}-Z_{N,j}={}&N^3t_{N,j}
 -2(2N-1)(5N^2-5N+2)t_{N-1,j-1}\\
 &+64(N-1)^3 t_{N-2,j-2}.
\end{align*}
Indeed the ratios of the last two summands' factorial terms to
$t_{N,j}$ are $j^3/(2N^2(2j-1))$ and
$j^3(j-1)^3/(4N^2(N-1)^2(2j-1)(2j-3))$. They also give zero
at the excluded indices. For $j<N$, the ratio
$t_{N,j+1}/t_{N,j}$ is
$(2j+1)(N-j)^3/((j+1)^3(2N-2j-1))$.
Clearing denominators reduces the asserted difference to
\begin{align*}
 &(N-j)^3(2j-3)q_N(j+1)-j^3(2N-2j+1)q_N(j)\\
 &\quad=N^5(2j-1)(2j-3)
 -(2N-1)(5N^2-5N+2)j^3(2j-3)+16(N-1)j^3(j-1)^3 ,
\end{align*}
which follows by expanding the cubic. At $j=N$ the factor
$(N-j)^3$ is zero, in agreement with $t_{N,N+1}=0$.
At $j=0$ the factor $j^3$ gives $Z_{N,0}=0$. Summing the finite
difference therefore leaves zero and gives \eqref{eq:dombrec}
with $k=N-1$. The initial values are $c^{[4]}_0=1$ and
$c^{[4]}_1=4$.

Put $m=(p-1)/2$. In the sum for $c^{[4]}_{p-1}$ the factor $\binom{2j}j\binom{2(p-1-j)}{p-1-j}$ is divisible by $p$ unless $j=m$, so $c^{[4]}_{p-1}\equiv\binom{p-1}m^2\binom{2m}m^2\equiv1$. At $k=p-1$ the left side of \eqref{eq:dombrec} vanishes modulo $p$ and the right side is $-4c^{[4]}_{p-1}+64c^{[4]}_{p-2}$. Thus $c^{[4]}_{p-2}\equiv1/16$. Now replace $k$ by $p-1-k$ in \eqref{eq:dombrec} and multiply by $64^{k}$: since $p-k\equiv-k$, $2(p-1-k)+1\equiv-(2k+1)$ and $5(p-1-k)(p-k)+2\equiv5k^2+5k+2$, the sequence $64^kc^{[4]}_{p-1-k}$ satisfies \eqref{eq:dombrec} modulo $p$ for $1\le k\le p-2$, and its first two terms are $\equiv1=c^{[4]}_0$ and $\equiv4=c^{[4]}_1$. As $(k+1)^3$ is invertible for $k+1<p$, induction gives $64^kc^{[4]}_{p-1-k}\equiv c^{[4]}_k$.
\end{proof}

For $0\le k<p$ define polynomials in $\Z_{(p)}[z]$ by
\[
 P_k(z)=\sum_{j=0}^k(-1)^j\tbinom kj\tbinom{k+j}j\Bigl(\frac{1-z}2\Bigr)^j,\qquad
 \dot P_k(z)=\sum_{j=0}^k(-1)^j\tbinom kj\tbinom{k+j}j(H_k-H_j)\Bigl(\frac{1-z}2\Bigr)^j ;
\]
$P_k$ is the Legendre polynomial. Put $\mathcal L_p(x,z)=\sum_{k=0}^{p-1}c^{[4]}_kx^kP_k(z)$ and $\dot{\mathcal L}_p(x,z)=\sum_{k=0}^{p-1}c^{[4]}_kx^k\dot P_k(z)$.

\begin{lemma}\label{lem:kernels}
\begin{enumerate}
\item[(i)] For $0\le k<p$, in $\F_p[t_0,(1-t_0)^{-1}]$, with $z=(1+t_0)/(1-t_0)$,
\[
 \sum_{r=0}^{p-1-k}\tbinom{k+r}k^2t_0^r=(1-t_0)^{p-1-k}P_k(z),\qquad\sum_{r=0}^{p-1-k}\tbinom{k+r}k^2(H_{k+r}-H_r)\,t_0^r=(1-t_0)^{p-1-k}\dot P_k(z).
\]
\item[(ii)] $P_{p-1-k}\equiv P_k$ and $\dot P_{p-1-k}\equiv\dot P_k$ modulo $p$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For an indeterminate $\mathsf a$ and integers $r,j\ge0$ put $\binom{k+r+\mathsf a}{k}=\prod_{i=1}^k(r+\mathsf a+i)/i$ and $\binom{k+\mathsf a}{k-j}=\prod_{i=1}^{k-j}(\mathsf a+j+i)/i$. The identity $\binom{k+j}j\binom{r+k}{k+j}=\binom{r+k}k\binom rj$ and the Chu--Vandermonde identity $\sum_j\binom rj\binom{k+\mathsf a}{k-j}=\binom{r+k+\mathsf a}k$ give
\[
 \tbinom{k+r}k\tbinom{k+r+\mathsf a}k=\sum_{j=0}^k\tbinom{k+j}j\tbinom{k+\mathsf a}{k-j}\tbinom{r+k}{k+j}\qquad(r\ge0),
\]
that is, $\sum_{r\ge0}\binom{k+r}k\binom{k+r+\mathsf a}kt_0^r=\sum_j\binom{k+j}j\binom{k+\mathsf a}{k-j}t_0^j(1-t_0)^{-k-1-j}$ as formal power series. Setting $\mathsf a=0$, and differentiating at $\mathsf a=0$, where $\partial_{\mathsf a}\binom{k+r+\mathsf a}k=\binom{k+r}k(H_{k+r}-H_r)$ and $\partial_{\mathsf a}\binom{k+\mathsf a}{k-j}=\binom kj(H_k-H_j)$, we get, since $(-1)^j((1-z)/2)^j=t_0^j(1-t_0)^{-j}$,
\[
 \sum_{r\ge0}\tbinom{k+r}k^2t_0^r=(1-t_0)^{-k-1}P_k(z),\qquad\sum_{r\ge0}\tbinom{k+r}k^2(H_{k+r}-H_r)t_0^r=(1-t_0)^{-k-1}\dot P_k(z).
\]
The coefficients on the left are the values at $r$ of the polynomials $\prod_{i=1}^k(r+i)^2/k!^2$ and $k!^{-2}\sum_{i=1}^k(r+i)\prod_{i'\ne i}(r+i')^2$, which have coefficients in $\Z_{(p)}$; modulo $p$ they are periodic in $r$ with period $p$ and vanish for $p-k\le r\le p-1$, where one factor $r+i$ equals $p$. Multiplying by $1-t_0^p\equiv(1-t_0)^p$ gives (i).

(ii) The coefficient $\binom kj\binom{k+j}j=\prod_{i=1}^j(k+i)(k+1-i)/j!^2$ is unchanged modulo $p$ when $k$ is replaced by $p-1-k$, because $(p-1-k+i)(p-k-i)\equiv(k+1-i)(k+i)$; in particular it vanishes modulo $p$ for $\min(k,p-1-k)<j$. Moreover $H_{p-1-k}\equiv H_k$.
\end{proof}

\begin{proposition}\label{prop:fixedpoint}
\begin{enumerate}
\item[(i)] In $\F_p[t,t_0,(1-t_0)^{-1}]$, with $x=t/(1-t_0)$ and $z=(1+t_0)/(1-t_0)$,
\[
 \mathcal F_p(t,t_0)=(1-t_0)^{p-1}\mathcal L_p(x,z),\qquad\dot{\mathcal F}_p(t,t_0)=(1-t_0)^{p-1}\dot{\mathcal L}_p(x,z).
\]
\item[(ii)] Let $\mathcal L^{\bullet}_p$ be either $\mathcal L_p$ or $\dot{\mathcal L}_p$. Then $\mathcal L^{\bullet}_p(x,z)=x^{p-1}\,\mathcal L^{\bullet}_p\bigl((64x)^{-1},z\bigr)$ in $\F_p[x,x^{-1},z]$, and $2x\,\partial_x\mathcal L^{\bullet}_p+\mathcal L^{\bullet}_p=0$ at $x=-1/8$.
\item[(iii)] At $(t,t_0)=(t_*,t_*)$, $\;t\partial_t\mathcal F_p=-\tfrac12\mathcal F_p$ and $t\partial_t\dot{\mathcal F}_p=-\tfrac12\dot{\mathcal F}_p$ in $\F_p$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Multiply the identities of Lemma~\ref{lem:kernels}(i) by $c^{[4]}_kt^k$ and sum over $k<p$. (ii) Write $\mathcal L^{\bullet}_p=\sum_kc^{[4]}_kx^kP^{\bullet}_k(z)$ with $P^{\bullet}_k$ equal to $P_k$ or $\dot P_k$. By Lemmas~\ref{lem:domb} and~\ref{lem:kernels}(ii), replacing $k$ by $p-1-k$ in $x^{p-1}\mathcal L^{\bullet}_p((64x)^{-1},z)=\sum_kc^{[4]}_k64^{-k}x^{p-1-k}P^{\bullet}_k(z)$ gives $\sum_kc^{[4]}_kx^kP^{\bullet}_k(z)$, since $64^{p-1}=1$. Differentiating in $x$ and evaluating at $x_0=-1/8$, where $(64x_0)^{-1}=x_0$, $x_0^{p-1}=1$ and the derivative of $x\mapsto(64x)^{-1}$ is $-1$, gives $\partial_x\mathcal L^{\bullet}_p=-x_0^{-1}\mathcal L^{\bullet}_p-\partial_x\mathcal L^{\bullet}_p$. (iii) At $t=t_0=t_*$ one has $x=-1/8$, $z=3/4$ and $(1-t_0)^{p-1}=1$. By (i), $t\partial_t\mathcal F_p=(1-t_0)^{p-1}x\partial_x\mathcal L_p$, and similarly for $\dot{\mathcal F}_p$; apply (ii).
\end{proof}

\subsection{The boundary term of the harmonic companion}\label{subsec:anomaly}
The symmetry of $\dot F_p$ in the five indices is broken by the distinguished index $n_0$; the defect is computed by the following two lemmas, and it involves the three-variable period $F^{[3]}_p$.

\begin{lemma}\label{lem:vandermonde}
For every integer $j\ge1$, $\sum_{i=0}^j\binom ji^2(2i-j)H_i=\tfrac12\binom{2j}j$.
\end{lemma}
\begin{proof}
For an indeterminate $\mathsf a$, the Chu--Vandermonde identity and its first moment give $\sum_i\binom ji\binom{j+\mathsf a}{j-i}=\binom{2j+\mathsf a}j$ and $\sum_ii\binom ji\binom{j+\mathsf a}{j-i}=j\binom{2j-1+\mathsf a}{j-1}$, hence
\[
 \sum_{i=0}^j(2i-j)\tbinom ji\tbinom{j+\mathsf a}{j-i}=-\frac{j\,\mathsf a}{2j+\mathsf a}\tbinom{2j+\mathsf a}j .
\]
Differentiate at $\mathsf a=0$: on the left $\partial_{\mathsf a}\binom{j+\mathsf a}{j-i}=\binom ji(H_j-H_i)$, and the terms with $H_j$ cancel under $i\mapsto j-i$; on the right the derivative is $-\tfrac12\binom{2j}j$.
\end{proof}

\begin{lemma}\label{lem:anomaly}
Let $\dot F^{\mathrm{self}}_p(t)=(t_0\partial_{t_0}\dot{\mathcal F}_p)(t,t)$ and $\dot F^{\mathrm{cross}}_p(t)=\tfrac14(t\partial_t\dot{\mathcal F}_p)(t,t)$. Then
\[
 \theta\dot F_p=\dot F^{\mathrm{self}}_p+4\dot F^{\mathrm{cross}}_p,\qquad\dot F^{\mathrm{self}}_p-\dot F^{\mathrm{cross}}_p=-\tfrac12\bigl(F_p-F_p^{[3]}\bigr)
\]
as polynomials over $\Z_{(p)}$.
\end{lemma}
\begin{proof}
The first identity is the chain rule. For $n<p$, the coefficient of $t^n$ in $\dot F^{\mathrm{self}}_p$ is $\sum_{|\mathbf n|=n}\binom n{\mathbf n}^2(H_n-H_{n_0})n_0$, and in $\dot F^{\mathrm{cross}}_p$ it is the same sum with $n_0$ replaced by $n_1$ in the last factor, by the symmetry of the indices $1,\dots,4$. In the difference, fix $j=n_0+n_1$ and write $n_0=i$. Since $\binom n{\mathbf n}^2=\binom nj^2\binom ji^2\binom{n-j}{n_2,n_3,n_4}^2$, the sum over $i$ is $\sum_i\binom ji^2(2i-j)(H_n-H_i)$, which equals $-\tfrac12\binom{2j}j$ for $j\ge1$ by Lemma~\ref{lem:vandermonde} (the term with $H_n$ vanishes by symmetry) and $0$ for $j=0$. Summing over $n_2,n_3,n_4$ gives $-\tfrac12\sum_{j=1}^n\binom nj^2\binom{2j}jc^{[3]}_{n-j}$. On the other hand, grouping the indices in the same way, $c_n=\sum_{j=0}^n\binom nj^2\binom{2j}jc^{[3]}_{n-j}$, whose term $j=0$ is $c^{[3]}_n$. So the coefficient is $-\tfrac12(c_n-c^{[3]}_n)$.
\end{proof}

\subsection{The elliptic curve}\label{subsec:elliptictarget}
The polynomial $F^{[3]}_p$ is the truncated period of the family of cubic curves $(x+y+z)(xy+yz+zx)=c\,xyz$. Lemma~\ref{lem:torussum} computes its value modulo $p$ from the point count on the projective cubic.

\begin{proposition}\label{prop:elliptic}
$F_p^{[3]}(t_*)\equiv B_p\pmod p$.
\end{proposition}
\begin{proof}
Since $\binom{p-1}k\equiv(-1)^k$ and $\operatorname{CT}(\Phi_{[3]}^k)=c^{[3]}_k$, we have $F_p^{[3]}(t_*)\equiv\operatorname{CT}((1+\Phi_{[3]}/7)^{p-1})$, and Lemma~\ref{lem:torussum} gives $F_p^{[3]}(t_*)\equiv-5-\nu_3(-7)$. Let $\mathcal E\subset\mathbb P^2$ be the cubic $(x+y+z)(xy+yz+zx)+7xyz=0$. Its points with $xyz\ne0$ are the points counted by $\nu_3(-7)$, and it has exactly six points with $xyz=0$: the three coordinate points and the points $(1:-1:0)$, $(1:0:-1)$, $(0:1:-1)$. The curve $\mathcal E$ is smooth over $\F_p$: at a singular point with $xyz\ne0$ the logarithmic partial derivatives of $\Phi_{[3]}$ vanish, which forces $x^2=y^2=z^2$ and $\Phi_{[3]}\in\{1,9\}$, while $-7\not\equiv1,9$; and at the six other points a partial derivative of the cubic form equals $1$ or $-8$. Hence $\#\mathcal E(\F_p)=p+1-a_p(\mathcal E)$, where $a_p(\mathcal E)$ is the trace of Frobenius of the Jacobian of $\mathcal E$, and $F_p^{[3]}(t_*)\equiv-5-(p+1-a_p(\mathcal E)-6)\equiv a_p(\mathcal E)$.

It remains to identify the Jacobian. With $\mathsf u=(x+y)/z$ and $\mathsf v=(x-y)/z$ the equation of $\mathcal E$ becomes $(\mathsf u+8)\mathsf v^2=\mathsf u(\mathsf u^2+12\mathsf u+4)$, and $\mathsf X=8/\mathsf u+1$, $\mathsf Y=4(\mathsf u+8)\mathsf v/\mathsf u^2$ satisfy $\mathsf Y^2=\mathsf X(\mathsf X^2+22\mathsf X-7)$. These changes are birational: $\mathsf u=8/(\mathsf X-1)$ and $\mathsf v=\mathsf Y\mathsf u^2/(4(\mathsf u+8))$, and in the chart $z=1$ one recovers $(x,y)=((\mathsf u+\mathsf v)/2,(\mathsf u-\mathsf v)/2)$. The substitution
\[
 \mathsf X=4x'-7,\qquad \mathsf Y=4(2y'+x'+1)
\]
takes the curve $E'\colon {y'}^2+x'y'+y'={x'}^3-11x'+12$ onto the same Weierstrass model. Indeed, dividing the transformed equation by $16$ gives $(2y'+x'+1)^2=4{x'}^3+{x'}^2-42x'+49$. All constant denominators in the inverse changes are powers of $2$. The resulting birational map of smooth projective curves is an isomorphism, both over $\Q$ and over each $\F_p$ in our range.
The invariants of $E'$ are $c_4=505$ and $\Delta=98$. This integral model is minimal at $2$ and $7$, since its discriminant valuations are $1$ and $2$. Its reduction at each of these primes is multiplicative since $c_4$ is a unit there. It has good reduction elsewhere, hence conductor $14$. The semistable modularity theorem \cite{Wiles} and $\dim S_2(\Gamma_0(14))=1$ now give $a_p(\mathcal E)=a_p(E')=B_p$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}(ii)}\label{subsec:proofD}
All quantities are evaluated at $t=t_*$, in $\F_p$. The polynomial $\sum_{|\mathbf n|<p}\binom{|\mathbf n|}{\mathbf n}^2\prod_iz_i^{n_i}$ is symmetric in its five variables, so each of its five partial Euler derivatives has the same value on the diagonal; $\theta F_p$ is the sum of all five and $(t\partial_t\mathcal F_p)(t,t)$ the sum of four of them. By Proposition~\ref{prop:fixedpoint}(iii),
\begin{equation}\label{eq:thetaF}
 \theta F_p=\tfrac54\,t\partial_t\mathcal F_p=-\tfrac58F_p .
\end{equation}
Also by Proposition~\ref{prop:fixedpoint}(iii), $4\dot F^{\mathrm{cross}}_p=t\partial_t\dot{\mathcal F}_p=-\tfrac12\dot F_p$. Lemma~\ref{lem:anomaly} then gives $\dot F^{\mathrm{self}}_p=-\tfrac18\dot F_p-\tfrac12(F_p-F_p^{[3]})$ and
\[
 \theta\dot F_p=\dot F^{\mathrm{self}}_p+4\dot F^{\mathrm{cross}}_p=-\tfrac58\dot F_p-\tfrac12\bigl(F_p-F_p^{[3]}\bigr).
\]
Substituting this and \eqref{eq:thetaF} in Theorem~\ref{thm:wronskian},
\[
 h_p^{(2)}=F_p^2+2F_p\,\theta\dot F_p-2\dot F_p\,\theta F_p=F_p^2-\tfrac54F_p\dot F_p-F_p\bigl(F_p-F_p^{[3]}\bigr)+\tfrac54\dot F_pF_p=F_p\cdot F_p^{[3]} .
\]
Since $F_p(t_*)=h_p$ and $F_p^{[3]}(t_*)=B_p$ by Proposition~\ref{prop:elliptic}, this is $h_p^{(2)}=h_pB_p$. \qed

Table~\ref{tab:divided-values} evaluates the defining coefficient formulas at
$t_*=-1/7$. Write $W=(\mathsf w_{ij})_{1\le i,j\le2}$ and
$u_0=t_*^p$. Reducing $W$ and its determinant modulo $p^2$ retains the
precision needed to read off $h_p^{(2)}$ in the last column.

\begin{table}[ht]
\centering
\begin{tabular}{@{}r rr c rr@{}}
\toprule
& \multicolumn{4}{c}{Before division, modulo $p^2$}
& \multicolumn{1}{c}{Modulo $p$}\\
\cmidrule(lr){2-5}\cmidrule(l){6-6}
$p$ & $t_*$ & $u_0$ & $W$ & $\det W$ & $h_p^{(2)}$\\
\midrule
$11$ & $69$ & $3$ & $\begin{pmatrix}104&110\\39&11\end{pmatrix}$ & $0$ & $0$\\
\addlinespace
$13$ & $24$ & $89$ & $\begin{pmatrix}109&78\\166&104\end{pmatrix}$ & $78$ & $6$\\
\addlinespace
$53$ & $1\,605$ & $2\,029$ & $\begin{pmatrix}318&0\\0&318\end{pmatrix}$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\caption{The level-two matrix at $t_*$ and its divided determinant.
All entries are least nonnegative residues.}\label{tab:divided-values}
\end{table}

These entries may be obtained without large rational factorials.
Set $C_j=\binom{2j}j$, $c^{[3]}_n=\sum_{j=0}^n\binom nj^2C_j$.
The two moments required in the numerator use respectively
\[
 c_k=\sum_{j=0}^k\binom kj^2 C_jc^{[3]}_{k-j},\qquad
 d_{k,p}=\sum_{j=p}^k\binom kj^2\binom{2j}{j-p}c^{[3]}_{k-j}.
\]
Indeed condition on total degree $j$ in coordinates $0,1$ in the
two copies of the multinomial. Undirected convolution gives
$\sum_i\binom ji^2=C_j$; the directed convolution is
$\sum_i\binom ji\binom j{i+p}=\binom{2j}{j-p}$. The other
three coordinates have equal exponents in the two copies.
For $p=53$, $318=6p$ and the determinant is zero modulo $p^2$
even though $B_{53}=6$. For $p=13$, subtracting the off-diagonal
product gives $109\cdot104-78\cdot166=-1612\equiv78\pmod{169}$;
only after this computation is the residue divided by $13$.

\begin{remark}\label{rem:nativechecks}
The identities used above were tested numerically for the $42$ primes $11\le p\le199$: the equalities $\theta F_p(t_*)=-\tfrac58F_p(t_*)$, $F_p^{[3]}(t_*)=B_p$ and $h_p^{(2)}=h_pB_p$ hold in $\F_p$ in every case, with $h_p=0$ for $p=53$ and $B_p\equiv0$ for $p=11,23,71,101$. Theorem~\ref{thm:wronskian} was compared with the formulas of \cite[Appendix~B]{Fu} modulo $p^2$ for $p=11$ and $p=13$, for $24$ values of $t$ in each case, among them $t_*$.
\end{remark}

\section{An arithmetic witness in scalar coordinates}\label{app:printed}
The following construction uses the integers in Sections~\ref{app:seedtable}
and~\ref{app:witnessrows}. It reconstructs the fifth-power test, the
degree-$25$ field, the principal ideals, their local coordinates and the
matrix of Section~\ref{subsec:certificate}. The calculations take place
in explicitly specified polynomial rings. In particular they do not
require the class group, units of prescribed index, or a stored maximal
order as initial data.

\subsection{The torsion coordinate}\label{app:geo-seed}
The variable $\tau_0$ denotes a primitive generator of $K_{24}$.
The monic polynomial $f_{24}$ of $\tau_0$, and the polynomials
$b_{24},s_{24},a_{24},g_{24}$ of degree below $24$, are given in
Section~\ref{app:seedtable}. In these coordinates
\[
 \mathsf y=b_{24}(\tau_0),\quad \sigma_2\tau_0=s_{24}(\tau_0),
 \quad \alpha=a_{24}(\tau_0),\quad \gamma=g_{24}(\tau_0).
\]
Here $\gamma$ is a dependent-pair fifth root. For a geometric point
indexed by $\xi$ write $\tau_\xi$ for the conjugate determined by
$b_{24}(\tau_\xi)=\mathsf y(\xi)$. The evaluation pairing in Section~\ref{subsec:descent} and the transformation $g\mathsf y(P)=\mathsf y((\det g)^{-1}gP)$ in Section~\ref{subsec:K24} fix the twist in this indexing.

The following quotient-ring checks identify the coordinate without
choosing roots by approximate complex values. Let $d_5(X)$ be the
degree-$12$ polynomial in Section~\ref{app:seedtable}, the
five-division polynomial of $E_0$ in its abscissa. In
$L_0=\Q[X]/(d_5)$ put $d=4X^3+X^2+18X-23$. For a point with
ordinate $Y^2=d$, the tangent has slope $d'/(2Y)$. Thus
\[
 X_2=\tfrac14\bigl((d')^2/(4d)-1\bigr)-2X,\qquad
 h_2=(X-X_2)d'/(2d)-1=Y(2P)/Y(P).
\]
The inverse of $d$ exists since a nonzero point of order five is not
a point of order two. Put $s=\zeta+\zeta^{-1}$, where
$\zeta$ is a primitive fifth root. Then $s^2+s=1$ and
$(\zeta-\zeta^{-1})^2=-3-s$. In $L_0[s]/(s^2+s-1)$ form
\[
 w=d(-3-s)(1+s h_2)^2,\qquad
 w'=d(-3-s)(1+s h_2)(h_2-s).
\]
These are $\mathsf y(P)^2$ and $\mathsf y(P)\mathsf y(2P)$,
respectively, by writing out the four terms in the Fourier definition
of $\mathsf y$ and using $Y(-P)=-Y(P)$.

For clarity, an exact way to check the identification is as follows.
Put $b=b_{24}(T)\bmod f_{24}(T)$, and compute the monic polynomial
$P_{\mathsf y}(Z)=\operatorname{Res}_T(f_{24}(T),Z-b_{24}(T))$.
It is even, of degree $24$. Write $P_{\mathsf y}(Z)=P_{\mathsf y,0}(Z^2)$. Substitution
gives $P_{\mathsf y,0}(w)=0$. The reductions modulo $3$ of $P_{\mathsf y}$ and $f_{24}$ are
irreducible: for either monic polynomial $j$ the remainders
$Z^{3^{24}}-Z$ modulo $j$ are zero and the gcds with
$Z^{3^8}-Z$ and $Z^{3^{12}}-Z$ are $1$. To check the scalar map,
solve for $h_0,\ldots,h_{11}\in\Q$ in
\[
 \sum_{i=0}^{11}h_i b^{2i}=b\,b_{24}\bigl(s_{24}(T)\bigr)
                                \pmod {f_{24}(T)} .
\]
Equating the $24$ coefficients gives a consistent system of rank
$12$; its solution satisfies $\sum_i h_i w^i=w'$. All these
operations are polynomial reductions, using
$(x+ys)(u+vs)=xu+yv+(xv+yu-yv)s$. It follows that the map
$T\mapsto s_{24}(T)$ corresponds exactly to $P\mapsto2P$.
Direct substitution in the same field gives
\[
 f_{24}(s_{24})=0,\qquad
 a_{24}(s_{24})=a_{24}^2g_{24}^5\pmod {f_{24}} .
\]
The characteristic polynomial of $a_{24}$, computed by the same
resultant, is the reciprocal monic polynomial $J_\alpha$ printed below
with constant term $1$. Thus $\alpha$ and its inverse are integral.
The simple residue map $\tau_0\mapsto156\bmod1301$ carries
$\alpha$ to $1214$, and $1214^{260}=1019\bmod1301$. A fifth power
unit would give $1$. This reproduces the nontriviality and
all dependent-pair tests from the printed inputs.

\subsection{Recovering the independent-pair root}\label{app:root80}
Let $G(Z)$ be the reciprocal, monic polynomial of degree $80$ in
Section~\ref{app:seedtable}. For every unordered triple
$T=\{\xi,\xi',-\xi-\xi'\}$ with $\xi,\xi'$ independent in $\Xi$,
put
\[
 D_T=\prod_{v\in T}\widetilde\alpha_v,\qquad
 \widetilde\alpha_v=(\alpha_v/\alpha_{-v})^3.
\]
There are $(24\cdot20)/6=80$ triples. We prove the polynomial identity
\begin{equation}\label{eq:root80-direct}
 \prod_T (Y-D_T)=\prod_{G(r)=0}(Y-r^5)
\end{equation}
over $\Z$, with multiplicities on the right, and with $80$ distinct
values on the left. In particular
\[
 \gcd_{\Q(D_T)[Z]}\bigl(G(Z),Z^5-D_T\bigr)
           = Z-r_T
\]
is monic linear for every $T$. This constructs the required
$r_T\in\Q(D_T)\subset\Q(E[5])$ by the Euclidean algorithm.
Reciprocity of $G$ and $D_{-T}=D_T^{-1}$ imply
$r_{-T}=r_T^{-1}$. Both the field and the phase of the independent
root are determined by its geometric indices.

Here are bounds and recurrences for \eqref{eq:root80-direct}. The left
side is rational by Galois permutation of the triples and integral
because the conjugates of $\alpha$ are units. For the right side,
write $G(Z)=Z^{80}+a_1 Z^{79}+\cdots+a_{80}$ and $s_j=\sum r^j$.
Starting at $s_0=80$, use
\[
 s_j=-\sum_{i=1}^{\min(80,j-1)}a_i s_{j-i}
             -\begin{cases}j a_j&j\le80,\\0&j>80.\end{cases}
\]
If the coefficients in descending order of the right side are
$h_0=1,h_1,\ldots,h_{80}$, then
$j h_j=-\sum_{i=1}^j s_{5i}h_{j-i}$.
The largest absolute value among the $h_j$ has $586$ decimal digits.
At radius $8192$ the leading term of $J_\alpha$ strictly exceeds
the sum of the absolute values of its other terms. Reciprocity gives
the same root bound for $\alpha^{-1}$. Thus
$|D_T|<8192^{18}$ at every complex embedding, and every coefficient
of the left side has absolute value at most $(1+8192^{18})^{80}$.

Use $q=15461$ and $e=1346$, for which
$q^e>(1+8192^{18})^{80}+\max_j|h_j|$. In the following finite
product all computations are modulo $q^e$.
Find the twelve simple zeros of $d_5$ modulo $q$, lift each and its
two ordinates, and lift a primitive fifth root of unity. A simple
zero $x$ modulo $q^a$ is lifted by
$x\leftarrow x-F(x)/F'(x)\bmod q^{\min(2a,e)}$, with the
inverse taken modulo the new modulus. This specifies the precision
at each step. Generate the grid of $24$ nonzero points by the
chord and tangent rule on $Y^2=d$. For each point evaluate
$(\zeta-\zeta^{-1})(Y(P)+sY(2P))$ and match it to
$b_{24}(\tau_v)$ on the $24$ lifted simple roots of $f_{24}$.
The match is unique already modulo $q$. Form the $80$ triples and
their $D_T$. Starting with $L(Y)=1$, replace
$L(Y)\leftarrow(Y-D_T)L(Y)$ for each triple. The coefficient
differences $[Y^{80-j}]L-h_j$ all have residue $0$ modulo $q^e$.
There are $78$ distinct residues $D_T$ modulo $q$ and $80$ modulo
$q^2$. The coefficient bound makes every difference zero over
$\Z$. This proves \eqref{eq:root80-direct}. For dependent pairs the
corresponding doubled-index root is explicitly
$(\gamma_{-v}/\gamma_v)^3$, since its fifth power is
$\widetilde\alpha_v^2/\widetilde\alpha_{2v}$. Hence
Proposition~\ref{prop:radicalconstruction} recovers the same
$25$-point torsor using these polynomials alone.

\subsection{Integral norms, ideal labels and local coordinates from the same inputs}
\label{app:fourier-direct}
The remaining input is one row for $\pi$ and thirty rows for the
elements used in (M1)--(M3). A row
$(d_0,c,h_0,\ldots,h_{23})$ with $d_0>0$ represents the element
\[
 z=\bigl(c+\mathcal G(h(\tau_0))\bigr)/d_0,\qquad
 h(T)=\sum_{i=0}^{23}h_i T^i .
\]
This description is independent of any chosen integral basis.
For each affine index $x$ its conjugate is
\begin{equation}\label{eq:z-print}
 d_0z_x=c+\sum_{v\in\Xi^*}
               \mathbf e(x,v)b(v)h(\tau_v).
\end{equation}
The Galois action permutes these values and the values $s_x$ of
Section~\ref{subsec:f25} by the same affine permutation.
In particular $d_0 z$ is an algebraic integer. To check integrality
of $z$ itself, compute
\[
 \prod_x(T-d_0 z_x)=\sum_{i=0}^{25}c_i T^i .
\]
The necessary divisibilities $d_0^{25-i}\mid c_i$ hold in every
row, including the row for $\pi$. They are sufficient: division of
the coefficient of $T^i$ by $d_0^{25-i}$ gives a monic polynomial
in $\Z[T]$ satisfied by $z$. Its constant coefficient equals
$-\operatorname{Nm}_{K/\Q}(z)$.

For the prime labels, form $P_s(T)=\prod_x(T-s_x)=\mathsf m_K(T)$,
$L_x(T)=P_s(T)/(T-s_x)$ and
$N_z(T)=\sum_x z_x L_x(T)$. Integrality just proved gives
$N_z\in\Z[T]$ by Galois invariance. From
$N_z(s_x)=z_xP_s'(s_x)$ the value of $z$ at a simple root $a$
modulo a rational prime $p$ is $N_z(a)/P_s'(a)\bmod p$.
In particular this formula at $p=7$ remains valid when $7\mid d_0$:
the integral numerator is computed before reducing modulo $7$.
For each row indexed by $(p,a)$ the numerator vanishes at $a$,
the derivative is a unit there, and the signed norm is given in
Section~\ref{app:witnessrows}. Since $(z)$ lies in the degree-one
prime there and has absolute ideal norm $p$, it equals that prime.
For units the signed norms are $1$ or $-1$.

To label the midpoint triples compute the integer polynomial
\[
 M(T,U)=\sum_{x,y}s_{(x+y)/2}L_x(T)L_y(U).
\]
The affine midpoint is independent of the choice of origin.
Consequently $M$ is Galois invariant. At simple roots $a,b$ of
$P_s$ the midpoint is
$M(a,b)/(P_s'(a)P_s'(b))\bmod p$. This formula gives the triples
printed in Section~\ref{subsec:certificate}. At $7$ the only
simple rational root is $5$ and its derivative is $6$. The
decomposition-group argument of Proposition~\ref{prop:above7}
identifies this root with the marked prime.

For the local coordinates let $P_\pi(T)=\prod_x(T-\pi_x)$.
Its coefficients, in ascending order modulo $25$, are
\[
 (10,0,0,0,0,0,0,0,0,0,5,5,5,10,0,0,5,5,5,0,10,20,5,0,5,1).
\]
Thus $P_\pi$ is Eisenstein at $5$. In particular $K$ has one
completion at $5$ and $v(\pi)=1$ when $v(5)=25$. Moreover
$1,\pi,\ldots,\pi^{24}$ is an integral basis over $\Z_5$:
for $c_i\in\Q_5$ the nonzero terms $c_i\pi^i$ have valuations
$25v_5(c_i)+i$ distinct modulo $25$, so a sum of them is integral
exactly when all $c_i\in\Z_5$. To express $z$ in this basis set
\[
 H_{ij}=\operatorname{Tr}_{K/\Q}(\pi^{i+j}),\qquad
 t_i=\operatorname{Tr}_{K/\Q}(z\pi^i)\qquad(0\le i,j<25).
\]
Then $H r=t$ has a unique solution over $\Q$ by separability, and
$z=\sum_j r_j\pi^j$. Compute $r$ over $\Q$ before reduction.
Each denominator of $r_j$ is prime to $5$ by the integral basis
argument. This avoids inverting the singular reduction of $H$.

Here is the precision for all these checks. The prime $q=262651$
is unramified and split in this computation: the $24$ torsion
points, $24$ reduced coordinates and a fifth root of unity are
obtained by simple-root lifting, the fifth roots of the two axis
units lift by the same rule, and the constructed $s_x$ have
$25$ different residues modulo $q$. For an independent pair use
the unique root of $X^5-D_T$ that is also a root of $G$; for the
two axis doublings use $(\gamma_{-v}/\gamma_v)^3$. Changes of
the two free axis roots translate all indices together. They
leave the products, traces and midpoint polynomial invariant.
At the complex embeddings the polynomial $f_{24}$ gives
$|\tau_v|<8$, and $|b(v)|<65536$ because $65536^5>8192^6$.
Put $S=24\cdot65536$ and set
\[
 D_* =\max_{\text{printed rows}}
       \bigl(|c|+24\cdot65536\sum_{i=0}^{23}|h_i|8^i\bigr).
\]
Thus $|s_x|<S$ and $|d_0z_x|\le D_*$. The following bounds,
respectively, apply to the characteristic coefficients of $d_0z$,
the traces $\operatorname{Tr}(z\pi^i)$ for $0\le i<25$, the
coefficients of $M$, of $P_s$, and of $N_z$:
\[
 (1+D_*)^{25},\quad25D_*^{25},\quad
 625S(1+S)^{48},\quad(1+S)^{25},\quad25D_*(1+S)^{24}.
\]
Each follows by expanding the indicated product of linear factors
or sum of at most $25^2$ terms. With $q=262651$, $q^{196}$ exceeds
twice the maximum of the five bounds. Centering each integer
coefficient or trace modulo $q^{196}$ therefore recovers it
uniquely. Compute traces of powers of $\pi$ through degree $48$
from its reconstructed characteristic polynomial by Newton's
identities; the bound on the mixed traces is needed only through
degree $24$. This describes an integer certificate for the
norms, labels and local coordinates, including at primes dividing
a denominator of the displayed Fourier expressions.

\subsection{Torsion and secant inputs}\label{app:seedtable}
Each row starts with a degree $i$ and lists the coefficients of degrees
$i,i+1,i+2,i+3$ from left to right, ending at the last coefficient
printed. For $b_{24},s_{24},a_{24},g_{24}$ the heading gives the common
denominator $d$. Divide the listed numerators by $d$ in $\Q$.
The other three polynomials have integral coefficients.
\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $f_{24}$
{\footnotesize\begin{verbatim}
 0 |    1    -6    6    -1
 4 |   51   -71  -94    49
 8 |  116   129    6  -221
12 |   86  -221    6   129
16 |  116    49  -94   -71
20 |   51    -1    6    -6
24 |    1
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $d_5$
{\footnotesize\begin{verbatim}
 0 |  -386051  867445  -182920  292705
 4 |  -341085   66490   -40320   -8550
 8 |    -3765   -2095      280       5
12 |        5
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b_{24}$\hfill $d=80\,199\,700$
{\footnotesize\begin{verbatim}
 0 |    -2277470981    3999408417    6909495931  22343164360
 4 |   -33895710647  -84513873972  -18762408214  31730084221
 8 |    91323694993   78402639204  -48579773130  39064930911
12 |  -112191958783  -64528053966   10158081124  44866280207
16 |    47956286707  -13364585930  -32067094196  11293476423
20 |     -667490904    2944486765   -1651742057    222772453
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $s_{24}$\hfill $d=160\,399\,400$
{\footnotesize\begin{verbatim}
 0 |     407473271  -1100916359   -1070205985   -2446550812
 4 |   12245220849  13099713812   -4764009022  -17288059855
 8 |  -19097212623  -3843070988   17886737190   -1560706237
12 |   26917845425   3274749098  -12725264428  -14010685717
16 |   -5646991749   9154971430    6599797012   -4345117341
20 |     -31169716   -535145075     521255035     -85218547
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $a_{24}$\hfill $d=2\,864\,275$
{\footnotesize\begin{verbatim}
 0 |     81371135   -653537160  1314095583    376988038
 4 |  -2326638875   -953587955   699153620   3306736472
 8 |   3270229777  -4489207280  1001830050  -2269933325
12 |  -3180258442   1008263693  2494731865   2873421580
16 |   -226501725  -2577223768    17822257    484291270
20 |    137317840    -36230120   -50326687     10973178
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $g_{24}$\hfill $d=22\,914\,200$
{\footnotesize\begin{verbatim}
 0 |    164525227    -728151699      31831115     219874060
 4 |   9095990053    1299580940  -15459755766  -17032806259
 8 |  -6467756875   13678229604   24235255438    1551291671
12 |  16736293613  -12810880070  -20843954316  -11438917921
16 |   2333085679   12783759878    4302004460   -5490845617
20 |    -85709596    -292450159     576574791    -106717055
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $J_\alpha$
{\footnotesize\begin{verbatim}
 0 |                1             6376          9841476      -1051660499
 4 |     494602575251    4357788734121   14969394368246   25638559264721
 8 |   21342870970746  -10564982785129  -59388795324244  -86794720391119
12 |  -89760671512394  -86794720391119  -59388795324244  -10564982785129
16 |   21342870970746   25638559264721   14969394368246    4357788734121
20 |     494602575251      -1051660499          9841476             6376
24 |                1
\end{verbatim}}
\end{minipage}\par

For $G(Z)=\sum_{i=0}^{80}g_i Z^i$ the first $41$ coefficients
are printed below. Use $g_{80-i}=g_i$ for $0\le i<40$.
Digits are grouped in sixes from the right. A coefficient that occupies two
lines continues at the next group. Read the groups consecutively, including
leading zeros within a group.
{\footnotesize\begin{longtable}{@{}r@{\hspace{1.3em}}p{.88\linewidth}@{}}
\toprule Degree $i$ & Signed coefficient in decimal\\\midrule\endhead
0 & \texttt{1} \\
1 & \texttt{-238 248570} \\
2 & \texttt{12791 992326 243235} \\
3 & \texttt{-286091 548669 948413 203020} \\
4 & \texttt{216756 942421 397132 134158 052105} \\
5 & \texttt{-41482 151933 273719 461295 885357 705716} \\
6 & \texttt{3274 339551 112347 001272 307401 652878 473135} \\
7 & \texttt{-120 706394 832208 133795 125098 847396 499743 947610} \\
8 & \texttt{2 816060 356305 998284 710805 488700 568099 452494 550065} \\
9 & \texttt{-48847 777224 601220 606864 586647 994006 548790 473379 670840} \\
10 & \texttt{671 601014 628539 797380 772881 304238 255702 798670 726457 412420} \\
11 & \texttt{-7 551267 563664 357949 199197 597214 134094 157199 853422 262932}\newline \texttt{693740} \\
12 & \texttt{70633 268606 304516 131474 430647 283222 434763 576862 658943 834300}\newline \texttt{176940} \\
13 & \texttt{-548 389166 027878 462229 622988 809643 050338 326171 791344 807646}\newline \texttt{092752 646260} \\
14 & \texttt{3 511352 370159 460887 438703 583334 975155 159207 818532 038494}\newline \texttt{913302 372251 887060} \\
15 & \texttt{-18301 285579 713340 542532 812620 140994 169999 765022 533848 821212}\newline \texttt{355667 752220 279260} \\
16 & \texttt{75 673580 712459 348219 983454 946970 418753 719195 734376 407220}\newline \texttt{131764 886511 801328 499810} \\
17 & \texttt{-240320 653231 080488 699587 247399 913601 294721 386590 610539 678784}\newline \texttt{665543 830772 017543 226760} \\
18 & \texttt{565 654624 588763 901524 435771 292382 655060 137109 279320 797918}\newline \texttt{222771 309358 633359 888986 929690} \\
19 & \texttt{-944833 559072 572967 779625 599256 194966 929106 959386 207056 359516}\newline \texttt{254742 891688 648693 060088 401240} \\
20 & \texttt{1094 142467 111003 815845 773480 493803 579669 771386 355258 963371}\newline \texttt{677626 641896 851185 175181 426129 659120} \\
21 & \texttt{-854249 369557 632280 754120 555623 106368 124088 455468 525474 125646}\newline \texttt{876442 794049 393143 241625 841513 349340} \\
22 & \texttt{459 590215 000708 581482 811347 450781 579825 205372 502117 239719}\newline \texttt{486862 153091 843095 350319 874751 825954 839440} \\
23 & \texttt{-174252 731794 467967 329411 858415 319372 410294 398192 665238 422685}\newline \texttt{835720 039475 812054 813084 842869 295622 357860} \\
24 & \texttt{47 368462 615003 374396 658412 023105 621280 381452 811238 589148}\newline \texttt{969000 218603 163969 775397 046680 310238 734286 173760} \\
25 & \texttt{-9272 149094 997157 405577 456345 994436 539520 586589 766268 448380}\newline \texttt{149249 349752 343620 167541 060823 106400 502559 147568} \\
26 & \texttt{1 300134 669152 743687 614779 787310 563755 456157 844887 281443}\newline \texttt{848419 245463 559660 419925 651687 484171 021112 177685 929370} \\
27 & \texttt{-127 858136 542720 653867 955635 718166 397545 378499 207446 443086}\newline \texttt{394458 277730 896067 910567 690093 014663 019323 799319 707740} \\
28 & \texttt{8549 466262 413133 977616 931043 086579 561633 251710 346737 887879}\newline \texttt{641042 449355 085122 237874 045885 629397 719418 334711 693150} \\
29 & \texttt{-373667 286999 437857 158734 469415 040990 043163 704026 915544 121092}\newline \texttt{060653 910211 981141 373819 427613 169197 218117 541019 702280} \\
30 & \texttt{11 162083 940854 250108 447281 690130 857841 305828 067238 883829}\newline \texttt{035228 633280 123099 874154 721149 054615 874846 777000 561691 431908} \\
31 & \texttt{-191 425437 015536 346650 810631 602850 600671 077689 948484 902597}\newline \texttt{678980 519006 750722 333070 534165 996597 786874 257237 918476 395020} \\
32 & \texttt{1743 952111 907132 179088 486968 946512 468589 836247 337814 593880}\newline \texttt{139531 630086 572363 189757 120340 553441 931532 501019 986260 179845} \\
33 & \texttt{-9731 399275 045752 796952 368339 055241 873872 785811 755962 221999}\newline \texttt{743411 009707 239038 271469 066970 659673 650711 994378 176846 292630} \\
34 & \texttt{37096 859171 163936 542612 349576 014158 754986 279771 691133 376196}\newline \texttt{205701 862672 724823 688755 129289 330996 285447 766911 279610 034555} \\
35 & \texttt{-104235 875877 053213 168128 128716 519764 541451 962568 601485 135175}\newline \texttt{565812 790045 442898 647500 766239 514448 449951 877601 339990 231040} \\
36 & \texttt{228119 617722 722515 548427 772366 143471 334716 926933 291479 055898}\newline \texttt{629208 626469 815278 008739 000444 668899 321744 327917 227947 060605} \\
37 & \texttt{-404844 865168 845918 675105 126177 266906 500249 168534 322422 675441}\newline \texttt{095684 157355 216018 207641 305985 223751 294189 185227 753273 447880} \\
38 & \texttt{599289 519958 056435 380010 892498 204406 932414 215219 587098 762905}\newline \texttt{754033 507874 169690 406608 380115 733412 259532 730992 627855 217395} \\
39 & \texttt{-753399 968442 771862 699803 324224 890489 256184 980369 576926 481070}\newline \texttt{124608 917446 611917 461089 555182 321711 164841 472889 938747 649370} \\*
40 & \texttt{812285 638162 643925 722005 082300 805177 342933 896141 780535 190760}\newline \texttt{792620 630879 280571 414794 613813 533799 551347 424642 365447 720270} \\
\bottomrule\end{longtable}}

\subsection{Fourier rows for the uniformizer and the principal generators}
\label{app:witnessrows}
For each element in \eqref{eq:z-print}, the heading gives its denominator
$d_0$ and constant $c$. The row labelled $i$ gives $h_i$ through
$h_{i+3}$. Each heading also gives the signed norm, except for $\pi$,
whose Eisenstein polynomial appears above. In a prime label $(p,a)$,
$a$ is the residue of $s_0$ at that prime. In particular
$\gamma_{7,5}=\gamma_0$.

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\pi$\hfill $d_0=801\,997\,000$\qquad $c=-1\,764\,393\,400$
{\footnotesize\begin{verbatim}
 0 |    1892187633     5343961743    -7545395303  -12747576212
 4 |  -45556525465    26149740756   120898680750   97175347527
 8 |    -431306913  -118345977740  -159695500670  -18853019083
12 |  -64014804561   117875876318   140194016460   54289171429
16 |  -36532091899   -79432813510   -17865123828   33820639285
20 |     445834372     1011250891    -3357729219     651434603
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{1}$\hfill $d_0=4\,009\,985\,000$\qquad $c=2\,405\,991\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |     43243491214863  -142231902287159   -171404298566521   -411198632145524
 4 |   1382012206556625  1443423173113052   -713529377224886  -1976474243573159
 8 |  -2090739117042991   -39105436159580   2402009572983998   -406584458019789
12 |   3148553711103049    18774083655506  -1786645475053660  -1707245335750933
16 |   -561484528862981  1288461822074166    815269307119164   -607413542511205
20 |     -3318210200492   -65253750992419     71008470200979    -11953144217059
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{2}$\hfill $d_0=4\,009\,985\,000$\qquad $c=3\,207\,988\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |    -24971040137469    106513865002973     46963232465539    80717962032852
 4 |  -1210961249088995   -531439055463916   1574831815621202  2082499554235141
 8 |   1180418072691373  -1187213478156820  -2806866698611434   -51377701665897
12 |  -2378021438846531   1117412937009562   2345841966537820  1496875798042879
16 |    -47873401521833  -1490511018740154   -606823937283412   653219263866895
20 |      8919488754116     43902375251793    -70606222724521    12735258302297
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{3}$\hfill $d_0=4\,009\,985\,000$\qquad $c=4\,009\,985\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |     40736582641825  -153459480872153   -119925345480943   -262183485850300
 4 |   1631689018996655  1118521473884340  -1600823449033082  -2613579252286617
 8 |  -1948108031438945   929333662136940   3396670232557090   -154452354867843
12 |   3413200321246367  -883357573108490  -2732589171417260  -2016408939227315
16 |   -231768416459627  1809939520034738    876658233741380   -813759804037795
20 |     -8719564864140   -66439585684213     90533255746197    -15918520883525
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{4}$\hfill $d_0=4\,009\,985\,000$\qquad $c=-7\,217\,973\,000$\qquad $\operatorname{Nm}=1$
{\footnotesize\begin{verbatim}
 0 |    147389252991225   -623789820529257    -287786431843247    -508223307353860
 4 |   7064265592084055   3198303906366580   -9059748600794938  -12101464059963673
 8 |  -6973245662581785   6762173129913140   16279845261071570     245302364091293
12 |  13923218934915903  -6366701140510090  -13580090819204060   -8731947743323075
16 |    207046736065597   8646542730464762    3554282291020660   -3794360328094395
20 |    -51230309899540   -257878836441877     410758445254933     -73988412285925
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{5}$\hfill $d_0=501\,248\,125$\qquad $c=300\,748\,875$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |    1204907410038   -5592169753833    -1302634175585     -990444609184
 4 |   66089663666910   20044410006747   -97549394839617  -117937461448690
 8 |  -56461524644746   79718522262825   161765122230118     7783006607917
12 |  125129439716220  -74838401947539  -137561176952180   -81705079615653
16 |    9209209412128   85764006110545    31804018130199   -37128549969845
20 |    -560261895062   -2233807377698     3955895822720     -722676884199
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{6}$\hfill $d_0=1\,002\,496\,250$\qquad $c=801\,997\,000$\qquad $\operatorname{Nm}=1$
{\footnotesize\begin{verbatim}
 0 |     7733978619605   -31552589410177   -17638893359877   -34298321802710
 4 |   350644732001895   182551939624120  -418863904046878  -589283512311953
 8 |  -367268824341945   296004500796310   785259461810660    -1044645973957
12 |   703445476282293  -279216681041870  -648730380982540  -433385254251595
16 |    -7241354091063   417443354648862   179906008974430  -184407400759705
20 |    -2347990425240   -13230484826307    20115880064743    -3599034993935
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{7}$\hfill $d_0=4\,009\,985\,000$\qquad $c=801\,997\,000$\qquad $\operatorname{Nm}=1$
{\footnotesize\begin{verbatim}
 0 |    20727955720511   -100109094919247    -14005684726961      8224463705852
 4 |  1203292120995505    296025765089564  -1865361978219158  -2180268986932399
 8 |  -966762280522127   1566260507319380   3011349607350126    179977442667843
12 |  2242483188008249  -1469174433738638  -2577960067637980  -1487717622869821
16 |   218402102800147   1595511762011726    568971576922988   -687388493757605
20 |   -10764907663644    -39425313441107     72815272705539    -13370681904603
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{8}$\hfill $d_0=2\,004\,992\,500$\qquad $c=-801\,997\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |    -2284570919023    5809423145087   12690832349889  32676112065684
 4 |   -44152462714525  -97384741401932  -43587570145282  38632109623791
 8 |   112350908653931   86650214710980  -27649437054498  41478921223057
12 |  -127215821838421  -79874733787666    2523545725660  54476625053333
16 |    55681978656633  -15886018843434  -33563365703464  10945611589905
20 |     -314242097328    3012713832707   -1682081050111    223734356199
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{9}$\hfill $d_0=4\,009\,985\,000$\qquad $c=-6\,415\,976\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |    171539345250011    -824543968259819    -124442559266173      42513854604692
 4 |   9891304125539565    2499752052057044  -15247508974032126  -17890478679165747
 8 |  -8005999898333907   12764018401045260   24689795998785846    1442919210887911
12 |  18467920283781317  -11973910794977038  -21120306684396100  -12229072468385121
16 |   1746409413490599   13082391913773358    4686669188243188   -5639365398336545
20 |    -87947652460684    -325275761903119     597780321304967    -109701895922623
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{10}$\hfill $d_0=4\,009\,985\,000$\qquad $c=2\,405\,991\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |     46817457870661   -189577804989077   -109693255486531   -216507462156908
 4 |   2098848355039715   1122082549834204  -2469204243101498  -3513268662091509
 8 |  -2224483210897757   1722871641925260   4672332457093346    -22633520905647
12 |   4225937075638739  -1625904654711418  -3851900466159500  -2594108199451151
16 |    -64987922671783   2484240360734706   1081202943515828  -1098983198523295
20 |    -13812219332204    -79728363685057    120074271268489    -21452576955353
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{11}$\hfill $d_0=4\,009\,985\,000$\qquad $c=-1\,603\,994\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |     53516186186463   -254270702113719    -45130435286441     -5764925587764
 4 |   3035645894821545    816460946431372  -4615672466216606  -5467042332498239
 8 |  -2500822623004831   3835228832391980   7530194103657158    415394391332611
12 |   5693434925633529  -3598637586514574  -6429440916961500  -3753066025178573
16 |    499698033316539   3990729815292686   1445583910198564  -1722611390048685
20 |    -26586615646572   -100720697753459    182897402869859    -33515932576179
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{12}$\hfill $d_0=4\,009\,985\,000$\qquad $c=-801\,997\,000$\qquad $\operatorname{Nm}=-1$
{\footnotesize\begin{verbatim}
 0 |    -22249302981961    102476773722569     25600180211023    23057659231548
 4 |  -1207428339888895   -379124164015084   1765532220982906  2148542910307457
 8 |   1043018841549137  -1434962417382300  -2943214202438066  -134932042534021
12 |  -2292865793527087   1347349726943938   2499541125998660  1492755113054851
16 |   -158725504223509  -1560568440609778   -582985691432468   676230257453315
20 |     10128354879044     41048499265349    -72129151150757    13163909083933
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{13}$\hfill $d_0=4\,009\,985\,000$\qquad $c=-4\,009\,985\,000$\qquad $\operatorname{Nm}=1$
{\footnotesize\begin{verbatim}
 0 |    138888015297951   -602100295404311    -240693173911105    -387044493337308
 4 |   6898803640493505   2836664064683364   -9218850189245374  -11955129550136895
 8 |  -6555146488543967   7081431138963980   16173143089169446     398877471728259
12 |  13448229342111705  -6660961760095638  -13567174485222380   -8527816464730221
16 |    413287302569571   8585416190394350    3429003693508268   -3752814516994605
20 |    -52380508858004   -246649741189251     404418983109355     -73140128201003
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\vartheta_{14}$\hfill $d_0=2\,004\,992\,500$\qquad $c=-3\,207\,988\,000$\qquad $\operatorname{Nm}=1$
{\footnotesize\begin{verbatim}
 0 |   -4305554074833    -11339312130267     71525918030495   204982720397824
 4 |  294404178667585   -460020321252712  -1145894872724718  -788055513976855
 8 |  236541268903601   1270111076115560   1246679631580282   339954529069603
12 |  272188192350185  -1182748556935086  -1197359300879860  -364699809984757
16 |  445408232046567    652889493409990     61150020528096  -256044307428085
20 |   -6998008419168        -9532543987     23906818266955    -4913783955291
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{7,5}$\hfill $d_0=4\,009\,985\,000$\qquad $c=4\,009\,985\,000$\qquad $\operatorname{Nm}=7$
{\footnotesize\begin{verbatim}
 0 |     3186900727025    -38296686769649     46635945181521    148339404364260
 4 |   572716978446975   -237814056636300  -1378159876495146  -1218774811296441
 8 |  -123659383138585   1376177451432100   1795710397934210    296256015430261
12 |   870583028320431  -1284729371528330  -1629865951512700   -708523807853555
16 |   382743940324189    946015956851794    215234353726060   -389607215106075
20 |    -8229102507340    -11906375146069     38983576507901     -7531004712205
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{103,39}$\hfill $d_0=2\,004\,992\,500$\qquad $c=2\,405\,991\,000$\qquad $\operatorname{Nm}=-103$
{\footnotesize\begin{verbatim}
 0 |     57453457941021   -220281647231873   -160973918024507   -345136365913128
 4 |   2366313995095055   1530082872572564  -2440714373487042  -3834277998336573
 8 |  -2743412563474297   1501021521136580   5014043758108106   -172837346646183
12 |   4902105287991423  -1423361894460378  -4060792918492080  -2924359879414271
16 |   -268362490832907   2670185362797962   1257854617495348  -1195317233319355
20 |    -13399618106084    -94686302922893    132345945877973    -23369235033193
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{103,40}$\hfill $d_0=801\,997\,000$\qquad $c=-481\,198\,200$\qquad $\operatorname{Nm}=103$
{\footnotesize\begin{verbatim}
 0 |     45942685327997   -178338999646933   -124037910514507   -261883898435588
 4 |   1929351213451107   1196317371202556  -2056337382437626  -3150732903235989
 8 |  -2191307507762445   1309164006279236   4137200781012586   -112459804358575
12 |   3970288876579595  -1239722845441762  -3365435033647004  -2384417122467023
16 |   -181100579548959   2202365047097594   1018070911896044   -983043056535383
20 |    -11345103122100    -76274571424577    108493019316017    -19211888381201
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{103,42}$\hfill $d_0=4\,009\,985\,000$\qquad $c=1\,603\,994\,000$\qquad $\operatorname{Nm}=103$
{\footnotesize\begin{verbatim}
 0 |    -33966680112177     78542660995273    205356870924991  536120613198796
 4 |   -523855336909095  -1544576224907788  -1021115711716238  272267492253569
 8 |   1678736382229769   1676219925767060     44516701517838  708537654619723
12 |  -1711479125374079  -1549344587409014   -384124789777220  645867191415507
16 |    947133394047427      3329574132974   -455302055879676   65682789940875
20 |     -6919257264692     42790716530693    -15509064090869    1454800134061
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{103,92}$\hfill $d_0=4\,009\,985\,000$\qquad $c=10\,425\,961\,000$\qquad $\operatorname{Nm}=-103$
{\footnotesize\begin{verbatim}
 0 |    -42546172175305    213771004834969     11232613447719   -69804638039980
 4 |  -2609812199720335   -505959702778660   4221848996529546  4793776941390681
 8 |   1975892445182745  -3623543380233580  -6661243270532810  -466159957975181
12 |  -4792887461923351   3396722656779330   5735900986931220  3226769734520315
16 |   -573868262280549  -3527426673892594  -1214007263252220  1513242386762715
20 |     24465235621020     83039741642709   -159475976690781    29417662328925
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{103,102}$\hfill $d_0=2\,004\,992\,500$\qquad $c=801\,997\,000$\qquad $\operatorname{Nm}=103$
{\footnotesize\begin{verbatim}
 0 |    -5171220819323    -427283617052165     968212406178197    2904809007805744
 4 |  7358446194680695   -5676927281562052  -21102330822976650  -16912844637645517
 8 |   740273642276691   22049062799015740   25583546748113322    5262611350487605
12 |  9824882944951247  -20560775224338366  -23731663074714180   -9107207619000867
16 |  6847509640590025   13447893427970458    2381352079985296   -5438711552960975
20 |  -127214042896168    -105553126462565     530899106396497    -104853608800641
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{641,145}$\hfill $d_0=1\,002\,496\,250$\qquad $c=-321\,199\,798\,500$\qquad $\operatorname{Nm}=-641$
{\footnotesize\begin{verbatim}
 0 |      82441113283945    1284639525049873   -3645500134442887  -10783450196660710
 4 |  -23710353182955295   22029645746612430   72836611306239442   56283948250265317
 8 |   -5706557534987685  -77274018890144010  -86016989375845600  -19032587265079797
12 |  -29718019150429087   72031663768097960   80447560201938890   29351076550213615
16 |  -24815768344179753  -45176025925247648   -7125813146595790   18142093278984855
20 |     440533989221200     272511491971613   -1753497809698107     349402529936775
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{641,296}$\hfill $d_0=4\,009\,985\,000$\qquad $c=2\,405\,991\,000$\qquad $\operatorname{Nm}=641$
{\footnotesize\begin{verbatim}
 0 |    -54711645758473    246316833676241     75332974481583    93766238534484
 4 |  -2872278996632615  -1004258025058292   4067125784194834  5061978606078017
 8 |   2572132001934441  -3242769758855540  -6902885880409738  -264302819364349
12 |  -5507306377200287   3046594819813954   5836739796538940  3550743544451083
16 |   -302206753352661  -3661652198822818  -1401732740066004  1591636804462115
20 |     23257142860252     99492037447781   -170400208879597    30996826224749
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{641,384}$\hfill $d_0=4\,009\,985\,000$\qquad $c=1\,603\,994\,000$\qquad $\operatorname{Nm}=-641$
{\footnotesize\begin{verbatim}
 0 |     47467397692695   -203082230209743    -87938238914753   -149447837283580
 4 |   2312330882092945   1002462486167260  -3023090580918582  -3982413441340527
 8 |  -2243071151987975   2287516649300260   5371507628141430    104935187056147
12 |   4534438115100497  -2152751983109950  -4492495185863540  -2858301986345165
16 |    100480124444443   2852210311242438   1156926169713980  -1249357264650605
20 |    -17132802999780    -83608783198043    134963795782667    -24356027755715
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{641,464}$\hfill $d_0=2\,004\,992\,500$\qquad $c=-12\,831\,952\,000$\qquad $\operatorname{Nm}=641$
{\footnotesize\begin{verbatim}
 0 |     56121381188869      88649584504187    -805331359968679  -2289927652685752
 4 |  -2833527750657645    5258789485441536   12104931903810478   7981919381350299
 8 |  -3015200782285013  -13608786088409800  -12793785909205806  -3734346147335523
12 |  -2187593011061209   12668543930070518   12408215605989360   3510912895049781
16 |  -4898897057515907   -6693343586074906    -466433132259908   2601297731958265
20 |     74176269709504     -14974505659093    -239581016570219     49853555275063
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{641,622}$\hfill $d_0=1\,002\,496\,250$\qquad $c=400\,998\,500$\qquad $\operatorname{Nm}=-641$
{\footnotesize\begin{verbatim}
 0 |    -24430748021007    88094546312137     80326929104455   182561692534176
 4 |   -911849242398505  -719606325340068    772195081359518  1415364985513415
 8 |   1172667109962479  -361898308043470  -1807687468560782   138867323697727
12 |  -1956522893562505   347498754824876   1426494045952950  1126728787093737
16 |    199112319348573  -964866980304610   -503774838222406   439167165028415
20 |      4097828836958    38840371168727    -49512684225145     8604406675521
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{673,98}$\hfill $d_0=2\,004\,992\,500$\qquad $c=2\,405\,991\,000$\qquad $\operatorname{Nm}=-673$
{\footnotesize\begin{verbatim}
 0 |     129914951795   -21346617155863     44147362754487   133301893099420
 4 |  358496524834545  -255087855189500  -1000282596127902  -813720614213207
 8 |   16981582468625  1038450786938160   1225917120340450   244396927976207
12 |  489852947538017  -968514226423950  -1133369517391440  -443691717480945
16 |  317785713463143   644609899869078    119188109063580  -261443587496805
20 |   -6020904383440    -5533085935603     25621327306867    -5042486250015
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{673,225}$\hfill $d_0=4\,009\,985\,000$\qquad $c=-33\,683\,874\,000$\qquad $\operatorname{Nm}=673$
{\footnotesize\begin{verbatim}
 0 |    -397971298004205    1403862502082933    1374844115326243   3173902621959740
 4 |  -14326349827544595  -12107614348715980   11094190012831642  21854032094792397
 8 |   19136434348050165   -4350605601341460  -27633764237389730   2627414792862943
12 |  -31155976389651227    4220158100020410   21559133731768740  17701419708924735
16 |    3718504898116967  -14764153074924298   -8032565005606740   6767659277606855
20 |      57808649043940     624748763624233    -768744281008417    132714700877025
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{673,243}$\hfill $d_0=501\,248\,125$\qquad $c=1\,102\,745\,875$\qquad $\operatorname{Nm}=-673$
{\footnotesize\begin{verbatim}
 0 |    14506684547102   -50438839118715   -51679562058473  -120408503478666
 4 |   509791277997340   450429460040793  -369410786059695  -768291894104107
 8 |  -698360089017329   122181327291125   964569437816607  -104383332216405
12 |  1118834007391022  -119880960553066  -746318734571745  -629865677238882
16 |  -146742001970585   515712545790073   288705329678841  -237589712373280
20 |    -1896449204298   -22585826504285    27131111745542    -4662130284381
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{673,267}$\hfill $d_0=1\,002\,496\,250$\qquad $c=5\,613\,979\,000$\qquad $\operatorname{Nm}=673$
{\footnotesize\begin{verbatim}
 0 |    126057139582561   -490419382547341   -337911551108575   -711323298069098
 4 |   5312524823541085   3268424792592004  -5695484690858994  -8687931774641985
 8 |  -6011053810574347   3647624765995270  11416570466828206   -295405644671071
12 |  10919021989825205  -3453334231275888  -9294188656742840  -6565620148059431
16 |   -479774817018149   6076964298875690   2799540204652048  -2711088288719275
20 |    -31449484838694   -209560956648481    299034026463825    -52979969142063
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $\gamma_{673,381}$\hfill $d_0=4\,009\,985\,000$\qquad $c=684\,103\,441\,000$\qquad $\operatorname{Nm}=673$
{\footnotesize\begin{verbatim}
 0 |      197484995512941     4486508420374107   -11738047988090427  -34889045253203948
 4 |   -80664607924919965    70214756467629124   241662979487142758  189217928077431147
 8 |   -15206986813938397  -254998827990848380  -288088416034408934  -62131312872033463
12 |  -103553475265648797   237730545430626742   268640559420398260   99842777199725049
16 |   -80940179583076247  -151350386185079318   -24932630741776892   60935437559082425
20 |     1460023932848916     1012462521088367    -5910919548337447    1174009240170167
\end{verbatim}}
\end{minipage}\par

\subsection{The degree-25 equation}\label{app:fieldcoeff}
For comparison with the interpolation formulas, the entries below are
$[T^i]P_s(T)$ from \eqref{eq:z-print} with $s_x=\mathcal G(1)_x$.
As in the table for $G$, each group after the first has six decimal digits.
Line breaks preserve every digit. The leading coefficient is $1$.
{\footnotesize\begin{longtable}{@{}r@{\hspace{1.3em}}p{.88\linewidth}@{}}
\toprule Degree $i$ & Signed coefficient in decimal\\\midrule\endhead
0 & \texttt{-51182 010644 415146 905509 375333 923339 335231 659544 124480 612272}\newline \texttt{929532 032252 080842 664396 572419 293559 946834 846899} \\
1 & \texttt{4 944117 669225 058342 247091 637719 437218 190838 054292 057396}\newline \texttt{767496 284082 261804 463307 765586 385926 206182 623550} \\
2 & \texttt{-138 661195 053873 515110 260083 944245 609895 936604 176455 787829}\newline \texttt{106590 329958 460877 405406 611702 989904 971725} \\
3 & \texttt{783 809252 020031 165772 953137 364852 836677 612905 267219 847013}\newline \texttt{628536 994947 552941 955583 257798 090450} \\
4 & \texttt{10826 709813 146021 898766 882141 696271 467513 179477 225679 366263}\newline \texttt{632700 051396 030576 887045 796375} \\
5 & \texttt{2235 327227 711531 249795 736580 058168 803334 192573 970741 403107}\newline \texttt{965686 256075 160220 161444 591155} \\
6 & \texttt{-60481 981083 165438 927662 616117 920944 592592 559495 608996 270049}\newline \texttt{314074 533522 837054 623175} \\
7 & \texttt{-214743 668313 905878 549873 334967 333884 099032 800793 537696 247911}\newline \texttt{587628 172967 557400} \\
8 & \texttt{4 608017 200785 327301 584673 153046 442269 793532 173696 948562}\newline \texttt{106336 979144 598550} \\
9 & \texttt{219415 712269 699277 925690 481080 650467 957148 257690 181685 523193}\newline \texttt{919125} \\
10 & \texttt{-6 026383 879455 344736 632142 594216 043893 187798 246120 930012}\newline \texttt{574569 351390} \\
11 & \texttt{-83 854412 932637 109042 175263 737672 983421 776520 640271 227548}\newline \texttt{800200} \\
12 & \texttt{-313 529150 282031 647981 298306 614035 794778 178781 281254 344350} \\
13 & \texttt{-244 841285 365860 570288 445763 587328 960503 440148 249550} \\
14 & \texttt{-9952 356182 247710 555264 117503 514863 316826 110250} \\
15 & \texttt{-850 669206 153908 044695 379302 976790 986071 301340} \\
16 & \texttt{-7347 776287 119075 993149 541475 477383 936675} \\
17 & \texttt{-22074 539716 045257 827069 364410 140900} \\
18 & \texttt{-24470 640190 988859 169010 742325} \\
19 & \texttt{-901185 220169 471861 014250} \\
20 & \texttt{-11013 031657 283220 793145} \\
21 & \texttt{-144476 197824 586325} \\
22 & \texttt{-319843 100975} \\
23 & \texttt{-300} \\
24 & \texttt{0} \\*
25 & \texttt{1} \\
\bottomrule\end{longtable}}

\subsection{The integral lattice used in the order computation}\label{app:integralbasis}
Write each element of the integral basis $b_0^*,\ldots,b_{23}^*$ in (K2)
as $d^{-1}\sum_i c_i\tau_0^i$. Its heading gives $d$ and the row labelled
$i$ lists $c_i,c_{i+1},c_{i+2},c_{i+3}$ in order. The last row ends at
the last nonzero coefficient.
To verify this basis let $B$ be its coefficient matrix
(columns, in the power basis). Reduce each product $b_i^*b_j^*$
modulo $f_{24}$ and let $v_{ij}$ be the resulting column.
The integers $t_{ij}^k=(B^{-1}v_{ij})_k$ give a ring.
Put $t_i=\sum_jt_{ij}^j$; its trace determinant is
$\det(\sum_k t_{ij}^k t_k)_{ij}=2^{16}5^{23}7^{16}$.
For $p=2,5,7$ the kernel of $x\mapsto x^{p^e}$ modulo $p$,
with $p^e\ge24$, gives $J_p/p\mathcal O$, where $\mathcal O$ is the order just constructed. Lift a basis of this kernel to columns $v_i$.
Modulo $p^2$, $J_p^2$ is generated by the $v_i v_j$ and $p v_i$.
Ordinary row elimination first at unit pivots, then on the remaining
entries after factoring out $p$, gives the index exponents
$(8,16),(1,2),(8,16)$ in (K2). The local regularity proof of
Proposition~\ref{prop:OK} then shows this is the full integral
lattice. The independent marked-class calculation of
Section~\ref{app:fourier-direct} uses the Fourier rows directly.

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{0}$\hfill $d=1$
{\footnotesize\begin{verbatim}
 0 |  1
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{1}$\hfill $d=1$
{\footnotesize\begin{verbatim}
 0 |  0  1
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{2}$\hfill $d=100\,249\,625$
{\footnotesize\begin{verbatim}
 0 |    -385618492    1150458439     188275109   1452445288
 4 |  -12224225270   -5004414818   17905118326  21449627706
 8 |   11404124367  -13712679185  -32185744552   1095025444
12 |  -25099974736   13396653223   26118047190  15817839532
16 |    -797106934  -16478709804   -6809786028   7400498605
20 |      60859633     500633259    -798413846    144176078
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{3}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    1286562737   -2325617649  -3741259279      61060012
 4 |   12773066535   16431035228   -736935786  -16484967641
 8 |  -16888930937  -12923151820   5895936562    4013893861
12 |   23912460551   10326128142  -6836025420  -11589784387
16 |   -5310779491    4155069834   4341180068   -1849267315
20 |     -64502708    -346512989    241183421     -34561773
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{4}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    2059213333     690214219   -8007191651  -19763410092
 4 |   11169120155   51401200092   44996957246    -255940309
 8 |  -56468366693  -61134000260  -18860989022  -23778781351
12 |   51262511779   62456847398   26001385540  -17637306263
16 |  -35156423839   -6495966494   13026441732    1124524705
20 |     148900268   -1268987961     188472569      13690983
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{5}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    526906129   -1714869153  -1760612103   -9376265356
 4 |  -3245835625   12691785876  15775141718    8885936623
 8 |  -7479314849  -18901026700   -956699046  -16621690803
12 |   7670772287   15084864814   9365048900    -655815579
16 |  -9710182947   -3432651782   4456304076    -197972275
20 |    288534964    -474570773    111041157      -5273981
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{6}$\hfill $d=80\,199\,700$
{\footnotesize\begin{verbatim}
 0 |    188331009     73008963   -32525267  -1457184712
 4 |   -807503629   1975207596  2656926358   1873191923
 8 |  -1900838749  -3325298212  -493583926  -2812254279
12 |   1364427031   3099852990  2132548388      8801721
16 |  -2019227855   -813623750   751012404     90255321
20 |     44939584    -82760281     8937209      1286727
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{7}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    -882273879    1975498143    3418082753   18793851956
 4 |    1999007135  -56239184436  -71920126578  -24785438233
 8 |   46180830039  106086859180   42564889866   35394514133
12 |  -29421370817  -90027994394  -61376532820   -2383932251
16 |   43122880797   31548751002  -10496613756   -9066201115
20 |    -820878924    1286323443     606060333    -174592029
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{8}$\hfill $d=80\,199\,700$
{\footnotesize\begin{verbatim}
 0 |      42223875     188292553    -204546029   -209429132
 4 |   -5937094175     882105100   11803034682  11513315589
 8 |    3551952017  -12487829860  -17313077310  -1259034397
12 |  -10356168139   11005108678   15295903240   7690875915
16 |   -2440035233   -9511457786   -2690162568   3965497975
20 |      80697900     170478093    -410438029     77457953
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{9}$\hfill $d=200\,499\,250$
{\footnotesize\begin{verbatim}
 0 |    -533969651    2236521997     811760577   4554378494
 4 |  -24342923835  -13689569744   29829448898  41233619823
 8 |   26422989111  -21561177730  -60915839026   5088454687
12 |  -52149290443   20879919394   47882100670  31832847151
16 |    1483037493  -31253159872  -14353495894  14273987065
20 |      89787834    1085290707   -1567196183    278890079
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{10}$\hfill $d=80\,199\,700$
{\footnotesize\begin{verbatim}
 0 |   -4484017  -278497207  -253819301   583310592
 4 |  426589461   125188712  -674977574  -579128751
 8 |  203187401    53378328   -54773782  1034781255
12 |   21363693  -314186174  -484891352   -48092233
16 |  395371459    42813790  -175344748    40800831
20 |   -9520772    18541637    -8470553     1070485
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{11}$\hfill $d=160\,399\,400$
{\footnotesize\begin{verbatim}
 0 |       8552637   1433836131   1145256125  -2097686548
 4 |   -7770601605  -4177356996   6404593406  10755986283
 8 |    6791242395  -1685311260  -7535945910  -4963404863
12 |  -10595966341   2466649878   8822046340   6225426401
16 |    -510365535  -4978641886  -1606622996   1847188145
20 |      93599028     95881503   -193853687     35363919
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{12}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |   -901070329   -1652965767    1233077303   10568720716
 4 |  18239459025   -6371213236  -36217793518  -34585716783
 8 |  -6259696111   32681698500   35596484566   19890829123
12 |  19302017633  -30018030454  -37836355700  -16149366901
16 |  11252472107   20656461102    2303985764   -7373475925
20 |   -381000124     -11128267     698526883    -141522859
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{13}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    2673152843    -7779512131    -3710157941   -13175741052
 4 |   86130299685    19391982852  -149526088534  -159863058699
 8 |  -59477618643   138946471780   255959957598   -10772391641
12 |  172655767349  -132773971942  -215153688220  -117466276313
16 |   20948501871   134657693006    48692527012   -59799380065
20 |    -536159652    -3442957391     6325980399    -1164567887
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{14}$\hfill $d=160\,399\,400$
{\footnotesize\begin{verbatim}
 0 |     211589129   -683220393     311393297   -4665499484
 4 |    7336924623   8511211524   -5963544122  -11813981289
 8 |  -13292286353   1319340764   22945956058   -7860947283
12 |   21802322471  -2089178050  -13748869756  -11612545835
16 |   -4449383667   9955522882    6955735748   -5229140547
20 |      79454252   -582473613     610633325    -102813621
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{15}$\hfill $d=160\,399\,400$
{\footnotesize\begin{verbatim}
 0 |    584489153     418915263  -1333521487   -6757276892
 4 |  -1788396201    9755076980  12090543670    5591812943
 8 |  -8318031401  -12404733148  -4464611358  -10490465563
12 |   6755374031   12931992054   7878937332   -1526925419
16 |  -7763229459   -2284617190   2822720868     264679429
20 |    109458516    -294234389     42062509       2804555
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{16}$\hfill $d=400\,998\,500$
{\footnotesize\begin{verbatim}
 0 |    20668007   -2082449259    2041697411    2134000692
 4 |  6455398285   -5030005592  -20855347986  -14792288831
 8 |  4124043193   17474255680   31275141482     349340271
12 |  8956467141  -21577169398  -24405626720   -7650725357
16 |  6894701239   12772509194    3560750868   -6134632365
20 |    65524812    -239455259     606839311    -116433983
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{17}$\hfill $d=400\,998\,500$
{\footnotesize\begin{verbatim}
 0 |   -615400919   -1778310837    1993694293    4910620176
 4 |  17957202115   -4386089216  -39748178738  -35802831993
 8 |  -6670386061   36651239220   55108100066    6655345633
12 |  27815975763  -36259850614  -47682785880  -21031133871
16 |   9804068957   27621715102    7344432884  -11765116235
20 |   -171468984    -455577577    1193620053    -227353989
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{18}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    -1294441927    4093312559     -484845031  15020580868
 4 |   -45630630265  -42820248708    40406161606  73154978351
 8 |    66535024087  -15309850420  -108503637862  19616122789
12 |  -110109797761   15776588478    76585535780  61819447517
16 |    15413114221  -52789156174   -30938975908  25355327685
20 |       -7192652    2472543979    -2897501531    497093083
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{19}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    -2526289249     5990288073     7563031543   30571001716
 4 |   -95934758855   -90768715516    64133527482  146202397817
 8 |   143731104769   -20382161340  -188663887554   31321047683
12 |  -223790359407    15069661586   139885910660  124897434019
16 |    35607321187  -100320557018   -59310361996   46809695395
20 |      296382556     4702847413    -5409285837     921853221
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{20}$\hfill $d=100\,249\,625$
{\footnotesize\begin{verbatim}
 0 |    -427792239    401024263     522919438  4322058391
 4 |   -5330514695  -6961593761    3763733627  8079171552
 8 |    9495260944  -1215907985  -16072450349  6616276728
12 |  -16346848822   1429847361   10298408165  8872205379
16 |    3293665852  -7698808148   -5185254421  3974114330
20 |     -49552169    430636738    -463206087    78411021
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{21}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |     5644216703   -13581173711   -10799518761   -23673725772
 4 |   184215210545    95713018972  -225790381814  -316136763999
 8 |  -193308981663   172473090060   420849818198    -3815492301
12 |   376455686769  -155654009182  -352625294540  -235543698333
16 |    -1758643029   229218111966    96383221812  -100468334805
20 |    -1425136012    -7028434331    10941435459    -1963838147
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{22}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    -4908344053    14217345581     9601035771   23778271452
 4 |  -125433127995   -81676936652   134482071314  205239774749
 8 |   134517717093   -81354055860  -283579069938   20578716431
12 |  -263324761379    84515800242   226727214540  157800792343
16 |    11279455319  -147073549346   -70263279412   67422668655
20 |      420971932     5330727121    -7430703489    1314120737
\end{verbatim}}
\end{minipage}\par

\par\smallskip\noindent\begin{minipage}{\linewidth}
\noindent $b^*_{23}$\hfill $d=801\,997\,000$
{\footnotesize\begin{verbatim}
 0 |    -2722933689    12892734233    -2776571257   13571021156
 4 |  -124750469175   -37861196276   202956922442  228925935657
 8 |   104738078569  -162443382700  -364171212194   15189686803
12 |  -257205031287   162463364746   288865771300  165298996859
16 |   -15903690413  -179580577898   -72880311916   81661796075
20 |      430372716     5362409493    -8751158197    1587484501
\end{verbatim}}
\end{minipage}\par

\end{document}